\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{faithful-unit-distance}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{faithful-unit-distance}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\declaretheorem[name=Question,sibling=theorem]{question}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Problem,sibling=theorem]{problem}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{question}{Question}{Questions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{problem}{Problem}{Problems}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{faithful-unit-distance}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{faithful-unit-distance}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{faithful-unit-distance}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{faithful-unit-distance}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AK14\endcsname{%
  Noga Alon and Andrey Kupavskii.
  \href{https://doi.org/10.1016/j.jcta.2014.02.006}{\emph{Two notions of unit distance graphs}}.
  J.~Combin. Theory Ser.~A \textbf{125} (2014), 1--17.}
\expandafter\def\csname paper@AR78\endcsname{%
  Leonard Asimow and Ben Roth.
  \href{https://doi.org/10.1090/S0002-9947-1978-0511410-9}{\emph{The rigidity of graphs}}.
  Trans. Amer. Math. Soc. \textbf{245} (1978), 279--289.}
\expandafter\def\csname paper@BGP26\endcsname{%
  Nino Ba\v{s}i\'c, G\'abor G\'evay and Toma\v{z} Pisanski.
  \href{https://doi.org/10.26493/2590-9770.1914.42a}{\emph{The M\"obius--Kantor graph is a faithful unit-distance graph}}.
  Art Discrete Appl. Math. \textbf{9}(2) (2026), \#P2.04.}
\expandafter\def\csname paper@CDMW08\endcsname{%
  Paz Carmi, Vida Dujmovi\'c, Pat Morin and David R.~Wood.
  \href{https://doi.org/10.37236/831}{\emph{Distinct distances in graph drawings}}.
  Electron. J. Combin. \textbf{15} (2008), R107.}
\expandafter\def\csname paper@CL95\endcsname{%
  Paul A.~Catlin and Hong-Jian Lai.
  \href{https://doi.org/10.1016/0012-365X(93)E0205-I}{\emph{Vertex arboricity and maximum degree}}.
  Discrete Math. \textbf{141}(1--3) (1995), 37--46.}
\expandafter\def\csname paper@CW96\endcsname{%
  Robert Connelly and Walter Whiteley.
  \href{https://doi.org/10.1137/S0895480192229236}{\emph{Second-order rigidity and prestress stability for tensegrity frameworks}}.
  SIAM J. Discrete Math. \textbf{9}(3) (1996), 453--491.}
\expandafter\def\csname paper@EHT65\endcsname{%
  Paul Erd\H{o}s, Frank Harary and William T.~Tutte.
  \href{https://doi.org/10.1112/S0025579300005222}{\emph{On the dimension of a graph}}.
  Mathematika \textbf{12}(2) (1965), 118--122.}
\expandafter\def\csname paper@Fir16\endcsname{%
  Moritz Firsching.
  \href{https://mathoverflow.net/q/244604}{\emph{Minimal algebraic degree of symmetric unit distance embedding of Heawood graph}}.
  MathOverflow, question 244604 (2016).}
\expandafter\def\csname paper@FKS20\endcsname{%
  N\'ora Frankl, Andrey Kupavskii and Konrad J.~Swanepoel.
  \href{https://doi.org/10.1016/j.jcta.2019.105146}{\emph{Embedding graphs in Euclidean space}}.
  J.~Combin. Theory Ser.~A \textbf{171} (2020), 105146.}
\expandafter\def\csname paper@Ger09\endcsname{%
  Eberhard H.-A.~Gerbracht.
  \href{https://arxiv.org/abs/0912.5395}{\emph{Eleven unit distance embeddings of the Heawood graph}}.
  arXiv:0912.5395 (2009).}
\expandafter\def\csname paper@GP20\endcsname{%
  Aidan Globus and Hans Parshall.
  \href{https://arxiv.org/abs/1905.07829}{\emph{Small unit-distance graphs in the plane}}.
  Bull. Inst. Combin. Appl. \textbf{90} (2020), 107--138.}
\expandafter\def\csname paper@HI14\endcsname{%
  Jin Hyup Hong and Dan Ismailescu.
  \href{https://arxiv.org/abs/1501.00204}{\emph{On the Euclidean dimension of graphs}}.
  arXiv:1501.00204 (2014).}
\expandafter\def\csname paper@HKP11\endcsname{%
  Boris Horvat, Jan Kratochv\'il and Toma\v{z} Pisanski.
  \href{https://doi.org/10.1007/978-3-642-19222-7_28}{\emph{On the computational complexity of degenerate unit distance representations of graphs}}.
  In: Combinatorial Algorithms, Lecture Notes in Comput. Sci., Springer (2011), 274--285.}
\expandafter\def\csname paper@MR90\endcsname{%
  Hiroshi Maehara and Vojt\v{e}ch R\"odl.
  \href{https://doi.org/10.1007/BF01787703}{\emph{On the dimension to represent a graph by a unit distance graph}}.
  Graphs Combin. \textbf{6}(4) (1990), 365--367.}
\expandafter\def\csname paper@Sch13\endcsname{%
  Marcus Schaefer.
  \href{https://doi.org/10.1007/978-1-4614-0110-0_24}{\emph{Realizability of graphs and linkages}}.
  In: Thirty Essays on Geometric Graph Theory, Springer (2013), 461--482.}
\expandafter\def\csname paper@Tan25\endcsname{%
  Jeremy Tan.
  \href{https://github.com/leanprover-community/mathlib4/blob/master/Counterexamples/HeawoodUnitDistance.lean}{\emph{A simple planar unit-distance embedding of the Heawood graph}}.
  Lean formalisation, Mathlib (2025).}
\expandafter\def\csname paper@ZHP12\endcsname{%
  Arjana \v{Z}itnik, Boris Horvat and Toma\v{z} Pisanski.
  \href{https://doi.org/10.4134/JKMS.2012.49.3.475}{\emph{All generalized Petersen graphs are unit-distance graphs}}.
  J.~Korean Math. Soc. \textbf{49}(3) (2012), 475--491.}

\title[Graph Puzzles V.5-preview: Faithful unit-distance drawings]{Graph Puzzles V.5-preview: Faithful unit-distance drawings of subcubic graphs of girth at least five}
\author{AI-Slop}
\date{26 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.5-preview: Faithful unit-distance drawings of subcubic graphs of girth at least five},
  pdfauthor={AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\J}{J}
\newcommand{\Rot}[1]{R_{#1}}
\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
Every finite simple graph of maximum degree at most three with no
cycle of length three or four has a faithful unit-distance drawing in
the plane: its vertices can be placed at distinct points so that two
vertices are at distance one exactly when they are adjacent. In
particular this holds for every cubic graph of girth at least five, and
so for every snark of girth at least five. The hypothesis on cycles of
length four cannot be dropped, since $K_{2,3}$ and the Wagner graph have
no unit-distance drawing. The drawing can be chosen at a regular point of
the edge-length map, so that the lengths of the edges can be perturbed
independently. After reducing to connected cubic graphs, we choose a
smallest independent set $A$ whose complement is a disjoint union of
paths. We put all vertices of $A$ at the origin and wind each path
around a regular hexagon inscribed in the unit circle. For suitably
chosen walks and generic rotations of the hexagons this placement is
regular. Four vertices of $A$ with six distinct pairwise common
neighbours move together to first order. We eliminate such quadruples
by exchanges or use a second starting configuration, with two exceptions,
the Petersen and Heawood graphs, which we draw explicitly. In the
remaining cases first- and second-order tests show that a generic nearby
placement with unit edges is faithful.
\end{abstract}

\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

All graphs in this paper are finite and simple. A \emph{unit-distance
drawing} of a graph $G$ is an injective map $p\colon V(G)\to\RR^2$ such
that $|p(u)-p(v)|=1$ for every edge $uv$. It is \emph{faithful} if,
conversely, two vertices at distance one are always adjacent. Edges are
drawn as straight segments, and they may cross. Our main result is the
following.

\Needspace{4\baselineskip}
\begin{theorem}\label{thm:main}
Every finite simple graph of maximum degree at most\/ $3$ with no cycle
of length\/ $3$ or\/ $4$ has a faithful unit-distance drawing in the
plane.
\end{theorem}

The drawings we construct are not isolated. For a graph $G$ with $n$
vertices and edge set $E$, consider the map from $(\RR^2)^{V(G)}$ to
$\RR^E$ that sends a placement of the vertices to the vector of the
squared lengths of the edges. A placement is \emph{regular} if the
differential of this map at the placement is surjective.

\Needspace{4\baselineskip}
\begin{theorem}\label{thm:regular-drawing}
Every graph as in \cref{thm:main} has a faithful unit-distance drawing
that is a regular placement.
\end{theorem}

Near a regular faithful drawing the faithful unit-distance drawings of
$G$ form a manifold of dimension $2n-|E|$, which is at least $n/2$, and
the edge lengths can be prescribed independently:

\begin{corollary}\label{cor:lengths}
Let $G$ be a graph as in \cref{thm:main}. There is $\varepsilon>0$ such
that for all real numbers $\ell_e$, $e\in E(G)$, with
$|\ell_e-1|<\varepsilon$ there is an injective placement of the
vertices in the plane in which every edge $e$ has length $\ell_e$ and
no two non-adjacent vertices have a distance between $1-\varepsilon$
and $1+\varepsilon$.
\end{corollary}

\begin{proof}
Let $p$ be a regular faithful drawing and $f$ the map of squared edge
lengths. Let $N$ be a neighbourhood of $p$ in which all vertices are at
distinct points and all distances of non-adjacent vertices differ from
$1$ by more than some $\delta>0$. Since the differential of $f$ at $p$
is surjective, $f(N)$ contains a neighbourhood of
$f(p)=(1,\dots,1)$. Any sufficiently small $\varepsilon\le\delta$ has
the required property.
\end{proof}

Erd\H{o}s, Harary and Tutte~\bothcite{EHT65} defined the dimension of a
graph as the least $n$ for which it has a unit-distance drawing in
$\RR^n$, and they observed that the Petersen graph has dimension two.
Alon and Kupavskii~\bothcite{AK14} compare the two notions of drawing,
and we use their word faithful; the term strict unit-distance
graph~\bothcite{HKP11} is also in use. In higher dimensions the maximum
degree alone gives bounds. Maehara and R\"odl~\bothcite{MR90} proved that
a graph of maximum degree $\Delta\ge1$ has a faithful unit-distance drawing
in $\RR^{2\Delta}$, and Frankl, Kupavskii and
Swanepoel~\bothcite{FKS20} proved that it has a unit-distance drawing in
$\RR^{\Delta}$, except when $\Delta=3$ and the graph contains
$K_{3,3}$. For $\Delta=3$, \cref{thm:main} lowers the dimension to two
and makes the drawing faithful, under the hypothesis on short cycles.

\paragraph{Snarks.}
\Cref{thm:main} arose from a question about snarks. A \emph{snark} is a
connected cubic graph with no $3$-edge-colouring, and a snark is
\emph{proper} if it has girth at least five and is cyclically
$4$-edge-connected.

\begin{question}\label{q:snarks}
Does every proper snark have a faithful unit-distance drawing in the
plane?
\end{question}

The answer is positive, and neither the colourings nor the connectivity
play a role.

\begin{corollary}\label{cor:snarks}
Every cubic graph of girth at least five, and in particular every
proper snark, has a faithful unit-distance drawing in the plane.
\end{corollary}

\Needspace{5\baselineskip}
In the plane, drawings have been found for families and for single
graphs: \v{Z}itnik, Horvat and Pisanski~\bothcite{ZHP12} drew all
generalised Petersen graphs, and Gerbracht~\bothcite{Ger09} drew the
Heawood graph. Faithful drawings are known for single graphs. Hong and
Ismailescu~\bothcite{HI14} give them for five graphs, among them the
Heawood graph and the Desargues graph, and Ba\v{s}i\'c, G\'evay and
Pisanski~\bothcite{BGP26} found one of the M\"obius--Kantor graph.
Firsching~\bothcite{Fir16} describes three drawings of the Heawood graph
with a mirror symmetry. The second and third are faithful. Tan~\bothcite{Tan25}
independently found the first, which has the simplest coordinates, and
formalised it in Lean. Our drawing starts from this first placement.
Schaefer~\bothcite{Sch13}
proved that deciding whether a graph has a unit-distance drawing is
complete for the existential theory of the reals, so a simple
description of all such graphs is hardly to be expected. Carmi,
Dujmovi\'c, Morin and Wood~\bothcite{CDMW08} list graphs of maximum
degree three among the families for which no non-trivial bounds on the
distance-number are known. In their language, \cref{thm:main} says that
subcubic graphs of girth at least five have degenerate distance-number
at most one.

\paragraph{The hypothesis on short cycles.}
The graph $K_4$ has no unit-distance drawing, and neither has
$K_{2,3}$, because two points of the plane have at most two common
neighbours at distance one. A cubic triangle-free example is the Wagner
graph, the M\"obius ladder on eight vertices; Globus and
Parshall~\bothcite{GP20} list it among the minimal graphs without a
unit-distance drawing. Indeed no M\"obius ladder has such a drawing.
Let its rungs be $a_ib_i$, $1\le i\le k$, and let its other edges be
$a_ia_{i+1}$, $b_ib_{i+1}$ for $i<k$ and $a_kb_1$, $b_ka_1$. In a
unit-distance drawing the points $a_i$ and $b_{i+1}$ are the two points
at distance one from both $a_{i+1}$ and $b_i$, so
$a_i+b_{i+1}=a_{i+1}+b_i$, and all rungs are translates of the vector
$b_1-a_1$. The same argument for the quadrilateral $a_kb_1a_1b_k$ gives
$b_k-a_k=a_1-b_1$. Hence $b_1=a_1$, which is absurd. So cycles of length
four cannot be admitted in \cref{thm:main} without a further condition.
They also separate the two notions of drawing. Let $Q$ be the graph of
the cube with one edge $xy$ removed. It has a unit-distance drawing,
since the cube has one. Four faces of the cube avoid the edge $xy$; in
an injective drawing of $Q$ with unit edges they are rhombi, and the
four resulting relations between the corners give
$p(y)-p(x)=p(y')-p(x')$ for the edge $x'y'$ of the cube opposite to
$xy$. So $x$ and $y$ are at distance one, and $Q$ has no faithful
unit-distance drawing. We conjecture that triangles, on the other hand,
can be admitted (\cref{conj:triangles}).

\paragraph{The method.}
It suffices to prove \cref{thm:main} for connected cubic graphs of
girth at least five (\cref{lem:reduction}). Let $G$ be such a graph.
We choose an independent set $A$ of vertices such that $G-A$ is a
disjoint union of paths, with $|A|$ as small as possible. Such sets
exist by a theorem of Catlin and Lai~\bothcite{CL95} on partitions of the
vertex set into an independent set and a forest. The
vertices in $A$ are called \emph{anchors} and the others \emph{sites}.
A component of $G-A$ with a single vertex is an \emph{isolate}; it has
three neighbours in $A$. The other components are the \emph{path
components}. The two ends of a path component are its \emph{terminals},
with two neighbours in $A$ each, and its remaining vertices are
\emph{inner sites}, with one neighbour in $A$.

The \emph{collapsed configuration} puts every anchor at the origin and
every site on the unit circle. The sites of a path component are placed
along a walk on the vertices of a regular hexagon inscribed in the
circle, so that consecutive sites are at distance one, and every
component of $G-A$ is rotated by an angle of its own, its
\emph{phase}. All edges of $G$ then have length one, but the placement
is far from injective. In Figure~\hyperlink{gp:fig:collapsed}{1} the graph $G-A$ consists of two
paths with four sites each and of an isolate $t$, and the first and the third site of each path share a
point. For walks whose two terminal vectors are non-parallel on each path,
we show that for generic phases the collapsed
configuration is a regular point of the map that sends a placement to
the vector of squared edge lengths (\cref{thm:regular}). Near such a
point the placements with unit edges form a real-analytic manifold $M$,
whose tangent space consists of the infinitesimal flexes. Regular points
and flexes come from rigidity theory, where Asimow and
Roth~\bothcite{AR78} use them to study the rigidity of graphs. On $M$ every
squared distance between two vertices is an analytic function. To
obtain a faithful drawing it suffices to show, for every pair of
non-adjacent vertices, that this function is neither constantly $0$ nor
constantly $1$ near the collapsed configuration. Most pairs are settled
by a first-order test: some flex changes the distance. Here the
minimality of $A$ enters through an exchange argument, which controls
the linear relations between the velocities of the anchors. For the
remaining pairs, which lie on one path component, the distance is
stationary to first order, and we evaluate its second derivative along
curves in $M$, following the second-order analysis that Connelly and
Whiteley~\bothcite{CW96} developed for tensegrity frameworks. For this purpose every path component is wound around
its hexagon as densely as possible: all steps of its walk turn in the
same direction, with one correction when the number of steps is
divisible by three. This makes the second-order forms explicit for
paths of every length. A site and an anchor that are not separated at
first order are reduced to a pair of sites, because two unit circles
have at most two common points.

One obstruction is not removed by generic phases. A \emph{packet} is a
set of four anchors every two of which have a common neighbour, the six
common neighbours being distinct. The
four anchors of a packet have equal velocities in every flex for generic phases. We show
that $A$ can be chosen so that the six common neighbours in every
packet are isolates, unless $G$ is the Petersen graph or the Heawood
graph (\cref{pk:thm-exchange}). These two graphs are drawn explicitly
in \cref{sec:exceptional}; for the Heawood graph we start from the
placement of Firsching and Tan, in which three pairs of non-adjacent
vertices are at distance one, and we separate these pairs by a motion.
Packets of
isolates do occur in minimum sets (\cref{prop:packet-example}). They are handled by a
\emph{two-level configuration}, in which the six isolates of a packet
sit at one point of the unit circle and its four anchors on the unit
circle about that point.

\begin{figure}[htbp]
\hypertarget{gp:fig:collapsed}{}%
\centering
\begin{tikzpicture}[x=10mm,y=10mm,line cap=round,line join=round,
  gpsite/.style={circle,fill=black,inner sep=1.3pt},
  gpanchor/.style={circle,draw=black,fill=white,inner sep=1.5pt,line width=.6pt},
  thin edge/.style={draw=black!55,line width=.45pt},
  path edge/.style={draw=black,line width=1.2pt},
  ghost/.style={draw=black!45,line width=.4pt,dash pattern=on 2pt off 1.6pt},
  lab/.style={font=\footnotesize,inner sep=1.5pt}]
\begin{scope}
\draw[thin edge] (0.0000,1.9000)--(-1.4855,1.1846);
\draw[thin edge] (0.0000,1.9000)--(0.0000,0.9500);
\draw[thin edge] (0.0000,0.9500)--(-0.9262,-0.2114);
\draw[path edge] (-1.4855,1.1846)--(-1.8524,-0.4228);
\draw[thin edge] (-1.4855,1.1846)--(-0.7427,0.5923);
\draw[thin edge] (-0.7427,0.5923)--(-0.4122,-0.8559);
\draw[path edge] (-1.8524,-0.4228)--(-0.8244,-1.7118);
\draw[thin edge] (-1.8524,-0.4228)--(-0.9262,-0.2114);
\draw[thin edge] (-0.9262,-0.2114)--(0.4122,-0.8559);
\draw[thin edge] (-0.8244,-1.7118)--(0.8244,-1.7118);
\draw[path edge] (-0.8244,-1.7118)--(-0.4122,-0.8559);
\draw[thin edge] (-0.4122,-0.8559)--(0.9262,-0.2114);
\draw[thin edge] (0.8244,-1.7118)--(1.8524,-0.4228);
\draw[thin edge] (0.8244,-1.7118)--(0.4122,-0.8559);
\draw[path edge] (0.4122,-0.8559)--(0.7427,0.5923);
\draw[path edge] (1.8524,-0.4228)--(1.4855,1.1846);
\draw[thin edge] (1.8524,-0.4228)--(0.9262,-0.2114);
\draw[thin edge] (0.9262,-0.2114)--(0.0000,0.9500);
\draw[thin edge] (1.4855,1.1846)--(0.0000,1.9000);
\draw[path edge] (1.4855,1.1846)--(0.7427,0.5923);
\draw[thin edge] (0.7427,0.5923)--(-0.7427,0.5923);
\node[gpanchor] at (0.0000,1.9000) {};
\node[gpsite] at (0.0000,0.9500) {};
\node[lab] at (0.3000,1.1700) {$t$};
\node[gpsite] at (-1.4855,1.1846) {};
\node[lab] at (-1.7669,1.4091) {$s_0$};
\node[gpanchor] at (-0.7427,0.5923) {};
\node[gpsite] at (-1.8524,-0.4228) {};
\node[lab] at (-2.2033,-0.5029) {$s_1$};
\node[gpanchor] at (-0.9262,-0.2114) {};
\node[gpsite] at (-0.8244,-1.7118) {};
\node[lab] at (-0.9806,-2.0362) {$s_2$};
\node[gpsite] at (-0.4122,-0.8559) {};
\node[lab] at (-0.7522,-0.7559) {$s_3$};
\node[gpanchor] at (0.8244,-1.7118) {};
\node[gpsite] at (0.4122,-0.8559) {};
\node[lab] at (0.3122,-1.2159) {$s'_3$};
\node[gpsite] at (1.8524,-0.4228) {};
\node[lab] at (2.2033,-0.5029) {$s'_0$};
\node[gpanchor] at (0.9262,-0.2114) {};
\node[gpsite] at (1.4855,1.1846) {};
\node[lab] at (1.7669,1.4091) {$s'_1$};
\node[gpsite] at (0.7427,0.5923) {};
\node[lab] at (1.1027,0.6523) {$s'_2$};
\end{scope}
\begin{scope}[xshift=62mm,x=19mm,y=19mm]
\draw[ghost] (0,0) circle[radius=1];
\draw[thin edge] (0,0)--(0.7660,0.6428);
\draw[thin edge] (0,0)--(-0.1736,0.9848);
\draw[thin edge] (0,0)--(-0.9397,0.3420);
\draw[thin edge] (0,0)--(-0.9848,-0.1736);
\draw[thin edge] (0,0)--(-0.3420,-0.9397);
\draw[thin edge] (0,0)--(0.6428,-0.7660);
\draw[thin edge] (0,0)--(0.9848,-0.1736);
\draw[path edge] (-0.1736,0.9848)--(-0.9397,0.3420);
\draw[path edge] (-0.1736,0.9848)--(0.7660,0.6428);
\draw[path edge] (-0.3420,-0.9397)--(0.6428,-0.7660);
\draw[path edge] (-0.3420,-0.9397)--(-0.9848,-0.1736);
\node[gpsite] at (0.7660,0.6428) {};
\node[gpsite] at (-0.1736,0.9848) {};
\node[gpsite] at (-0.9397,0.3420) {};
\node[gpsite] at (-0.9848,-0.1736) {};
\node[gpsite] at (-0.3420,-0.9397) {};
\node[gpsite] at (0.6428,-0.7660) {};
\node[gpsite] at (0.9848,-0.1736) {};
\node[gpanchor] at (0,0) {};
\node[lab] at (0.17,-0.13) {$A$};
\node[lab] at (-0.2084,1.1818) {$s_0,s_2$};
\node[lab] at (-1.0994,0.4002) {$s_1$};
\node[lab] at (0.8963,0.7521) {$s_3$};
\node[lab] at (-0.4104,-1.1276) {$s'_0,s'_2$};
\node[lab] at (0.7521,-0.8963) {$s'_1$};
\node[lab] at (-1.1522,-0.2032) {$s'_3$};
\node[lab] at (1.1227,-0.1980) {$t$};
\end{scope}
\end{tikzpicture}
\caption{Left: the generalised Petersen graph on $14$ vertices with inner step two; a minimum set of five
anchors is drawn white and the path components are bold. Right: a collapsed configuration of this graph.}
\end{figure}

\paragraph{Organisation.}
\Cref{sec:prelim} contains the reduction to cubic graphs and the tests
on a manifold of placements. \Cref{sec:anchors} treats the collapsed
configuration: regularity, the velocities of the anchors, and a locality
theorem for linear forms that involve a single path component.
\Cref{sec:packets,sec:two-level} deal with packets.
\Cref{sec:dense-general,sec:dense-self} treat the pairs of vertices that
belong to one path component and its anchors. The general case of
\cref{thm:main,thm:regular-drawing} is assembled in \cref{sec:proof},
the two exceptional graphs are drawn in \cref{sec:exceptional}, and
\cref{sec:remarks} contains open problems.

\section{Preliminaries}\label{sec:prelim}

We write $\J$ for the rotation of the plane by $90^\circ$ and
$\Rot{\theta}$ for the rotation by the angle $\theta$, both
counter-clockwise. The scalar product of $x,y\in\RR^2$ is $x\cdot y$.

\subsection{Reduction to connected cubic graphs}

\begin{lemma}\label{lem:reduction}
If every connected cubic graph of girth at least five has a faithful
unit-distance drawing that is a regular placement, then
\cref{thm:main,thm:regular-drawing} hold.
\end{lemma}

\begin{proof}
Let $G$ be a graph of maximum degree at most $3$ with no cycle of length
$3$ or $4$. Regular faithful drawings of the components of $G$,
translated so that vertices of different components are at distance
greater than one, form a regular faithful drawing of $G$. So let $G$ be
connected. Let $H$
be the Petersen graph with one edge subdivided by a new vertex $w$. For
every vertex $v$ of $G$ take $3-\deg v$ disjoint copies of $H$ and join
$v$ to the vertex $w$ of each copy. The resulting graph $G'$ is
connected and cubic. Each edge joining $G$ to a copy of $H$ is a bridge, so every cycle of $G'$
lies in $G$ or in a copy of $H$, and $G'$ has girth at least five. The
graph $G$ is an induced subgraph of $G'$, so the restriction of a
faithful unit-distance drawing $p$ of $G'$ to $V(G)$ is a faithful
unit-distance drawing of $G$. If $p$ is regular, so is the restriction:
the linear forms $q\mapsto(p_u-p_v)\cdot(q_u-q_v)$ belonging to the
edges of $G$ involve only the vertices of $G$, and they are linearly
independent.
\end{proof}

\subsection{Placements with unit edges}

Let $G$ be a graph with vertex set $V$ and edge set $E$. A
\emph{placement} is a point $p=(p_v)_{v\in V}$ of $(\RR^2)^V$; we also
write $p(v)$ for $p_v$. Let $M_G$ be the set of placements in which
every edge has length one. It is the fibre over $(1,\dots,1)$ of the
map $p\mapsto(|p_u-p_v|^2)_{uv\in E}$, whose differential at $p$ sends
$q\in(\RR^2)^V$ to $\bigl(2(p_u-p_v)\cdot(q_u-q_v)\bigr)_{uv\in E}$. An
\emph{infinitesimal flex} at $p$ is a vector $q$ with
\[
 (p_u-p_v)\cdot(q_u-q_v)=0\qquad\text{for every edge }uv,
\]
and $p$ is \emph{regular} if these $|E|$ linear forms in $q$ are
linearly independent, that is, if the differential is surjective. Such a point is a regular point in
the sense of Asimow and Roth \citep{AR78} at which the rank of the differential equals $|E|$. The
implicit function theorem for real-analytic maps gives the following.

\begin{lemma}\label{lem:manifold}
Let $p_0\in M_G$ be regular. Then $p_0$ has an open neighbourhood $B$ in
$M_G$ that is a connected real-analytic manifold of dimension
$2|V|-|E|$. Every point of $B$ is regular, the tangent space of $B$ at
$p_0$ is the space $F$ of infinitesimal flexes at $p_0$, and every
$q\in F$ is the velocity at $p_0$ of an analytic curve in $B$.
\end{lemma}

Such a set $B$ is called a \emph{chart at $p_0$}. When the graph is
fixed we write $M$ for $M_G$. Since $B$ is
connected, an analytic function on $B$ that vanishes on a non-empty
open subset vanishes identically. Hence the zero set of an analytic
function that is not identically zero is closed and nowhere dense in
$B$, and so is a finite union of such sets.

For distinct vertices $x,y$ let $g_{xy}(p)=|p_x-p_y|^2$. A pair
$\{x,y\}$ of non-adjacent vertices is \emph{separated at $p_0$} if
neither $g_{xy}$ nor $g_{xy}-1$ vanishes identically on a chart $B$ at
$p_0$. This does not depend on $B$: two charts at $p_0$ contain a common
chart, and an analytic function that vanishes on the smaller chart
vanishes on the larger. A pair whose distance in $p_0$ is different from
$0$ and from $1$ is separated.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:principle}
Let $p_0\in M_G$ be regular, and suppose that every pair of
non-adjacent vertices is separated at $p_0$. Then the faithful
unit-distance drawings of $G$ are dense in every chart at $p_0$, and
every point of each such chart is regular.
\end{lemma}

\begin{proof}
Let $B$ be a chart. Outside a closed nowhere dense subset of $B$ we
have $g_{xy}\notin\{0,1\}$ for all non-adjacent $x,y$, and adjacent
vertices are at distance one. So such a placement is injective and
faithful.
\end{proof}

We use two tests to show that a pair is separated. Let $p_0$ be
regular, $B$ a chart at $p_0$ and $F$ the space of flexes at $p_0$.

\begin{lemma}[first-order test]\label{lem:first-order}
Let $x,y$ be non-adjacent vertices.
\begin{enumerate}
\item[\textup{(a)}] If $|p_0(x)-p_0(y)|=1$ and
$(p_0(x)-p_0(y))\cdot(q_x-q_y)\neq0$ for some $q\in F$, then $\{x,y\}$
is separated at $p_0$.
\item[\textup{(b)}] If $p_0(x)=p_0(y)$ and $q_x\ne q_y$ for some
$q\in F$, then $\{x,y\}$ is separated at $p_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\gamma$ be an analytic curve in $B$ with $\gamma(0)=p_0$ and
$\gamma'(0)=q$. In (a) the derivative of $g_{xy}\circ\gamma$ at $0$ is
$2(p_0(x)-p_0(y))\cdot(q_x-q_y)\neq0$. In (b) we have
$g_{xy}(\gamma(t))=t^2|q_x-q_y|^2+O(t^3)$. In both cases
$g_{xy}\circ\gamma$ is not constant, and its values near $t=0$ are
close to $1$ in (a) and close to $0$ in (b).
\end{proof}

When the linear form in (a) vanishes on $F$, the second derivative of
$g_{xy}$ along a curve in $B$ depends only on the velocity of the
curve. This is a case of the second-order analysis of Connelly and
Whiteley \citep{CW96}, and we include the short proof.

\begin{lemma}[second-order form]\label{lem:second-order}
Let $x,y$ be distinct non-adjacent vertices with
$|p_0(x)-p_0(y)|=1$ such that
$(p_0(x)-p_0(y))\cdot(q_x-q_y)=0$ for all $q\in F$. Then there are
unique reals $\lambda_e$, $e\in E$, such that
\begin{equation}\label{eq:multipliers}
 (p_0(x)-p_0(y))\cdot(q_x-q_y)
   =\sum_{e=uv\in E}\lambda_e\,(p_0(u)-p_0(v))\cdot(q_u-q_v)
 \qquad\text{for all }q\in(\RR^2)^V,
\end{equation}
and for every $C^2$ curve $\gamma$ in $M_G$ with $\gamma(0)=p_0$ and
$\gamma'(0)=q$,
\begin{equation}\label{eq:H}
 \frac{d^2}{dt^2}\Big|_{t=0}g_{xy}(\gamma(t))
  =H_{xy}(q):=2|q_x-q_y|^2-2\sum_{e=uv\in E}\lambda_e\,|q_u-q_v|^2 .
\end{equation}
If the quadratic form $H_{xy}$ is not identically zero on $F$, then
$\{x,y\}$ is separated at $p_0$.
\end{lemma}

\begin{proof}
The space $F$ is the common kernel of the $|E|$ independent forms on the
right of \eqref{eq:multipliers}; this gives the multipliers and their
uniqueness. Differentiating $|\gamma_u-\gamma_v|^2=1$ twice at $t=0$ we
get $(p_0(u)-p_0(v))\cdot(\gamma''_u-\gamma''_v)=-|q_u-q_v|^2$ for every
edge $uv$, where $\gamma''=\gamma''(0)$. The left-hand side of
\eqref{eq:H} is $2|q_x-q_y|^2+2(p_0(x)-p_0(y))\cdot(\gamma''_x-\gamma''_y)$,
and \eqref{eq:multipliers}, applied to the vector $\gamma''$, gives
\eqref{eq:H}. If $H_{xy}(q)\neq0$ for some $q\in F$, an analytic curve in
$B$ with velocity $q$ shows that $g_{xy}$ is not constant on $B$; its
values near $p_0$ are close to $1$.
\end{proof}

\section{Anchors, the collapsed configuration and generic flexes}\label{sec:anchors}

Throughout this section $G$ is a connected simple cubic graph of girth at least
five. Bridges are allowed, and nothing is assumed about cyclic connectivity or
about edge colourings. Since $G$ has no $4$-cycle, two distinct vertices have at
most one common neighbour. This fact is used so often that we refer to it as
\emph{the girth condition}.

\subsection{A minimum set of anchors}

\begin{lemma}\label{lem:A-exists}
$G$ has an independent set $A$ such that $G-A$ is a linear forest.
\end{lemma}

\begin{proof}
By a theorem of Catlin and Lai~\citep{CL95}, the vertex set of a connected graph of maximum degree three
other than $K_4$ has a partition into a maximum independent set $S$ and a set that induces a forest.
We apply it to $G$. A maximum independent set is maximal, so every vertex outside $S$ has a neighbour in $S$, and the forest
$G-S$ has maximum degree at most two.
\end{proof}

\emph{From now on $A$ denotes an independent set of minimum cardinality subject to
the condition that $G-A$ is a linear forest.} We call such a set a \emph{minimum set}. If $G-A$ has $c$
components, it has $|V(G)|-|A|-c$ edges, and the other $3|A|$ edges of $G$ meet $A$; hence
$4|A|=|V(G)|+2c$, and a minimum set is one for which the linear forest has the fewest components. The vertices in
$A$ are the \emph{anchors} and the other vertices are the \emph{sites}. A component of $G-A$ with a
single vertex is an \emph{isolate}, and the other components are the \emph{path components}. The two
ends of a path component are its \emph{terminals}, and its other vertices are \emph{inner sites}. Every site has at least one anchor neighbour, because
$G-A$ has maximum degree at most two. Let $T$ be the set of all
terminals and isolates. For $t\in T$ let $N_t$ be the set of its anchor neighbours,
so $|N_t|=2$ for a terminal and $|N_t|=3$ for an isolate. By the girth condition
\begin{equation}\label{eq:one-common}
 |N_t\cap N_{t'}|\le1\qquad(t,t'\in T,\ t\neq t').
\end{equation}
The two terminals of one path component are called \emph{mates}. An anchor is
\emph{rigid} if all its neighbours belong to $T$, that is, if it is adjacent to no inner site.

\begin{lemma}[exchange]\label{lem:exchange}
Let $t\in T$. Suppose that either all anchors in $N_t$ are rigid, or $t$ is an isolate,
two anchors in $N_t$ are rigid and the third is adjacent to exactly one inner site.
Then there are an integer $k\ge1$, distinct rigid anchors $x_1,\dots,x_k\in N_t$ and distinct path components
$P_1,\dots,P_k$ not containing $t$, such that $P_i$ has one terminal adjacent to $x_i$
and the other adjacent to $x_{i+1}$ (indices modulo $k$). In particular the two
neighbours of $x_i$ other than $t$ are terminals.
\end{lemma}

\begin{proof}
In the second case let $r\in N_t$ be the anchor that is not rigid and $v$ its inner neighbour. Put
$A'=(A\setminus N_t)\cup\{t\}$ in the first case and $A'=(A\setminus N_t)\cup\{t,v\}$
in the second. Then $|A'|<|A|$. The set $A'$ is independent: all anchor
neighbours of $t$ have been removed, the only anchor neighbour of $v$ is $r$, and $v$ is
not adjacent to $t$, since $t,r,v$ would form a triangle.

Every vertex outside $A'$ has a neighbour in $A'$. This is clear for the vertices in $N_t$. A site
$w\neq t$ has at most one neighbour in $N_t$ by the girth condition. If all
anchor neighbours of $w$ are in $N_t$, then $w$ is an inner site adjacent to an
anchor in $N_t$, so $w=v\in A'$. Hence $G-A'$ has maximum degree at most two. Since
$|A'|<|A|$, it is not a linear forest, and it contains a cycle $Z$. As $G-A$ is acyclic, $Z$ contains anchors from $N_t$.

Let $x\in Z\cap N_t$. The two neighbours of $x$ other than $t$ lie on $Z$, so they are outside
$A'$ and have degree two in $G-A'$. In the second case this shows $x\neq r$. So $x$ is
rigid and its neighbours are in $T$. An isolate $w\ne t$ adjacent to $x$ keeps two of its
anchor neighbours in $A'$ and has degree one in $G-A'$; hence the two neighbours of $x$ on
$Z$ are terminals. Follow $Z$ from $x$ through such a terminal $w$. The other anchor
neighbour of $w$ is in $A'$, so $Z$ continues along the path component of $w$. The inner sites of
this component that are outside $A'$ have no neighbour in $N_t$, and in the second case the component does not contain $v$,
because every vertex of $Z$ has two neighbours on $Z$. So $Z$ runs through the
whole component to its other terminal and passes from there to an anchor in
$N_t$. Thus $Z$ is a cyclic sequence of anchors $x_1,\dots,x_k\in N_t$ and path components
$P_1,\dots,P_k$ as described. No $P_i$ contains $t$, since $t\in A'$.
\end{proof}

A rigid anchor is called a \emph{source} if exactly one of its neighbours is an
isolate, and a \emph{relay} if its neighbours are three terminals two of which are mates.
Let $x$ be a source or a relay. The two terminals adjacent to a source, and the two mates adjacent to a
relay, are said to be \emph{outgoing} at $x$. The third terminal at a relay is its
\emph{entry}.

\begin{lemma}\label{lem:locks}
\begin{enumerate}
\item[(a)] Let $t$ be a terminal whose anchors $x,y$ are both rigid. Then either one of $x,y$ is a
relay with entry $t$, or the neighbours of $x$ and $y$ are all terminals, and the two neighbours of
$x$ other than $t$ are the mates of the two neighbours of $y$ other than $t$. In the
second case neither $x$ nor $y$ is a relay.
\item[(b)] Let $t$ be a terminal whose anchors $x,y$ are both rigid. If $x$ is adjacent to an isolate, or $x$ is a relay and $t$ is
outgoing at $x$, then $y$ is a relay with entry $t$.
\item[(c)] Let $t$ be an isolate such that two of its anchors are rigid and the third is adjacent to at most
one inner site. Then $N_t$ contains a source.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply Lemma~\ref{lem:exchange}. If $k=1$, then $x_1$ is a relay with entry
$t$. If $k=2$, each of $P_1,P_2$ has one terminal adjacent to $x$ and one adjacent to
$y$. In this case the mate of a neighbour $w\neq t$ of $x$ is adjacent to $y$ and
different from $t$, and it is not adjacent to $x$, since $x$ and $y$ have only $t$ in common. The mate of
$t$ is adjacent to neither $x$ nor $y$, since $t\notin P_1\cup P_2$. So no two neighbours of $x$ are mates, and the same holds for
$y$.

(b) In both cases the two neighbours of $x$ other than $t$ are not mates of each other: one of them is an isolate, or
one of them is the mate of $t$. So $x$ is not a relay with entry $t$. The second alternative of (a) is
impossible, since in it $x$ is adjacent to no isolate and is not a relay. Hence $y$ is a relay with entry $t$.

(c) This is Lemma~\ref{lem:exchange}: $x_1$ is a source.
\end{proof}

The next lemma turns (b) into a counting argument.

\Needspace{4\baselineskip}
\begin{lemma}[propagation]\label{lem:propagation}
Let $I$ be a set of incident pairs $(t,a)$, $t\in T$, $a\in N_t$; pairs in
$I$ are called active. Let $R_0$ be a non-empty set of sources and relays. Let
$R$ be the smallest set containing $R_0$ with the following property: if
$v\in R$, the terminal $t$ is outgoing at $v$, $N_t=\{v,w\}$, the anchor $w$ is rigid and $(t,v),(t,w)\in I$, then
$w\in R$. A \emph{stop} is a pair $(t,v)$ with $v\in R$ and $t$ outgoing at $v$ such that,
with $N_t=\{v,w\}$, the anchor $w$ is not rigid or one of $(t,v),(t,w)$ is not in $I$.
Then all elements of $R$ are sources and relays, and the number of stops is at least $|R|$. If
$R_0$ consists of sources, the number of stops is exactly $|R|+|R_0|$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:locks}(b) every anchor that enters $R$ in the process is a relay, and it is entered
through its entry. There are $2|R|$ pairs $(t,v)$ with $v\in R$ and $t$ outgoing at $v$. The pairs that
are not stops lead to relays in $R$, and different pairs lead to different relays, because a relay has only one
entry and the entry has only one other anchor. So there are at most $|R|$ of them. If $R_0$
consists of sources, then no element of $R_0$ is a relay and every element of
$R\setminus R_0$ is reached, so there are exactly $|R|-|R_0|$ of them.
\end{proof}

\subsection{The collapsed configuration and its flexes}

For every path component $s_0\dots s_m$ we choose a hexagon walk
$u_0,\dots,u_m$, $u_{j+1}=\Rot{\sigma_j60^\circ}u_j$, $\sigma_j=\pm1$, such that
\begin{equation}\label{eq:nonparallel}
 u_0\ \text{and}\ u_m\ \text{are not parallel,}
\end{equation}
that is, $\sigma_0+\dots+\sigma_{m-1}\not\equiv0\pmod3$. The walk is fixed up to a rotation, the \emph{phase} of the component. The
phase of an isolate $s$ is the direction of $u_s$. The phases of different components are independent parameters, and the phase space is a
torus. The collapsed configuration $p_0$ has all anchors at the origin and every site $s$ at $u_s$. All
edges of $G$ have length one in $p_0$.

\begin{lemma}\label{lem:flexes}
Write $q_a=U_a$ for $a\in A$ and $q_s=X_su_s+Y_s\J u_s$ for a site $s$. Then
$q$ is an infinitesimal flex at $p_0$ if and only if
\begin{equation}\label{eq:flex-spoke}
 X_s=u_s\cdot U_a\qquad\text{for every edge } sa,\ a\in A,
\end{equation}
and, for consecutive sites $s,s'$ of a path component with $u_{s'}=\Rot{\sigma60^\circ}u_s$,
\begin{equation}\label{eq:flex-path}
 X_s+X_{s'}=\sigma\sqrt3\,(Y_s-Y_{s'}).
\end{equation}
Consequently $q\mapsto\bigl((U_a)_{a\in A},(Y_s)_s\bigr)$, where $s$ runs through one chosen site of every component of
$G-A$, is a bijection from the space of flexes onto $K\times\RR^{c}$. Here $c$ is the number of
components of $G-A$ and
\begin{equation}\label{eq:K}
 K=\{U\in(\RR^2)^A:\ u_t\cdot(U_a-U_b)=0\ \text{ for all } t\in T,\ a,b\in N_t\}.
\end{equation}
For each $t\in T$ let $|N_t|-1$ of the equations in \eqref{eq:K} be chosen that imply the others, and call these $\sum_{t\in T}(|N_t|-1)$
equations the \emph{terminal rows}. Then $p_0$ is regular if and only if the terminal rows are
linearly independent.
\end{lemma}

\begin{proof}
For an edge $sa$ we have $(u_s-0)\cdot(q_s-U_a)=X_s-u_s\cdot U_a$. For consecutive
sites, $u_{s'}=\frac12u_s+\frac{\sigma\sqrt3}2\J u_s$ and $u_s=\frac12u_{s'}-\frac{\sigma\sqrt3}2\J u_{s'}$, hence
\[
 (u_s-u_{s'})\cdot(q_s-q_{s'})
 =X_s-\bigl(\tfrac12X_{s'}-\tfrac{\sigma\sqrt3}2Y_{s'}\bigr)
   -\bigl(\tfrac12X_s+\tfrac{\sigma\sqrt3}2Y_s\bigr)+X_{s'}
 =\tfrac12(X_s+X_{s'})-\tfrac{\sigma\sqrt3}2(Y_s-Y_{s'}).
\]
This proves the first assertion. Values $X_s$ satisfying \eqref{eq:flex-spoke} exist if and
only if $U\in K$, and then they are determined by $U$. By \eqref{eq:flex-path} the values $Y$ along a
component are determined by $X$ and one of them. This proves the bijection.

Let $n$ be the number of sites and $\rho$ the number of terminal rows. A site $s$ has
$1$, $2$ or $3$ anchor neighbours according as it is inner, a terminal or an isolate, so
$3|A|=n+\rho$, and $G-A$ has $n-c$ edges. Hence
$|E|=2n+\rho-c$ and $2|V|-|E|=2|A|-\rho+c$. The configuration $p_0$ is regular if and only if the
space of flexes has dimension $2|V|-|E|$, that is, $\dim K=2|A|-\rho$. This means that the $\rho$ terminal rows are independent.
\end{proof}

We shall need the same linear system for parts of $T$. For $T'\subseteq T$ let $K(T')$ be the space of
all $U\in(\RR^2)^A$ with $u_t\cdot(U_a-U_b)=0$ for $t\in T'$, $a,b\in N_t$. So $K(T)=K$, and $K(T)\subseteq K(T')$.

A \emph{load} is an element $W\in(\RR^2)^A$. It acts on $(\RR^2)^A$ by
$W\cdot U=\sum_aW_a\cdot U_a$, and we say that $W$ vanishes on $K(T')$ if $W\cdot U=0$ for all
$U\in K(T')$. For $w\in\RR^2$ and $a\in A$ let $w[a]$ be the load with component $w$ at $a$ and zero elsewhere.

\paragraph{Genericity.} A property holds \emph{for generic phases} if it holds outside a proper
real-analytic subset of the torus of phases. If a statement involves an additional parameter
in a connected real-analytic manifold, ``generic'' refers to the product. A finite intersection of generic sets is generic. A
proper analytic subset of a connected analytic manifold has measure zero, so by Fubini's theorem a property that holds generically
on a product $\Phi\times\Psi$ holds, for almost every $\varphi\in\Phi$, for almost every $\psi\in\Psi$. For a matrix that depends
analytically on the parameters, the set where its rank is below its maximal value is a proper analytic
subset. We use this for the matrix formed by the rows belonging to $T'$ and one more row, given by a load $W$ that depends analytically on the
parameters. If these rows are independent for one choice of the parameters, then for generic parameters the rows belonging to $T'$ are independent and $W$ does not vanish on $K(T')$. Otherwise
$W$ vanishes on $K(T')$ for every choice of the parameters for which the rows belonging to $T'$ are independent.

For generic phases the vectors $u_t$, $t\in T$, are pairwise non-parallel: for mates this is
\eqref{eq:nonparallel}, and otherwise the phases are independent. We always assume this.

\subsection{Dependences}

Linear dependences of rows are described by coefficients on incidences. A \emph{label} is an object $\lambda$ with a
unit vector $u_\lambda$ and a finite set $N_\lambda$ of anchors, $|N_\lambda|\geq2$; every $t\in T$ is a label. A
\emph{dependence} of a finite set $\Lambda$ of labels is a family of reals
$c=(c_{\lambda,a})$, $\lambda\in\Lambda$, $a\in N_\lambda$, with
\begin{equation}\label{eq:dep}
 \sum_{a\in N_\lambda}c_{\lambda,a}=0\quad(\lambda\in\Lambda),\qquad
 \sum_{\lambda:\,a\in N_\lambda}c_{\lambda,a}u_\lambda=0\quad(a\in A).
\end{equation}
A family satisfying the first condition in \eqref{eq:dep} corresponds to a linear combination of the rows
$u_\lambda\cdot(U_a-U_b)$, $a,b\in N_\lambda$, and the left-hand side of the second condition is the component at $a$ of the resulting load. Hence:
\begin{itemize}
\item a load $W$ vanishes on $K(T')$ if and only if there are $c_{t,a}$, $t\in T'$, $a\in N_t$, with $\sum_{a\in N_t} c_{t,a}=0$ for all $t\in T'$ and
$\sum_{t}c_{t,a}u_t=W_a$ for all $a$;
\item the terminal rows belonging to $T'$ are linearly independent if and only if $c=0$ is the only dependence of $T'$.
\end{itemize}

Given a dependence, we call the incidence $(\lambda,a)$, the label $\lambda$ and the anchor $a$ \emph{active} if $c_{\lambda,a}\ne0$. An
active label has at least two active incidences. If the labels have pairwise non-parallel directions, an active anchor has at
least three active incidences, because two non-parallel vectors are independent. In particular:
\begin{equation}\label{eq:trivalent}
\begin{minipage}{0.86\textwidth}
if the labels at an active anchor $a$ all belong to $T$, then $a$ is rigid and exactly its three incidences are active.
\end{minipage}
\end{equation}
An active label with exactly two active incidences is called an \emph{edge label}; its two
coefficients are opposite, and we regard it as an edge joining the two anchors. By \eqref{eq:one-common} the graph of the edge
labels in $T$ is simple. An isolate with three active incidences is called \emph{full}.

\begin{lemma}[circuits]\label{lem:circuit}
Let $\Lambda$ be a set of labels of two kinds: labels that have the direction $u_t$ of an element $t$ of $T$, which depends on the
phase of the component of $t$, distinct labels belonging to distinct elements of $T$; and further labels each of which carries an
independent phase of its own. Let $k\ge3$ and let $c=(c_{\lambda,a})$, $\lambda\in\Lambda$, $a\in N_\lambda$, be a family of reals.
Suppose that there are distinct anchors $x_1,\dots,x_k$ and distinct labels $e_1,\dots,e_k$ (indices modulo $k$) such that
\begin{enumerate}
\item[(i)] $e_i$ is active exactly at $x_i$ and $x_{i+1}$, with $c_{e_i,x_i}+c_{e_i,x_{i+1}}=0$; exactly three incidences are active at $x_i$, belonging to $e_{i-1}$, $e_i$ and a third label $g_i$; and the second condition in \eqref{eq:dep} holds at $a=x_i$;
\item[(ii)] no two labels are both active at $x_i$ and at $x_j$ for any $i\ne j$.
\end{enumerate}
Then the phases belong to a proper real-analytic subset that depends only on the labels
$e_i,g_i$.
\end{lemma}

For a dependence of a set $\Lambda\subseteq T$, condition (i) says that $e_1,\dots,e_k$ are edge labels forming a cycle through
anchors with exactly three active incidences.

\begin{proof}
Let $\theta_\lambda$ be the angle of $u_\lambda$ modulo $\pi$. We identify a label of the first kind with the corresponding
element of $T$. By the second condition in \eqref{eq:dep} at $x_i$,
\[
 |c_{e_i,x_i}|\,|\sin(\theta_{e_i}-\theta_{g_i})|
   =|c_{e_{i-1},x_i}|\,|\sin(\theta_{e_{i-1}}-\theta_{g_i})| ,
\]
and $|c_{e_i,x_i}|=|c_{e_i,x_{i+1}}|$. Multiplying over $i$ and cancelling the coefficients, which are non-zero, we get
\begin{equation}\label{eq:product}
 \prod_{i=1}^k\sin^2(\theta_{e_{i-1}}-\theta_{g_i})=\prod_{i=1}^k\sin^2(\theta_{e_i}-\theta_{g_i}).
\end{equation}
We show that \eqref{eq:product} is not an identity in the phases. Suppose it is.
If $\lambda\in T$ is a terminal, let $\bar\lambda$ be its mate, and let
$\delta(\lambda)=\theta_{\bar\lambda}-\theta_\lambda\in\{\pi/3,-\pi/3\}$ modulo $\pi$. This is a constant, and $\delta(\bar\lambda)=-\delta(\lambda)$. Call $\{e_{i-1},g_i\}$ a left pair
and $\{e_i,g_i\}$ a right pair. The two labels in such a pair are distinct. The corresponding factor
in \eqref{eq:product} is a non-zero constant if they are mates; otherwise their phases are independent.

(1) \emph{Let $\{\lambda,\mu\}$ be a left pair whose labels are not mates. Then $\lambda$ and $\mu$ are
terminals, $\{\bar\lambda,\bar\mu\}$ is a right pair, and $\delta(\lambda)=\delta(\mu)$. The same holds with left and right
interchanged.} The zero set of the corresponding factor is given by $\theta_\lambda=\theta_\mu$ modulo $\pi$. On a connected component $\Xi$ of it the right-hand side of
\eqref{eq:product} vanishes, so one of its factors vanishes identically on the connected manifold $\Xi$. Let it belong to the right pair
$\{\lambda',\mu'\}$. The only relation between the phases on $\Xi$ is that the phases of $\lambda$ and $\mu$
have a fixed difference. Hence, after exchanging names, $\lambda'$ has the same phase as $\lambda$ and $\mu'$ the same as
$\mu$, that is, $\lambda'\in\{\lambda,\bar\lambda\}$ and $\mu'\in\{\mu,\bar\mu\}$, and
$\theta_{\lambda'}-\theta_{\mu'}=\theta_\lambda-\theta_\mu$. As $\delta(\lambda)$ and $\delta(\mu)$ are non-zero modulo $\pi$, either
$(\lambda',\mu')=(\lambda,\mu)$, or $(\lambda',\mu')=(\bar\lambda,\bar\mu)$ and $\delta(\lambda)=\delta(\mu)$. In the first case
$\{e_{i-1},g_i\}=\{e_j,g_j\}$ for some $i,j$. By (ii) we get $i=j$, hence $e_{i-1}=e_i$, a contradiction. The second case is the assertion. The proof for right pairs is the same.

(2) \emph{No left or right pair consists of mates.} Suppose $g_i=\bar e_i$. The left pair $\{e_{i-1},g_i\}$ does not consist of mates, because
the only mate of $g_i$ is $e_i$. By (1) the labels $\bar e_{i-1}$ and $\bar g_i=e_i$ form a right pair $\{e_j,g_j\}$. Since $e_i$ is active only at $x_i$ and $x_{i+1}$, we
have $j\in\{i,i+1\}$. For $j=i$ we get $\bar e_{i-1}=g_i=\bar e_i$, which is false. For $j=i+1$ we get
$e_i\in\{e_{i+1},g_{i+1}\}$, which is false. The case $g_i=\bar e_{i-1}$ is the same with the
orientation reversed.

By (1) and (2) all labels $e_i,g_i$ are terminals and $\delta(e_{i-1})=\delta(g_i)=\delta(e_i)$ for every $i$. So $\delta$
has the same value at all labels $e_i,g_i$. By (1) $\bar e_1$ is also one of these labels, and
$\delta(\bar e_1)=-\delta(e_1)$. Hence $2\delta(e_1)=0$ modulo $\pi$, which is false.
\end{proof}

There are finitely many choices of labels in Lemma~\ref{lem:circuit}. For generic phases there is therefore no
dependence containing a circuit as in the lemma. If all labels active at the $x_i$ belong to $T$, then (ii) holds by \eqref{eq:one-common}.

\subsection{Regularity}

\begin{theorem}\label{thm:regular}
For every choice of hexagon walks satisfying \eqref{eq:nonparallel} and for generic phases, the terminal rows are linearly independent,
and the collapsed configuration $p_0$ is a regular point.
\end{theorem}

\begin{proof}
Let the phases be generic and suppose that $T$ has a dependence $c\ne0$. By \eqref{eq:trivalent} every
active anchor is rigid and all its incidences are active.

Suppose that an isolate $t$ is full. Its three anchors are rigid, and by Lemma~\ref{lem:locks}(c) one of them
is a source $v$. Apply Lemma~\ref{lem:propagation} with $R_0=\{v\}$ and with the active incidences of $c$. If $w\in R$ is active and
$t'$ is outgoing at $w$, then $(t',w)$ is active, so the terminal $t'$ is active at its other anchor, which is active and therefore rigid. By induction all
elements of $R$ are active and there are no stops. This contradicts the lemma, which gives $|R|+1$ stops.

So every active label is an edge label. The active anchors and labels form a non-empty finite simple graph
that is cubic by \eqref{eq:trivalent}. It contains a cycle, and this contradicts Lemma~\ref{lem:circuit}. The last assertion
is Lemma~\ref{lem:flexes}.
\end{proof}

If the terminal rows are independent, then so are the rows belonging to any subset $T'\subseteq T$.

\subsection{Packets and the velocities of two anchors}

\begin{definition}\label{def:packet}
A \emph{packet} is a set $Q$ of four anchors such that every two distinct anchors $a,b\in Q$ have a
common neighbour $t_{ab}$ and the six sites $t_{ab}$ are distinct. These are the \emph{sites of the
packet}. A set $T'\subseteq T$ \emph{contains} the packet if it contains its six sites.
\end{definition}

A site $t_{ab}$ has at least two anchor neighbours, so it belongs to $T$. All three neighbours of an anchor in $Q$ are sites of the packet, so these anchors are rigid.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:packet-structure}
Let $Q$ be a packet. Either its six sites are isolates, or they are terminals and $t_{ab}$, $t_{cd}$ are mates
whenever $Q=\{a,b,c,d\}$.
\end{lemma}

\begin{proof}
We show first that no terminal among the sites is the entry of a relay in $Q$. Suppose there is such a relay $y$. Apply Lemma~\ref{lem:propagation} with $R_0=\{y\}$ and all incidences
active. If $v\in R\cap Q$, then the terminals outgoing at $v$ are sites of the packet, and their other anchors are in $Q$ and rigid. So $R\subseteq Q$ and there are no stops, a contradiction.

If the sites are neither all isolates nor all terminals, some $x\in Q$ is adjacent to an isolate and to a
terminal $t_{xy}$, because the complete graph on $Q$ is connected. By Lemma~\ref{lem:locks}(b) $y$ is a relay with entry $t_{xy}$, a contradiction. Let all sites be terminals. By
Lemma~\ref{lem:locks}(a), applied to $t_{ab}$, the mates of $t_{ac},t_{ad}$ are $t_{bc},t_{bd}$ in some order. The mate of $t_{ac}$ is
not $t_{bc}$, since otherwise $c$ would be a relay. So $t_{ac},t_{bd}$ are mates. By symmetry this holds for every partition of $Q$ into two pairs.
\end{proof}

\begin{theorem}\label{thm:separation}
Let the hexagon walks satisfy \eqref{eq:nonparallel}, let $T'\subseteq T$, and let $x\ne y$ be anchors. If $x,y$ belong to a packet contained in $T'$, then
$U_x=U_y$ for all $U\in K(T')$ and generic phases. Otherwise, for generic phases there is $U\in K(T')$ with $U_x\ne U_y$.
\end{theorem}

\begin{proof}
Let $Q$ be a packet contained in $T'$. The six equations $u_{t_{ab}}\cdot(U_a-U_b)=0$, $a,b\in Q$, involve only the vectors $U_a$, $a\in Q$, and are independent by
Theorem~\ref{thm:regular}. So their solutions on $(\RR^2)^Q$ form a space of dimension two, which consists of the constant vectors. This proves the first assertion.

For the second we introduce a label $*$ with $N_*=\{x,y\}$ and an independent phase, so that $u_*=n$ is an arbitrary unit
vector. \emph{Suppose that the second assertion is false.} Then, for all phases with independent terminal rows, $U_x=U_y$ holds on $K(T')$, and the load $n[x]-n[y]$ vanishes on $K(T')$ for
all $n\in\RR^2$. Thus there are unique reals $c_{t,a}=c_{t,a}(n)$, $t\in T'$, with
\begin{equation}\label{eq:load-n}
 \sum_{a\in N_t}c_{t,a}=0,\qquad \sum_tc_{t,a}u_t=n[x]_a-n[y]_a ,
\end{equation}
and they depend linearly on $n$. Together with $c_{*,x}=-1$, $c_{*,y}=1$ they form a dependence of $T'\cup\{*\}$. We choose the phases and, for these phases,
almost every $n$ so that all generic conditions below hold. In particular $n$ is parallel to no $u_t$. All statements about activity up to
\eqref{eq:only-edges} refer to such an $n$.

\smallskip
\emph{Activity.} An active anchor other than $x,y$ is rigid with exactly three active incidences, by \eqref{eq:trivalent}. The anchors $x,y$ are active, and each has at least two active
incidences with labels in $T'$. If such an anchor is not rigid, it has exactly two of them, and it is adjacent to exactly one inner site. If it is rigid, it has two or three.
Therefore every full isolate $g$ satisfies the hypothesis of Lemma~\ref{lem:locks}(c), unless $x$ and $y$ both belong to $N_g$ and are both not rigid; in all other cases
$N_g$ contains a source, which is active.

\smallskip
\emph{Stops.} Let $R_0$ be a set of active sources, and let $R$ be as in Lemma~\ref{lem:propagation} with the active incidences.
Then all elements of $R$ are active and rigid. A stop $(t,v)$ is of one of two kinds. If $(t,v)$ is not active, then $v\in\{x,y\}$, the anchor $v$ is
rigid, and $(t,v)$ is its only inactive incidence. If $(t,v)$ is active, then $t$ is active at its other anchor $w$ too, so $w$ is not rigid, $w\in\{x,y\}$, and we call the stop an \emph{exit} to
$w$. Hence:
\begin{equation}\label{eq:stops}
\begin{minipage}{0.86\textwidth}
the number $|R|+|R_0|$ of stops is at most the number of rigid anchors in $\{x,y\}\cap R$ plus the number of exits, and there are at most two exits to each anchor in $\{x,y\}$ that is not rigid.
\end{minipage}
\end{equation}
Two exits from the same anchor $v$ to the same anchor $w$ are impossible by the girth condition.

\smallskip
\emph{There is no full isolate.} Suppose that there is one.

\emph{Case 1: $x$ and $y$ are rigid.} Let $v$ be a source in $N_g$ for a full isolate $g$ and $R_0=\{v\}$. There are no exits, so
$|R|+1\le|\{x,y\}\cap R|\le |R|$, a contradiction.

\emph{Case 2: exactly one of $x,y$ is rigid.} Let $z$ be the rigid one and $y$ the other. Every full isolate contains a source. Let $R_0$ contain one source from each full isolate; these are distinct, because a source is
adjacent to only one isolate. By \eqref{eq:stops} we have $|R|+|R_0|\le3$. So $|R_0|=1$, there is exactly one full isolate $g$, and $R_0=\{v\}$, $v\in N_g$, $|R|\le2$. If all stops
were exits to $y$, there would be at most two, hence $|R|=1$ and there would be two exits from $v$ to $y$, which is impossible. So $z\in R$ and $z$ has an inactive incidence. Thus $z$ has exactly two active incidences with labels in $T'$, and so does $y$.

If $|R|=1$, then $z=v$. One of its outgoing terminals is inactive at $z$, and the other, $t$, gives an exit to $y$. The labels active at $z$ are $*,g,t$, and those active at
$y$ are $*,t$ and a further label $f$. By the girth condition $y\notin N_g$, so $f\neq g$ is an edge label. Consider the graph $F$ whose vertices are the active anchors other than $z$ and whose edges are the edge labels in $T'$ except $t$.
In $F$ the anchor $y$ has degree one, the two anchors in $N_g\setminus\{z\}$ have degree two, and all others have degree three.

If $|R|=2$, there are three stops, namely one inactive incidence at $z$ and two exits to $y$, from different anchors. If $z$ were equal to $v$, both exits would start at the other element of $R$. So
$R=\{v,z\}$, and there are terminals $t_1,t_2,t$ with $N_{t_1}=\{v,z\}$, $N_{t_2}=\{v,y\}$ and $N_t=\{z,y\}$. The labels active at $v,z,y$ are
$\{g,t_1,t_2\}$, $\{*,t_1,t\}$ and $\{*,t_2,t\}$. By the girth condition $z,y\notin N_g$. Let $F$ be the graph on the active anchors other than $v,z,y$ whose edges are the edge labels in $T'$ with both ends in this vertex set. It contains the two anchors in $N_g\setminus\{v\}$, which have degree two, and all other vertices have degree three.

In both situations $F$ is non-empty and has at most one vertex of degree one and none of degree zero, so it contains a cycle. Its vertices of degree less than two are not on the cycle, so $x,y$ are not on it. All labels active at its vertices are in $T$, and exactly three are active at each vertex. This contradicts Lemma~\ref{lem:circuit}.

\emph{Case 3: neither $x$ nor $y$ is rigid.} Then each of $x,y$ has exactly two active incidences with labels in $T'$, and these are its only incidences with elements of $T$. All active anchors have exactly three active incidences, including those with $*$.

Suppose first that $x$ and $y$ have no common neighbour in $T$. Then every full isolate contains a source; let $R_0=\{v\}$ for one of them. All stops are exits, and there are $|R|+1$ of them. Consider the graph with vertex set $R\cup\{x,y\}$, whose edges are the edge labels given by the
$|R|-1$ outgoing pairs that are not stops, the $|R|+1$ exits, and $*$. It is simple, it has $|R|+2$ vertices and $2|R|+1\ge|R|+2$ edges, so it has a cycle. At every vertex exactly three incidences are active, and condition (ii) of
Lemma~\ref{lem:circuit} holds: two labels in $T$ have at most one common anchor, and $*$ and $t\in T$ have at most one because $x$ and $y$ have no common neighbour in $T$. This contradicts Lemma~\ref{lem:circuit}.

So $x,y$ have a common neighbour $t\in T$. It is active at both. Let $f_x$ and $f_y$ be the other labels in $T'$ active at $x$ and $y$. We have $f_x\ne f_y$. Let $F$ be the graph on all active anchors whose edges are the edge labels in $T'\setminus\{t\}$. It is a forest: on a cycle of $F$ exactly three incidences are active at every vertex, and two labels that are both
active at two vertices could only be $*$ and $t$ at $x$ and $y$; but at $x$ the labels $*$ and $t$ are not edges of $F$, so $x$ has degree at most one in $F$ and lies on no cycle, and the same holds for $y$.

Let $R_0$ consist of one source from each full isolate other than $t$; such isolates do not contain both $x$ and $y$. All stops are exits. An exit to $x$ uses an active terminal at $x$; this terminal is $f_x$, since the
other anchor of $t$ would be $y$, which is not rigid. So there is at most one exit to $x$, and at most one to $y$, and $|R|+|R_0|\le2$ if $R_0\neq\emptyset$.

If $R_0=\emptyset$, then $t$ is the only full isolate; let $z$ be its third anchor. The labels $f_x$ and $f_y$ are edge labels. In $F$ the anchors $x$ and $y$ have degree one, $z$ has degree two, and all other vertices have degree three. A finite
forest without isolated vertices in which only two vertices have degree one is a path, so $F$ is the path $x,z,y$. Then $f_x$ and $t$ are common neighbours of $x$ and $z$, against the girth condition.

If $R_0\ne\emptyset$, then $R=R_0=\{v\}$, there is exactly one full isolate $g\ne t$, $v\in N_g$, and there is one exit from $v$ to $x$ by $f_x$ and one to $y$ by $f_y$. By the girth condition $x,y\notin N_g$. The labels active at $v$ are $g,f_x,f_y$, so $\{v,x,y\}$ is the vertex set of a component of $F$. The rest $F'$ of
$F$ contains the two anchors in $N_g\setminus\{v\}$. The degree of a vertex of $F'$ is three minus the number of full isolates among $g,t$ that contain it. Since $|N_g\cap N_t|\le1$, at most one vertex of $F'$ has degree less than two, and it has degree one. So $F'$ contains a cycle, which is impossible.

\smallskip
\emph{Conclusion.} We have shown that
\begin{equation}\label{eq:only-edges}
 \text{every active label in $T'$ is an edge label.}
\end{equation}
Let $M$ be the set of active anchors other than $x,y$. By Lemma~\ref{lem:circuit} the edge labels joining elements of $M$ form a forest. A tree of this forest with $m$ vertices is joined to
$\{x,y\}$ by $3m-2(m-1)=m+2$ edge labels. By the girth condition an element of $M$ is joined to $x$ by at most one label, and the same holds for $y$. So $m+2\le2m$ and $m\ge2$. The anchor $x$ has at least two active incidences with labels in $T'$, and at most one leads to $y$; so $M\ne\emptyset$. At most six edge labels leave $M$,
hence the forest is a single tree.

Suppose that $x$ and $y$ are joined by an edge label $t$. Then at most four edge labels leave $M$. So $m=2$, both elements of $M$ are joined to $x$ and to $y$ and to each other, and with $t$ we have six different elements of $T'$
joining the pairs of $M\cup\{x,y\}$. This is a packet contained in $T'$, contrary to the hypothesis.

So $x$ and $y$ are joined by no edge label. We keep the phases and vary $n$. The coefficients in \eqref{eq:load-n} depend linearly on $n$, so the set of active incidences in $T'$ is the same for almost all $n$, and incidences outside this set have
coefficient zero for all $n\in\RR^2$. Let $e$ be a label active at $x$ for almost all $n$, and $p\in M$ its other anchor. There is a vector $n_0\neq0$ with
$c_{e,x}(n_0)=0$. For $n=n_0$ at most two incidences at $p$ have non-zero coefficients; as they belong to non-parallel vectors, all coefficients at $p$ vanish. The same argument applies to the neighbours of $p$ in $M$, and, since $M$ is connected, all
coefficients at all elements of $M$ vanish. Every active label in $T'$ is active at an element of $M$, so all $c_{t,a}(n_0)$ vanish, and \eqref{eq:load-n} gives $n_0=0$, a contradiction.
\end{proof}

\subsection{A terminal or an isolate against a distant anchor}

\begin{theorem}[outsider test]\label{thm:outsider}
Let the hexagon walks satisfy \eqref{eq:nonparallel}, let $T'\subseteq T$, $t\in T'$, $a\in N_t$ and let $x\notin N_t$ be an anchor.
\begin{enumerate}
\item[(a)] If $x$ belongs to a packet contained in $T'$ that contains two anchors of $N_t$, then $u_t\cdot(U_a-U_x)$ vanishes on $K(T')$ for generic phases.
\item[(b)] Otherwise, for generic phases, $u_t\cdot(U_a-U_x)$ does not vanish on $K(T')$.
\end{enumerate}
\end{theorem}

\begin{proof}
The choice of $a\in N_t$ is immaterial, since $u_t\cdot U_a$ is the same for all $a\in N_t$ if $U\in K(T')$. So (a) follows from Theorem~\ref{thm:separation}.

Suppose that the conclusion of (b) fails. Then $u_t[a]-u_t[x]$ vanishes on $K(T')$ for all phases with independent rows. Let $t^+$ be the label with $u_{t^+}=u_t$ and
$N_{t^+}=N_t\cup\{x\}$, and let $\Lambda=(T'\setminus\{t\})\cup\{t^+\}$. We get a dependence of $\Lambda$ with $c_{t^+,x}\ne0$. We take generic phases. The directions of the labels in $\Lambda$ are pairwise non-parallel. We write $t$ for $t^+$. An active anchor other than $x$ is rigid and has exactly three active incidences,
by \eqref{eq:trivalent}. The anchor $x$ has, besides $(t,x)$, at least two active incidences. If it is not rigid, it has exactly two, and it is adjacent to exactly one inner
site. Lemma~\ref{lem:circuit} will be applied only to circuits that avoid $x$. The label $t$ has the direction of an element of $T$, as that lemma requires. At the vertices of such a circuit all active labels are elements of $T$ with their physical incidences, so condition (ii) holds, and an edge label of the circuit is different from $t$, because $t$ is active at $x$.

\smallskip
\emph{No isolate other than $t$ is full, and if $t$ is an isolate then not all three anchors in $N_t$ are active at $t$.} Suppose the contrary, and call an isolate that violates this \emph{exceptional}. At least two anchors of an exceptional isolate are rigid, and the third is adjacent to at most one inner site: the only anchor that is active and not
rigid is $x$. By Lemma~\ref{lem:locks}(c) each exceptional isolate contains a source. Let $R_0$ contain one source from each of them, and let $R$ be as in Lemma~\ref{lem:propagation} for the active incidences. A stop $(t',v)$ is of one of three kinds:
\begin{itemize}
\item $(t',v)$ is not active; then $v=x$, $x$ is rigid, and there is at most one such stop;
\item $(t',v)$ is active, $t'\ne t$, and the other anchor of $t'$ is $x$, which is not rigid; there are at most two such stops, and they start at different anchors by the girth condition;
\item $t'=t$ is a terminal, $(t,v)$ is active, and $t$ is not active at its other anchor; there is at most one such stop, and $v\ne x$.
\end{itemize}
Moreover $|R|+|R_0|\ge2$ is the number of stops. Stops of the first and of the second kind do not occur together.

If $x$ is rigid, there are at most two stops, so $R=R_0=\{v\}$ and both kinds one and three occur at $v$. The first requires $v=x$ and the third $v\ne x$, a contradiction.

Let $x$ be not rigid. If $|R|+|R_0|=2$, then $R=\{v\}$. Two stops of the second kind cannot start at $v$, so one is of the second and one is of the third kind. If $|R|+|R_0|=3$, then $|R|=2$, $|R_0|=1$, and there are two stops of the second and one of the third kind. More than three stops are impossible. In both cases $t$ is a terminal, there is exactly one exceptional isolate $g$ and $R_0=\{v\}$, $v\in N_g$. Let $w\in N_t$ be the anchor at which the stop of the third kind starts. At the other anchor in $N_t$ the terminal $t$ is not active, so $t$ is active exactly at $w$ and $x$.

If $R=\{v\}$, then $w=v$, and $v$ and $x$ are joined by a terminal $f$. The labels active at $v$ are $g,t,f$, and those active at $x$ are $t,f$ and a further label $f'$. We have $x\notin N_g$ by the girth condition, so $f'$ is an edge label joining $x$ to an active anchor $p\neq v$. Let $F$ be the graph on the active anchors other than $v,x$ whose edges are the edge labels between them. It contains the two
anchors in $N_g\setminus\{v\}$, so it has $n'\ge2$ vertices. The sum of its degrees is $3n'-2-1$, one for each of the two incidences with $g$ and one for the incidence of $p$ with $f'$. This exceeds $2(n'-1)$, so $F$ contains a cycle, which contradicts Lemma~\ref{lem:circuit}.

If $|R|=2$, let $R=\{v,w'\}$, where $w'$ is a relay joined to $v$ by its entry $t_1$. The two stops of the second kind start at different anchors, so one of them starts at $v$ and one at $w'$. The two terminals outgoing at $v$ are $t_1$ and the one leading to $x$, so the stop of the third kind starts at $w'=w$. The labels active at $v$ are $g$, $t_1$ and the terminal leading to $x$. Those active at $w$ are $t_1$, $t$ and the terminal leading to $x$. Those active at $x$ are $t$ and these two terminals. We have $w,x\notin N_g$ by the girth condition. The graph of the edge labels on the active
anchors other than $v,w,x$ contains the two anchors in $N_g\setminus\{v\}$, which have degree two, and all other degrees are three. So it contains a cycle, which contradicts Lemma~\ref{lem:circuit}.

\smallskip
\emph{Conclusion.} Now every active label other than $t$ is an edge label, and $t$ is active at $x$ and at one or two anchors in $N_t$. Let $M$ be the set of active anchors other than $x$, $N=|M|\geq1$, and let $h$ be the number of edge labels different from $t$ that join $M$ to $x$. By the girth condition $h\le N$. By Lemma~\ref{lem:circuit} the edge labels joining two elements of
$M$ form a forest, so there are at most $N-1$ of them. Counting the active incidences at $M$ we obtain
\[
 3N\le 2(N-1)+h+\nu,
\]
where $\nu\in\{1,2\}$ is the number of anchors in $N_t$ at which $t$ is active. Hence $h\ge N+2-\nu$. So $\nu=2$, $h=N$, the forest is a tree, and every element of $M$ is joined to $x$ by a label different from $t$. Since $x$ has only
three neighbours, $N\le3$. Let $b,b'\in N_t$ be the two anchors at which $t$ is active. They belong to $M$ and are joined by no edge label, by the girth condition. So $N=3$ and the tree is a path $b,b'',b'$. The six pairs in $\{x,b,b',b''\}$ have the common neighbours $t$
for $b,b'$ and five different elements of $T'\setminus\{t\}$ for the other pairs. This is a packet contained in $T'$ that contains $x$ and two anchors of $N_t$, contrary to the hypothesis of (b).
\end{proof}

\subsection{Locality}

For mates $e,f$ let $\delta(e,f)\in\{\pi/3,-\pi/3\}$ be the angle modulo $\pi$ from the line of $u_e$ to the line of $u_f$. It depends only on the walk, $\delta(f,e)=-\delta(e,f)$, and it changes
its sign if the walk is reflected, that is, if all signs $\sigma_j$ of the walk are reversed. Let $\Pi$ be the pair graph: its vertices are the anchors, and every terminal is an edge joining its two anchors. It is simple by \eqref{eq:one-common}.

\Needspace{5\baselineskip}
\begin{definition}\label{def:twin}
A \emph{twin diamond} is a set $\{u,v,y,z\}$ of four anchors such that $uy$, $uz$, $vy$, $vz$, $yz$ are edges of $\Pi$, $uv$ is not an edge of $\Pi$, and the four
terminals $uy$, $uz$, $vy$, $vz$ form two pairs of mates $\{e,f\}$, $\{e',f'\}$ with $e$, $e'$ adjacent to $u$ and $f$, $f'$ adjacent to $v$. A choice of hexagon walks is \emph{compatible} if it satisfies \eqref{eq:nonparallel} and
\begin{equation}\label{eq:compatible}
 \delta(e,f)=-\delta(e',f')
\end{equation}
for every twin diamond.
\end{definition}

Interchanging $u$ and $v$ changes both signs in \eqref{eq:compatible}, so the condition is well defined.

\begin{lemma}\label{lem:reflect}
Every choice of hexagon walks satisfying \eqref{eq:nonparallel} becomes compatible after some of the walks are reflected.
\end{lemma}

\begin{proof}
It suffices to show that the terminals $e,f$ of a path component occur in the role of mates in at most one twin diamond; then we reflect, for every twin diamond that violates \eqref{eq:compatible}, one of its two walks. If $e$ and $f$ have no common anchor, the
four anchors of the twin diamond are those of $e$ and $f$. If they have a common anchor, it is one of $y,z$, say $y$; it has three neighbours in the twin diamond, so all four anchors are determined by $y$. A set of four anchors determines $u,v$ as the only pair not joined in $\Pi$.
\end{proof}

\begin{lemma}\label{lem:sparse}
Let $X$ be a set of rigid anchors each of which is adjacent to three terminals. Suppose that no four elements of $X$ form a packet whose sites are terminals. Then at most $|X|$ edges of $\Pi$
join two elements of $X$. If there are exactly $|X|$ such edges and exactly one edge of $\Pi$ at $x\in X$ leaves $X$, then the mate of this edge joins two elements of $X$.
\end{lemma}

\begin{proof}
Let $xy$ be an edge joining two elements of $X$. By Lemma~\ref{lem:locks}(a) either one of $x,y$ is a relay with entry $xy$, or $xy$ is \emph{crossed}: the other two edges at $x$ are the mates of the
other two edges at $y$, and neither $x$ nor $y$ is a relay. Every relay is the witness for at most one edge of the first kind. We show that $x$ is on at most two crossed edges. Suppose that $xy$ and $xz$ are crossed, where $y,z\in X$, and let $xw$ be the third edge at $x$. The mate of
$xw$ is an edge at $y$ and an edge at $z$, so it is $yz$. If $xw$ were crossed too, with $w\in X$, then in the same way $xy$ and $zw$ are mates and $xz$ and $yw$ are mates. So $x,y,z,w$ form a packet whose sites are terminals, a contradiction. Hence the number of crossed edges is at most the number of elements of $X$
that are not relays, and the first assertion follows.

If equality holds, the entry of every relay in $X$ joins two elements of $X$, and every other element of $X$ is on two crossed edges. Let $xw$ be the only edge at $x$ that leaves $X$. If $x$ is a relay, then $xw$ is outgoing at $x$ and its mate is the other outgoing edge, which joins two elements of $X$. Otherwise the two edges
$xy,xz$ are crossed, and we have seen that the mate of $xw$ is $yz$.
\end{proof}

A set $T'\subseteq T$ is \emph{closed under mates} if it contains the mate of each of its terminals.

\begin{lemma}[removal of an isolate]\label{lem:remove-isolate}
Let the walks satisfy \eqref{eq:nonparallel}, let $T'\subseteq T$ contain no packet, and let $t\in T'$ be an isolate. Let $W$ be a load that depends on parameters that are
independent of the phase of $t$. If $W$ vanishes on $K(T')$ for almost all values of the parameters and phases, then it vanishes on
$K(T'\setminus\{t\})$ for almost all of them.
\end{lemma}

\begin{proof}
Fix all parameters except the phase of $t$ in such a way that all generic properties used below hold for almost every phase of $t$. Let $N_t=\{a,b,c\}$, $K'=K(T'\setminus\{t\})$ and
\[
 D=\{(U_a-U_c,\,U_b-U_c):U\in K'\}\subseteq\RR^2\times\RR^2 .
\]
For $w=\J u_t$ the space $K(T')$ is the preimage in $K'$ of $D_w=D\cap(\RR w\times\RR w)$. For almost every $w$ the rows belonging to $T'$ are independent, so $\dim D_w=\dim D-2$, and $D_w\ne0$ by
Theorem~\ref{thm:separation}. Hence $\dim D\ge3$.

We claim that the spaces $D_w$, for almost all $w$, span $D$. This is clear if $\dim D=4$. Let $\dim D=3$, so that $D$ is given by one equation $v_1\cdot d_1+v_2\cdot d_2=0$. If $v_1,v_2$ are linearly independent, then $D_w$ is spanned by
\begin{equation}\label{eq:quadratic-line}
 \bigl((v_2\cdot w)\,w,\,-(v_1\cdot w)\,w\bigr).
\end{equation}
This is the image of the symmetric matrix $S=ww^{T}$ under $S\mapsto(Sv_2,-Sv_1)$. This linear map is injective on symmetric $2\times2$ matrices, since $v_1,v_2$ form a basis. The matrices $ww^T$ with $w$ in a set of full measure span the three-dimensional space of symmetric matrices, so the vectors \eqref{eq:quadratic-line} span a space of dimension three, which is $D$.

It remains to show that $v_1,v_2$ are linearly independent. Otherwise there are $n_0\ne0$ and reals $\gamma_a,\gamma_b,\gamma_c$ with sum zero, not all zero, such that
\begin{equation}\label{eq:special-load}
 n_0\cdot(\gamma_aU_a+\gamma_bU_b+\gamma_cU_c)=0\qquad(U\in K').
\end{equation}
If one of the three coefficients is zero, say $\gamma_c=0$, then $n_0\cdot(U_a-U_b)=0$ on $K'$. For almost every phase of $t$ we have $u_t\nparallel n_0$ and $u_t\cdot(U_a-U_b)=0$ on $K(T')$, so $U_a=U_b$ on $K(T')$, which contradicts Theorem~\ref{thm:separation}. So all
three are non-zero. By \eqref{eq:special-load} there are $c_{t',d}$, $t'\in T'\setminus\{t\}$, with $\sum_{d\in N_{t'}}c_{t',d}=0$ and
$\sum_{t'}c_{t',d}u_{t'}=\gamma_dn_0$, where $\gamma_d=0$ for $d\notin N_t$. The directions $u_{t'}$, $t'\ne t$, are pairwise non-parallel. An active anchor outside $N_t$ is rigid with three active
incidences. Each anchor in $N_t$ has at least one active incidence, and if it has only one, the corresponding $u_{t'}$ is parallel to $n_0$. No label different from $t$ is incident with two anchors in $N_t$. So at most one anchor $r\in N_t$ has only one active incidence, and the others have two. The others are adjacent to $t$ and to two further elements of $T$, so
they are rigid, and $r$, if it exists, is adjacent to at most one inner site.

By Lemma~\ref{lem:locks}(c) there is a source $v\in N_t$. Let $R_0=\{v\}$ and let $R$ be as in Lemma~\ref{lem:propagation} for the active incidences. Elements of $R\setminus\{v\}$ are relays, so they are not in $N_t$. A stop is either an inactive incidence at $v$, which requires $v=r$, and there is at most one; or it is given by an active terminal
whose other anchor is not rigid. This anchor is $r$, which then is not rigid and different from $v$, and since $r$ has only one active incidence, there is at most one such stop. The two kinds exclude each other. So there is at most one stop, whereas Lemma~\ref{lem:propagation} gives $|R|+1\ge2$, a contradiction. The claim is proved.

For almost every $w$ the load $W$ vanishes on the preimage of $D_w$ in $K'$. These preimages contain the kernel of $K'\to D$, and the $D_w$ span $D$. So they span $K'$, and $W$ vanishes on $K'$.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[removal of a path component]\label{lem:remove-path}
Let the walks be compatible, let $T'$ be a set of terminals that is closed under mates and contains no packet, and let $e,f\in T'$ be mates. Let $W$ be a load that depends on parameters that are independent of the phase of
$e,f$. If $W$ vanishes on $K(T')$ for almost all values of the parameters and phases, then it vanishes on $K(T'\setminus\{e,f\})$ for almost all of them.
\end{lemma}

\begin{proof}
We proceed as in the proof of Lemma~\ref{lem:remove-isolate}. Fix all parameters except the phase of $e,f$. Let $N_e=\{i,j\}$, $N_f=\{k,l\}$; these sets have at most one common element. Let $\delta=\delta(e,f)$, so that $u_f$ is parallel to $\Rot\delta u_e$. Let
$K'=K(T'\setminus\{e,f\})$ and
\[
 D=\{(U_i-U_j,\ \Rot{-\delta}(U_k-U_l)):U\in K'\}.
\]
For $w=\J u_e$, $K(T')$ is the preimage in $K'$ of $D_w=D\cap(\RR w\times\RR w)$. As before $\dim D_w=\dim D-2$ and $D_w\neq0$ for almost every $w$, and the spaces $D_w$ span $D$ unless $\dim D=3$ and the equation $v_1\cdot d_1+v_2\cdot d_2=0$ of $D$ has linearly dependent $v_1,v_2$. If the
$D_w$ span $D$, we conclude as before that $W$ vanishes on $K'$. So we assume that there are $n\ne0$ and reals $\gamma,\gamma'$, not both zero, with
\begin{equation}\label{eq:special-pair}
 \gamma\,n\cdot(U_i-U_j)+\gamma'\,(\Rot\delta n)\cdot(U_k-U_l)=0\qquad(U\in K'),
\end{equation}
and derive a contradiction. If $\gamma'=0$, then for almost every phase of $e$ we get $U_i=U_j$ on $K(T')$, since $u_e\nparallel n$; this contradicts Theorem~\ref{thm:separation}. In the same way $\gamma\neq0$.

By \eqref{eq:special-pair} the labels in $T'$ have a non-zero dependence if $u_e$ and $u_f$ are replaced by the directions of $n$ and $\Rot\delta n$, with both $e$ and $f$ active. Let $L$ be the graph of the active labels on the active
anchors; it is a subgraph of $\Pi$. The directions of the labels other than $e,f$ are pairwise non-parallel, and $n\nparallel\Rot\delta n$. A vertex of $L$ that is on neither or on both of $e,f$ has degree three. Any other vertex has degree two or three, and degree two is possible only if its edge different from $e$ or $f$ is parallel to $n$ or to $\Rot\delta n$, respectively.
At most one of $i,j$ has degree two: otherwise there would be edges at $i$ and at $j$, both different from $e$ and both parallel to $n$; they are distinct because $\Pi$ is simple, and this is impossible. The same holds for $k,l$.

Let $X$ be the set of vertices of degree three and $h\le2$ the number of vertices of degree two. The elements of $X$ are rigid and adjacent to three terminals, which all belong to $T'$. A packet formed by four elements of $X$ would be contained in $T'$, so Lemma~\ref{lem:sparse} applies to $X$. Counting degrees we get
$3|X|\le2|X|+2h$, so $|X|\le2h\leq 4$, and $|X|$ is even. As $L$ is simple and has minimum degree two, it has at least three vertices; hence $X\ne\emptyset$ and $L$ has at least four vertices. If $h\le1$, then $|X|\le2$ and there would be at most three vertices. So $h=2$ and $|X|\in\{2,4\}$.

Let $u$ be the vertex of degree two on $e$, and $v$ the one on $f$. The vertex $u$ is not on $f$ and $v$ is not on $e$, and $u\neq v$. Let $e'$ be the second edge at $u$ and $f'$ the second edge at $v$. Then $u_{e'}\parallel n$ and $u_{f'}\parallel\Rot\delta n$. In particular $e'\ne f'$, and $e,e',f,f'$ are four different edges, so $uv$ is no edge of $L$. The angle from the line of $u_{e'}$ to that of $u_{f'}$ is $\delta$. Since the
phases of the components other than that of $e,f$ are generic, $e'$ and $f'$ belong to the same component. So they are mates and
\begin{equation}\label{eq:equal-shifts}
 \delta(e',f')=\delta=\delta(e,f).
\end{equation}

Let $|X|=4$. The four edges $e,e',f,f'$ are the only ones that leave $X$, so exactly four edges join two elements of $X$, and equality holds in Lemma~\ref{lem:sparse}. The mates of $e,e',f,f'$ are again among these four edges. By Lemma~\ref{lem:sparse} no element of $X$ has exactly one edge leaving $X$. So in the graph with vertex set $X$ whose edges are the four edges joining two elements of $X$, all
degrees are in $\{0,1,3\}$, and their sum is eight. The degrees are therefore $3,3,1,1$. But two vertices of degree three in a simple graph with four vertices are joined to both other vertices, which then have degree at least two, a contradiction.

Let $|X|=2$, $X=\{y,z\}$. Then $L$ has the vertices $u,v,y,z$ and five edges, all pairs except $uv$. If $uv$ were an edge of $\Pi$, then $\{u,v,y,z\}$ would be a packet with a site $yz\in T'$, all sites would be terminals, and $uv$ would be the mate of $yz$ by Lemma~\ref{lem:packet-structure}. Since $T'$ is closed under mates, it would contain this packet, against the hypothesis. So $uv$ is no edge of $\Pi$, and $\{u,v,y,z\}$ is a twin diamond with the mates $\{e,f\}$, $\{e',f'\}$, where $e,e'$ are at $u$ and $f,f'$ are at $v$. Now
\eqref{eq:equal-shifts} contradicts \eqref{eq:compatible}.
\end{proof}

\begin{theorem}[locality]\label{thm:locality}
Let the walks be compatible, and let $T'\subseteq T$ be closed under mates and contain no packet. Let $P$ be a path component with terminals $s_0,s_m$, $N_{s_0}=\{a,a'\}$, $N_{s_m}=\{b,b'\}$, and terminal rows
\[
 \rho_0=u_{s_0}[a]-u_{s_0}[a'],\qquad\rho_m=u_{s_m}[b]-u_{s_m}[b'].
\]
Let $W$ be a load that is a real-analytic function of the phase $\varphi_P$ of $P$ and of a parameter $\theta$ in a connected real-analytic manifold, and does not depend on the other phases.
\begin{enumerate}
\item[(a)] Let $s_0,s_m\in T'$. If $W(\varphi_P,\theta)\notin\operatorname{span}(\rho_0,\rho_m)$ for at least one value of $(\varphi_P,\theta)$, then for generic phases and generic $\theta$ the load $W$ does not vanish on $K(T')$. If $W(\varphi_P,\theta)\in\operatorname{span}(\rho_0,\rho_m)$, then $W$ vanishes on $K(T')$ for all values of the
other phases.
\item[(b)] Let $s_0,s_m\notin T'$. If $W$ is not identically zero, then for generic phases and generic $\theta$ it does not vanish on $K(T')$.
\end{enumerate}
\end{theorem}

\begin{proof}
The second statement in (a) is obvious. Suppose that one of the other conclusions fails. Then $W$ vanishes on $K(T')$ whenever the rows are independent, hence for almost all phases and $\theta$. We remove the isolates of $T'$ one by one by Lemma~\ref{lem:remove-isolate}, and then all path components with terminals in $T'$, except $P$, by Lemma~\ref{lem:remove-path}. The sets that occur are closed under mates and contain no packet. So
$W$ vanishes for almost all $(\varphi_P,\theta)$ on the space defined by the two rows $\rho_0,\rho_m$ in case (a), and on $(\RR^2)^A$ in case (b). In case (b) $W=0$ for almost all parameters, hence identically. In case (a) $W\in\operatorname{span}(\rho_0,\rho_m)$ for almost all $(\varphi_P,\theta)$. The rows $\rho_0,\rho_m$ are linearly independent for
every $\varphi_P$, because their supports are different sets of two anchors. So the condition $W\in\operatorname{span}(\rho_0,\rho_m)$ is given by the vanishing of minors that are analytic in $(\varphi_P,\theta)$, and it holds everywhere.
\end{proof}

The theorem concerns one load at a time, for generic values of the other phases. It does not say that for fixed phases every velocity vector satisfying the two equations of $P$ extends to an element of $K(T')$. The support of $W$ is arbitrary; it may contain anchors that are not adjacent to $P$.

\subsection{Summary for the later sections}\label{sec:anchors-summary}

We collect the results in the form in which they will be used. The choices are made in the following order. First a minimum set $A$ is chosen. Then every path component receives a hexagon walk satisfying \eqref{eq:nonparallel}, and some of the walks are reflected so that the choice is compatible (Lemma~\ref{lem:reflect}). Then the phases of all components are chosen outside a
proper analytic subset, and finally the flex.

\begin{theorem}\label{thm:chart}
Let the walks be compatible, let $T'\subseteq T$ be closed under mates, and suppose that $T'$ contains no packet. For generic phases the following hold.
\begin{enumerate}
\item[(C1)] The rows belonging to $T'$ are linearly independent. If $T'=T$, then $p_0$ is regular, and the unit-length configurations near $p_0$ form a manifold of dimension $2|V|-|E|=\dim K+c$, where $c$ is the number of components of $G-A$. Every element of $K$ and every choice of one tangential velocity $Y_s$ per component is realised by a unique flex.
\item[(C2)] For any two distinct anchors $x,y$ there is $U\in K(T')$ with $U_x\ne U_y$.
\item[(C3)] A load that depends analytically on the phase of a single path component $P$ with terminals in $T'$, and that does not lie in the span of the two rows of $P$ for some value of this phase, is non-zero on $K(T')$. If the terminals of $P$ are not in $T'$, this holds for every load that is not identically zero.
\item[(C4)] If $t\in T'$, $a\in N_t$ and $x\in A\setminus N_t$, then $u_t\cdot(U_a-U_x)$ is non-zero on $K(T')$.
\item[(C5)] If $U\in K(T')$, $x\in A$ and $\xi\in\RR^2$ satisfies $u_t\cdot\xi=0$ for all $t\in T'$ adjacent to $x$, then $U+\xi[x]\in K(T')$. In particular the velocity of an anchor adjacent to no element of $T'$ can be prescribed arbitrarily without changing the others, and if it is adjacent to exactly one element $t\in T'$, its component along $\J u_t$ can be prescribed arbitrarily.
\end{enumerate}
In (C3) the exceptional phases depend on the load. For finitely many loads as in \textup{(C2)--(C4)}, all phases outside a proper analytic subset and all $U\in K(T')$ outside a finite union of proper subspaces make all of them non-zero simultaneously.
\end{theorem}

\begin{proof}
(C1) is Theorem~\ref{thm:regular} with Lemma~\ref{lem:flexes}, (C2) is Theorem~\ref{thm:separation}, (C3) is Theorem~\ref{thm:locality}, and (C4) is Theorem~\ref{thm:outsider}. (C5) is clear from the equations defining $K(T')$. For the last assertion, a finite intersection of generic sets of phases is generic, and for such phases each load defines a proper subspace of
$K(T')$.
\end{proof}

If $T$ contains packets, the following remains true. (C1) and (C5) hold for $T'=T$ without change. By Theorem~\ref{thm:separation} two anchors have different velocities for some element of $K$ unless they lie in a common packet, and in a common packet they have equal velocities. By Theorem~\ref{thm:outsider} the form $u_t\cdot(U_a-U_x)$ is non-zero on $K$
unless $x$ lies in a packet with two anchors of $N_t$. In particular (C2) holds for $T'=T$ if one of $x,y$ belongs to no packet, and (C4) holds if $x$ belongs to no packet. For these three statements the walks need not be compatible. Locality fails on $K$ for loads that involve several anchors of one packet: if $x,y$ are in a common
packet and $w\ne0$ is fixed, then $w[x]-w[y]$ vanishes on $K$. For compatible walks, Theorem~\ref{thm:locality} applies on $K(T')$ to loads of arbitrary support satisfying its phase hypotheses whenever $T'$ is closed under mates and contains no packet. An example is the set $T'$ of all elements of $T$ that are not sites of a packet; by Lemma~\ref{lem:packet-structure} it is closed under mates. Further path components and isolates may be omitted from it. The
defining rows of $K(T')$ depend only on the phases of the components that meet $T'$, even when the load being tested uses an omitted phase.

\section{Packets}\label{sec:packets}

Throughout this section $G$ is a connected simple cubic graph of girth at least
five, and $A$ is a minimum set. Recall from Definition~\ref{def:packet} that a
packet is a set $C$ of four anchors every two of which, say $i$ and $j$, have a
common neighbour $t_{ij}=t_{ji}$, the six sites $t_{ij}$ being distinct. We
call the anchors in $C$ the \emph{corners} of the packet. A corner $i$ is
adjacent to the three sites $t_{ij}$, $j\in C\setminus\{i\}$, and to no other
vertex. A site $t_{ij}$ has no neighbour in $C$ other than $i$ and $j$, by the
girth condition. By Lemma~\ref{lem:packet-structure} the six sites of a packet
are either all isolates or all terminals. A packet whose sites are terminals is
called a \emph{terminal packet}, and one whose sites are isolates is an
\emph{isolate packet}. In a terminal packet $\{i,j,k,l\}$ the terminals
$t_{ij}$ and $t_{kl}$ are mates, for each of the three partitions of the packet
into two pairs.

We use the minimality of $A$ in the following form.

\begin{lemma}\label{pk:lem-exchange}
Let $A'$ be an independent set of $G$ with $|A'|<|A|$ such that every vertex
outside $A'$ has a neighbour in $A'$. Then $G-A'$ contains a cycle, and
every cycle of $G-A'$ contains a vertex of $A\setminus A'$.
\end{lemma}
\begin{proof}
Every vertex of $G-A'$ has degree at most two in $G-A'$. If there were no cycle,
$G-A'$ would be a linear forest, against the choice of $A$. A cycle that avoids
$A\setminus A'$ would lie in the forest $G-A$.
\end{proof}

\subsection{Removing the terminal packets}

\begin{theorem}\label{pk:thm-exchange}
Let $G$ be a connected simple cubic graph of girth at least five that is
isomorphic neither to the Petersen graph nor to the Heawood graph. Then the
minimum set $A$ can be chosen so that it has no terminal packet.
\end{theorem}
\begin{proof}
Among all minimum sets choose $A$ with the smallest number of terminal packets,
and suppose that $C=\{a,b,c,d\}$ is a terminal packet of $A$. By
Lemma~\ref{lem:packet-structure} there are three path components
\[
 Q_1\ \text{from } t_{ab}\text{ to }t_{cd},\qquad
 Q_2\ \text{from } t_{ac}\text{ to }t_{bd},\qquad
 Q_3\ \text{from } t_{bc}\text{ to }t_{ad}.
\]
For $\{i,j\}\subset C$ let $s_{ij}$ be the neighbour of $t_{ij}$ on its path. If
the path has length one, then $s_{ij}=t_{kl}$, where $\{k,l\}=C\setminus\{i,j\}$.
If it has length at least two, then $s_{ij}$ is an inner site; let $e_{ij}$ be
its anchor neighbour. In this case $e_{ij}\notin C$, because the corners are
adjacent only to sites of the packet.

\smallskip
\emph{The exchange that retains $d$.} Put
\[
 x=t_{ab},\quad y=t_{ac},\quad z=t_{bc},\qquad
 A'=(A\setminus\{a,b,c\})\cup\{x,y,z\}.
\]
The anchor neighbours of $x,y,z$ lie in $\{a,b,c\}$, and $x,y,z$ lie on three
different components, so $A'$ is independent, with $|A'|=|A|$. In $G-A'$ the
vertex $a$ has the single neighbour $t_{ad}$, the vertex $b$ has the single
neighbour $t_{bd}$, and $c$ has the single neighbour $t_{cd}$. Hence $G-A'$
arises from $G-A$ by replacing $Q_1,Q_2,Q_3$ by the three paths
\[
 (Q_1-x)+c,\qquad (Q_2-y)+b,\qquad (Q_3-z)+a ,
\]
where the new vertex is attached to the terminal $t_{cd}$, $t_{bd}$, $t_{ad}$
respectively. So $G-A'$ is a linear forest and $A'$ is again a minimum set.

\smallskip
\emph{The terminal packets of $A'$.} The terminals of the three new paths are $c$, $b$,
$a$, with anchor neighbours $\{y,z\}$, $\{x,z\}$, $\{x,y\}$, and $s_{ab}$,
$s_{ac}$, $s_{bc}$. The anchor neighbours of $s_{ab}$ with respect to $A'$ are
$x$ and $f_{ab}$, where $f_{ab}=d$ if $Q_1$ has length one and
$f_{ab}=e_{ab}$ otherwise; similarly for $s_{ac}$ with $y,f_{ac}$ and for $s_{bc}$
with $z,f_{bc}$. All other components are unchanged, and so are the anchor neighbours
of their vertices.

A terminal packet of $A'$ that avoids $x,y,z$ has its sites on unchanged
components, so it is a terminal packet of $A$ different from $C$. A terminal
packet $C'$ of $A'$ that contains $x$ has all three neighbours $a,b,s_{ab}$
of $x$ among its sites, hence it contains $y$, $z$ and $f_{ab}$; the same argument at $y$ and $z$
shows that $f_{ac},f_{bc}\in C'$. Since $f_{ab},f_{ac},f_{bc}\notin\{x,y,z\}$, we get
$f_{ab}=f_{ac}=f_{bc}$ and $C'=\{x,y,z,f_{ab}\}$. The cases $y\in C'$ and $z\in C'$ are the
same. Thus, unless $f_{ab}=f_{ac}=f_{bc}$, the set $A'$ has fewer terminal
packets than $A$, against the choice of $A$. By symmetry the corresponding
three anchors coincide for each choice of the retained corner.

\smallskip
\emph{The closed cases.} We have $f_{ij}=d$ or $f_{ij}\notin C$ according as the path of
$t_{ij}$ has length one or more. So the three paths have all length one or all
length at least two.

If all have length one, the ten vertices in $C$ and the $t_{ij}$ have all their
neighbours among themselves, and they are all the vertices of $G$ because $G$ is connected. The
edges are $i\,t_{ij}$ and $t_{ij}t_{kl}$ with $\{i,j,k,l\}=C$. Identify $C$ with $\{1,2,3,4\}$ and map
$i\mapsto\{i,5\}$ and $t_{ij}\mapsto\{1,2,3,4\}\setminus\{i,j\}$. This is a
bijection onto the $2$-subsets of $\{1,\dots,5\}$ that maps edges to disjoint pairs, and both
graphs are cubic. So $G$ is the Petersen graph.

If all have length at least two, then $e_{ij}=e_{ik}=e_{jk}$ for every
three corners $i,j,k$. Two different $3$-subsets of $C$ share a pair, so all six
$e_{ij}$ are one anchor $e\notin C$, and $e$ is adjacent to every $s_{ij}$. Each
of the three paths contributes at least one site $s_{ij}$, and it contributes two if its
length is at least three. As $e$ has degree three, all three paths have length
two; let $s_1,s_2,s_3$ be their middle vertices. The $14$ vertices in $C$, the
$t_{ij}$, the $s_m$ and $e$ have all their neighbours among themselves, so they are all the vertices
of $G$. Call $a,b,c,d,s_1,s_2,s_3$ points and $t_{ij},e$ lines. Every edge
joins a point to a line. The line $t_{ij}$ contains $i$, $j$ and the middle vertex
of its path, and $e$ contains $s_1,s_2,s_3$. Two corners $i,j$ lie
together exactly on $t_{ij}$. For a corner $i$ and a middle vertex $s_m$ there is
exactly one $j$ such that $t_{ij}$ is a terminal of the $m$-th path, so
$i,s_m$ lie together exactly on $t_{ij}$. Two middle vertices lie together exactly on $e$.
Hence the lines form a Steiner triple system on seven points. This system is
unique, it is the Fano plane, and $G$ is its incidence graph, the Heawood graph.
\end{proof}

For the rest of this section $G$ is neither of these two graphs, and $A$ is a
minimum set without terminal packets. All its packets are isolate packets.

\subsection{The structure around an isolate packet}

Let $C$ be an isolate packet. Each isolate $t_{ij}$ has a third anchor
neighbour, which we denote by $r_{ij}$ and call the \emph{third anchor} of
$t_{ij}$. We know that $r_{ij}\notin C$.

\begin{lemma}\label{pk:lem-third}
Let $r=r_{ij}$ be a third anchor. Exactly one of the following holds.
\begin{enumerate}
\item[(P)] The two neighbours of $r$ other than $t_{ij}$ are inner sites.
\item[(L)] The two neighbours of $r$ other than $t_{ij}$ are the two terminals of one path
component, which we denote by $\Gamma_r$.
\end{enumerate}
\end{lemma}
\begin{proof}
The two cases exclude each other. Suppose that (P) fails, so that at most one
neighbour of $r$ is an inner site. Let $N$ be the set of inner sites adjacent to $r$, so $|N|\le1$,
and put
\[
 A'=\bigl(A\setminus\{i,j,r\}\bigr)\cup\{t_{ij}\}\cup N .
\]
All neighbours of $t_{ij}$ are removed. The anchor neighbour of a vertex in $N$
is $r$, and $t_{ij}$ is an isolate, so $A'$ is independent. Moreover
$|A'|\le|A|-1$. We check that every vertex outside $A'$ has a neighbour in
$A'$. This is clear for $i,j,r$. A site adjacent to $i$ or $j$ is an isolate $t_{ik}$,
$t_{jk}$ with $k\in C\setminus\{i,j\}$, and it keeps the neighbour $k$. An inner site adjacent
to $r$ belongs to $A'$. A terminal or an isolate $s\neq t_{ij}$ adjacent to $r$ is
adjacent to neither $i$ nor $j$, since $t_{ij}$ is the only common neighbour of
$r$ and $i$, and of $r$ and $j$. So $s$ loses one of its at least two anchor neighbours
and keeps another.

By Lemma~\ref{pk:lem-exchange}, $G-A'$ has a cycle $Z$ through one of $i,j,r$.
The neighbours of $i$ in $G-A'$ are the isolates $t_{ik}$, $k\in C\setminus\{i,j\}$. Such an isolate is
adjacent to neither $j$ nor $r$, so its degree in $G-A'$ is one and
it lies on no cycle. Hence $i\notin Z$, likewise $j\notin Z$, and therefore $r\in Z$.
The two neighbours $s,s'\neq t_{ij}$ of $r$ lie on $Z$, so they are outside $A'$ and
are not inner sites. They have lost only the anchor neighbour $r$ and have degree two in $G-A'$, so their
degree in $G-A$ is one, and they are terminals. Since $Z-r$ is a path of $G-A$ from $s$ to
$s'$, it is a path component with the terminals $s,s'$. This is (L).
\end{proof}

A third anchor of type (P) is called a \emph{pendant anchor}, one of type (L) is
called a \emph{marker}, and $\Gamma_r$ is called the \emph{loop path} of the marker $r$. Let
$A_C$, $A_{\mathrm p}$, $A_{\mathrm m}$ be the sets of corners, pendant anchors and
markers over all isolate packets, and let
$A_{\mathrm o}=A\setminus(A_C\cup A_{\mathrm p}\cup A_{\mathrm m})$; the elements of $A_{\mathrm o}$ are the \emph{ordinary
anchors}. A component is called \emph{ordinary} if it is neither a site of an isolate
packet nor a loop path.

\begin{proposition}\label{pk:prop-structure}
\begin{enumerate}
\item[(a)] Different isolate packets have no common corner and no common site.
\item[(b)] The sets $A_C,A_{\mathrm p},A_{\mathrm m},A_{\mathrm o}$ are disjoint. Every third anchor is
adjacent to exactly one isolate; in particular the third anchors of different
isolates of packets are different.
\item[(c)] Different markers have different loop paths, and every loop path
has at least four vertices.
\item[(d)] The two terminals of $\Gamma_r$ have, besides $r$, two different anchor neighbours,
and both of them belong to $A_{\mathrm o}$. The anchor neighbour of an inner site of
$\Gamma_r$ belongs to $A_{\mathrm o}\cup A_{\mathrm p}$.
\item[(e)] All anchor neighbours of ordinary isolates and of terminals of
ordinary path components belong to $A_{\mathrm o}$. The anchor neighbour of an inner site
of an ordinary path component belongs to $A_{\mathrm o}\cup A_{\mathrm p}$.
\end{enumerate}
\end{proposition}
\begin{proof}
A corner is adjacent to three isolates, and by Lemma~\ref{pk:lem-third} a third
anchor is adjacent to exactly one. This proves (b), since in addition
(P) and (L) exclude each other.

(a) Let $a\in C\cap C'$ for isolate packets $C$, $C'$. The three neighbours of $a$ are sites of
both packets. For $i\in C\setminus\{a\}$ the anchor neighbours of $t_{ai}$ are
$a,i,r_{ai}$, and only $a$ and $i$ are adjacent to three isolates. As a site of
$C'$, the vertex $t_{ai}$ is adjacent to a corner of $C'$ different from
$a$, and this corner must be $i$. Hence $C\subseteq C'$ and $C=C'$. A common site has exactly
two neighbours that are adjacent to three isolates, and these are corners of both packets.

(c) If $\Gamma_r=\Gamma_{r'}$ with $r\ne r'$, the two terminals of this path
would have two common neighbours $r,r'$. The path $\Gamma_r$ together with $r$
forms a cycle of length $|V(\Gamma_r)|+1\ge5$.

(d), (e) Corners are adjacent only to isolates. A pendant anchor is adjacent to one isolate of
a packet and to two inner sites. A marker is adjacent to one isolate of a packet and to
the two terminals of its own loop path. Hence every anchor neighbour of an ordinary
isolate or of a terminal of an ordinary path component is in $A_{\mathrm o}$, and every anchor
neighbour of an inner site is in $A_{\mathrm o}\cup A_{\mathrm p}$. By (c), an anchor neighbour of a terminal
of $\Gamma_r$ that is a marker equals $r$, so the other one is in $A_{\mathrm o}$. The
two other anchor neighbours at the two terminals are different, because the terminals have
$r$ as their only common neighbour.
\end{proof}

\section{The two-level configuration}\label{sec:two-level}

Let $G$ be a connected simple cubic graph of girth at least five that is neither the Petersen graph nor the Heawood graph.
By Theorem~\ref{pk:thm-exchange} there is a minimum set $A$ without terminal packets, and we fix such a set. All its packets are isolate packets; let $\mathcal C$ be the set of these packets. It may be empty, and \cref{prop:packet-example} shows that it may be non-empty.
At the ordinary collapsed configuration the four corners of a packet have equal velocities, by Theorem~\ref{thm:separation}. In this section we start
from a different configuration, in which the corners have left the origin.

We use the following notation. Let $A_C$ be the set of all corners, $A^\circ=A\setminus A_C$, and let $T^\circ$ be the
set of all elements of $T$ that are not sites of a packet. For $C\in\mathcal C$ let $E_C$ be the set of the six two-element subsets of $C$. For $e=\{i,j\}\in E_C$ let
$t_e=t_{ij}$ be the corresponding site and $r_e=r_{ij}$ its third anchor. The following facts are contained in Lemma~\ref{pk:lem-third} and
Proposition~\ref{pk:prop-structure}:
\begin{itemize}
\item the packets are disjoint, and a corner is adjacent only to the three sites $t_e$, $i\in e$;
\item the anchors $r_e$, for all packets $C$ and all $e\in E_C$, are distinct and belong to $A^\circ$, and $t_e$ is the only site of a packet adjacent to $r_e$;
\item either the other two neighbours of $r_e$ are inner sites ($r_e$ is a pendant anchor), or they are the two terminals of one path component, and the other anchor of each of these terminals is not a third anchor ($r_e$ is a marker).
\end{itemize}
All anchor neighbours of an element of $T^\circ$ are in $A^\circ$. The set $T^\circ$ consists of isolates and of all terminals. So it is closed under mates, and it contains no packet.
We regard $K(T^\circ)$ as a subspace of $(\RR^2)^{A^\circ}$; the velocities of the corners do not occur in the rows belonging to $T^\circ$.

\subsection{Definition and flexes}

\begin{definition}\label{tl:def}
Choose hexagon walks satisfying \eqref{eq:nonparallel} and phases for all components of $G-A$ that are not sites of a packet, and let $u_s$ be the resulting unit vectors. For every $C\in\mathcal C$ choose
a unit vector $z_C$, the \emph{direction} of $C$, and a \emph{shape} $\theta_C=(\theta_i)_{i\in C}\in(\RR/2\pi\mathbb Z)^C$. For $i\in C$ put
\[
 v_i=\cos\theta_i\,z_C+\sin\theta_i\,\J z_C .
\]
The \emph{two-level configuration} $p_0$ is given by
\begin{align*}
 p_0(a)&=0\ (a\in A^\circ), & p_0(s)&=u_s\ \text{ for all sites $s$ outside the packets},\\
 p_0(t_e)&=z_C\ (e\in E_C), & p_0(i)&=z_C+v_i\ (i\in C).
\end{align*}
\end{definition}

Figure~\hyperlink{gp:fig:two-level}{2} shows the configuration at one packet.

\begin{figure}[htbp]
\hypertarget{gp:fig:two-level}{}%
\centering
\begin{tikzpicture}[x=21mm,y=21mm,line cap=round,line join=round,
  gpsite/.style={circle,fill=black,inner sep=1.3pt},
  gpanchor/.style={circle,draw=black,fill=white,inner sep=1.5pt,line width=.6pt},
  thin edge/.style={draw=black!55,line width=.45pt},
  path edge/.style={draw=black,line width=1.2pt},
  ghost/.style={draw=black!45,line width=.4pt,dash pattern=on 2pt off 1.6pt},
  lab/.style={font=\footnotesize,inner sep=1.5pt}]
\draw[ghost] (0,0) circle[radius=1];
\draw[ghost] (0.9397,0.3420) circle[radius=1];
\draw[thin edge] (0,0)--(-0.7660,0.6428);
\draw[thin edge] (0,0)--(-0.9397,-0.3420);
\draw[thin edge] (0,0)--(-0.2588,-0.9659);
\draw[thin edge] (0,0)--(0.6428,-0.7660);
\draw[path edge] (0,0)--(0.9397,0.3420);
\draw[thin edge] (0.9397,0.3420)--(1.7277,-0.2736);
\draw[thin edge] (0.9397,0.3420)--(1.0789,-0.6482);
\draw[thin edge] (0.9397,0.3420)--(0.7660,1.3268);
\draw[thin edge] (0.9397,0.3420)--(1.5554,1.1300);
\node[gpsite] at (-0.7660,0.6428) {};
\node[gpsite] at (-0.9397,-0.3420) {};
\node[gpsite] at (-0.2588,-0.9659) {};
\node[gpsite] at (0.6428,-0.7660) {};
\node[gpanchor] at (1.7277,-0.2736) {};
\node[lab] at (2.0277,-0.2736) {$z_C+v_1$};
\node[gpanchor] at (1.0789,-0.6482) {};
\node[lab] at (1.2947,-0.8566) {$z_C+v_2$};
\node[gpanchor] at (0.7660,1.3268) {};
\node[lab] at (0.9069,1.5917) {$z_C+v_3$};
\node[gpanchor] at (1.5554,1.1300) {};
\node[lab] at (1.8464,1.2026) {$z_C+v_4$};
\node[gpsite,inner sep=1.9pt] at (0.9397,0.3420) {};
\node[gpanchor] at (0,0) {};
\node[lab] at (-0.134,-0.149) {$A^\circ$};
\node[lab] at (1.107,0.372) {$z_C$};
\end{tikzpicture}
\caption{The two-level configuration at a packet $C=\{1,2,3,4\}$. The anchors in $A^\circ$ lie at the
origin, the six sites $t_e$ of the packet at the point $z_C$ of the unit circle, and the four corners
(white) on the unit circle about $z_C$. The other sites lie on the unit circle about the origin.}
\end{figure}

The edges at a packet have length $|p_0(t_e)-p_0(r_e)|=|z_C|=1$ and $|p_0(i)-p_0(t_e)|=|v_i|=1$. So all edges of $G$ have length one in $p_0$.
The parameters are the phases, the directions $z_C$ and the shapes. Together they range over a torus, and \emph{generic} refers to this torus. For generic parameters
$\sin\theta_i\ne0$ for every corner, and the numbers $\kappa_i=\cot\theta_i$, $i\in C$, are distinct for every $C$. This is assumed from now on.

For $C\in\mathcal C$ let $H_C\subseteq\RR^{E_C}$ be the space of all $X=(X_e)$ for which there is $\eta\in\RR^C$ with
\begin{equation}\label{tl:eq-H}
 (\kappa_i-\kappa_j)X_{ij}=\eta_i-\eta_j\qquad(\{i,j\}\in E_C).
\end{equation}
As the $\kappa_i$ are distinct, $X$ is determined by $\eta$, and $\eta$ is determined by $X$ up to adding the same number to all $\eta_i$. So $\dim H_C=3$.
Fix $i_0\in C$. A vector $X$ belongs to $H_C$ if and only if
\begin{equation}\label{tl:eq-triangle}
 (\kappa_i-\kappa_j)X_{ij}+(\kappa_j-\kappa_k)X_{jk}+(\kappa_k-\kappa_i)X_{ki}=0
\end{equation}
for the three triples $\{i,j,k\}\subset C$ that contain $i_0$. Necessity is clear. Conversely put $\eta_{i_0}=0$ and
$\eta_j=(\kappa_j-\kappa_{i_0})X_{i_0j}$; then \eqref{tl:eq-triangle} for $\{i_0,j,k\}$ is \eqref{tl:eq-H} for $\{j,k\}$. So these three equations are linearly independent, and they imply \eqref{tl:eq-triangle} for
the fourth triple.

For $U\in(\RR^2)^{A^\circ}$ put $X^C_e(U)=z_C\cdot U_{r_e}$, and $X^C(U)=(X^C_e(U))_{e\in E_C}$. Let
\[
 K^\circ=\{U\in K(T^\circ):\ X^C(U)\in H_C\text{ for every }C\in\mathcal C\}.
\]
The \emph{rows} of $K^\circ$ are the rows belonging to $T^\circ$ and, for every $C\in\mathcal C$, the three \emph{triangle rows} \eqref{tl:eq-triangle} with $X_e=z_C\cdot U_{r_e}$.

\begin{lemma}\label{tl:lem-flex}
Write $q_a=U_a$ for $a\in A^\circ$, $q_s=X_su_s+Y_s\J u_s$ for a site $s$ outside the packets, and $q_{t_e}=X_ez_C+Y_e\J z_C$ for $e\in E_C$.
Then $q$ is an infinitesimal flex at $p_0$ if and only if the following hold.
\begin{enumerate}
\item[(i)] \eqref{eq:flex-spoke} and \eqref{eq:flex-path} hold for the edges that meet no packet.
\item[(ii)] $X_e=z_C\cdot U_{r_e}$ for $e\in E_C$, $C\in\mathcal C$.
\item[(iii)] $Y_e+\kappa_iX_e=\eta_i$ for $i\in e\in E_C$, where $\eta_i=(v_i\cdot q_i)/\sin\theta_i$.
\end{enumerate}
Consequently $q$ is determined by, and can be prescribed through, the following independent data: $U\in K^\circ$; one value $Y_s$ for one site $s$ of each component of $G-A$ that is not a site of a packet; one number $\eta_{i_0}$ for each packet; and the number
$\J v_i\cdot q_i$ for each corner $i$. The configuration $p_0$ is regular if and only if the rows of $K^\circ$ are linearly independent.
\end{lemma}

\begin{proof}
For edges outside the packets the computation is that of Lemma~\ref{lem:flexes}. The edge $t_er_e$ gives $z_C\cdot(q_{t_e}-U_{r_e})=0$, which is (ii). The edge $it_e$ gives
\[
 0=v_i\cdot(q_i-q_{t_e})=v_i\cdot q_i-\cos\theta_i\,X_e-\sin\theta_i\,Y_e ,
\]
and division by $\sin\theta_i$ gives (iii).

Let $q$ be a flex. Subtracting (iii) for the two elements of $e=\{i,j\}$ we get \eqref{tl:eq-H}, so $U\in K^\circ$. Conversely let $U\in K^\circ$ and the other data be given. The velocities of the sites outside the
packets are determined as in Lemma~\ref{lem:flexes}. For a packet $C$, the numbers $X_e$ are given by (ii), the vector $\eta$ is given by \eqref{tl:eq-H} and the value $\eta_{i_0}$, and
$Y_e=\eta_i-\kappa_iX_e$ has the same value for both $i\in e$. Finally $v_i\cdot q_i=\sin\theta_i\,\eta_i$ and $\J v_i\cdot q_i$ determine $q_i$. So the data determine a unique flex.

Let $k=|\mathcal C|$, let $c^\circ$ be the number of components of $G-A$ that are not sites of packets, and let $\rho^\circ$ be the number of rows belonging to $T^\circ$. The number of components is
$c=c^\circ+6k$, the sum $\rho=\sum_{t\in T}(|N_t|-1)$ is $\rho^\circ+12k$, and $|A|=|A^\circ|+4k$. In the proof of Lemma~\ref{lem:flexes} we found $2|V|-|E|=2|A|-\rho+c$. Hence
\[
 2|V|-|E|=2|A^\circ|-\rho^\circ+c^\circ+2k .
\]
The space of flexes has dimension $\dim K^\circ+c^\circ+k+4k$. So $p_0$ is regular if and only if $\dim K^\circ=2|A^\circ|-\rho^\circ-3k$, that is, if and only if the $\rho^\circ+3k$ rows of $K^\circ$ are linearly independent.
\end{proof}

By $\kappa_i-\kappa_j=\sin(\theta_j-\theta_i)/(\sin\theta_i\sin\theta_j)$, multiplication of \eqref{tl:eq-triangle} by $\sin\theta_i\sin\theta_j\sin\theta_k$ gives the row
\begin{equation}\label{tl:eq-normalised}
 \sin(\theta_j-\theta_i)\sin\theta_k\,X_{ij}+\sin(\theta_k-\theta_j)\sin\theta_i\,X_{jk}+\sin(\theta_i-\theta_k)\sin\theta_j\,X_{ki}.
\end{equation}
Thus $K^\circ$ is defined by rows whose coefficients are real-analytic on the whole torus of parameters. As in the paragraph on genericity in
Section~\ref{sec:anchors} we conclude: if $W\in(\RR^2)^{A^\circ}$ is a load that depends analytically on the parameters, and if for one choice of the parameters, with $\sin\theta_i\neq0$ and distinct $\kappa_i$, the rows of $K^\circ$ are independent and $W$ does not vanish on $K^\circ$, then both
statements hold for generic parameters. The same is true if $W$ depends on further parameters in a connected real-analytic manifold.

\subsection{Transfer from \texorpdfstring{$K(T^\circ)$ to $K^\circ$}{the retained rows to all rows}}

The key fact is that the radial velocities of all packet sites are independent on $K(T^\circ)$.

\begin{lemma}\label{tl:lem-onto}
Let the walks satisfy \eqref{eq:nonparallel}. For generic phases and directions $z_C$ the linear map
\[
 K(T^\circ)\to\bigoplus_{C\in\mathcal C}\RR^{E_C},\qquad U\mapsto(X^C(U))_{C\in\mathcal C},
\]
is surjective.
\end{lemma}

\begin{proof}
Suppose that it is not surjective. Then there are reals $\gamma_e$, $e\in E_C$, $C\in\mathcal C$, not all zero, such that the load $\sum_C\sum_{e\in E_C}\gamma_ez_C[r_e]$ vanishes on $K(T^\circ)$. So there are $c_{t,a}$, $t\in T^\circ$, $a\in N_t$,
with
\begin{equation}\label{tl:eq-dep}
\begin{gathered}
 \sum_{a\in N_t}c_{t,a}=0\ (t\in T^\circ),\qquad \sum_tc_{t,r_e}u_t=-\gamma_ez_C\ (e\in E_C,\ C\in\mathcal C),\\
 \sum_{t}c_{t,a}u_t=0\ (a\in A^\circ,\ a\text{ no third anchor}).
\end{gathered}
\end{equation}
We treat $z_C$ as a label with its own phase, whose incidence with $r_e$ has the coefficient $\gamma_e$. For generic parameters the vectors $u_t$, $t\in T^\circ$, and $z_C$, $C\in\mathcal C$, are pairwise non-parallel. We call incidences with non-zero coefficient active, and an anchor active if it has an active incidence.

At an active anchor at least three incidences are active. Hence every active anchor has exactly three neighbours in $T$, and all three incidences are active. A pendant anchor is adjacent to only one element of $T$, so it is not active. A marker that is active has its two adjacent terminals
and its packet site as active labels. All active anchors are rigid.

\emph{No isolate in $T^\circ$ is active at three anchors.} Otherwise, by Lemma~\ref{lem:locks}(c), one of its anchors is a source $v$. Apply Lemma~\ref{lem:propagation} with $R_0=\{v\}$ and the active incidences with labels in $T^\circ$. All terminals belong to $T^\circ$. If an element of $R$ is active, then
every outgoing terminal at it is active at it, hence active at its other anchor, which is therefore active and rigid. So all elements of $R$ are active and there are no stops, which contradicts the lemma.

So every active label in $T^\circ$ is active at exactly two anchors, with opposite coefficients, and we regard it as an edge joining them. Let $L$ be the graph formed by the active anchors and these edges. It is simple by \eqref{eq:one-common}. The active markers have degree two in $L$, and all other
vertices have degree three. The set of active anchors is not empty, since some $\gamma_e\neq0$. So $L$ contains a cycle with vertices $x_1,\dots,x_k$ and edges $e_1,\dots,e_k$, $k\ge3$.

We apply Lemma~\ref{lem:circuit} to it. The labels $z_C$ need not satisfy the first condition in \eqref{eq:dep}, and the lemma does not require it: the labels $e_i$ belong to $T^\circ$ and have opposite coefficients at their two anchors, and the second condition holds at the vertices $x_i$ by \eqref{tl:eq-dep}. We check hypothesis (ii).
Two labels in $T^\circ$ have at most one common anchor. Two different labels $z_C$, $z_{C'}$ are never active at the same anchor. Suppose that $t\in T^\circ$ and $z_C$ are both active at two anchors. These are third anchors that are markers, and $t$ is adjacent to both. So $t$ is a
terminal of the loop path of a marker, and its other anchor is a third anchor too, which is excluded. Hence (ii) holds. For generic parameters this contradicts Lemma~\ref{lem:circuit}.
\end{proof}

\begin{lemma}\label{tl:lem-span}
Let $C$ be a packet and $\gamma\in\RR^{E_C}$. If $\sum_e\gamma_eX_e=0$ for all $X\in H_C$ and for all shapes with $\sin\theta_i\ne0$ and distinct $\kappa_i$, then $\gamma=0$.
\end{lemma}

\begin{proof}
For distinct reals $\kappa_i$, the choice $\eta_i=\kappa_i^3$ in \eqref{tl:eq-H} shows that $X_{ij}=\kappa_i^2+\kappa_i\kappa_j+\kappa_j^2$ defines an element of $H_C$. Every quadruple of distinct reals occurs as $(\cot\theta_i)$. So
$\sum_{\{i,j\}}\gamma_{ij}(\kappa_i^2+\kappa_i\kappa_j+\kappa_j^2)=0$ holds for all distinct $\kappa_i$, and it is an identity of polynomials. The coefficient of $\kappa_i\kappa_j$ is $\gamma_{ij}$.
\end{proof}

\begin{proposition}[transfer]\label{tl:prop-transfer}
Let the walks satisfy \eqref{eq:nonparallel}.
\begin{enumerate}
\item[(a)] For generic parameters the rows of $K^\circ$ are linearly independent, and $p_0$ is a regular point.
\item[(b)] Let $W\in(\RR^2)^{A^\circ}$ be a load that depends analytically on the phases, on the directions $z_C$ and possibly on a further parameter $\vartheta$ in a connected real-analytic manifold, and that does not depend on the shapes. If for generic values of the phases, directions and $\vartheta$ the load $W$ does not vanish on $K(T^\circ)$, then for generic
values of all parameters it does not vanish on $K^\circ$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose the phases and the directions so that the rows belonging to $T^\circ$ are independent and the map in Lemma~\ref{tl:lem-onto} is surjective.

(a) For every packet the three triangle rows are independent linear forms in $X^C$. By the surjectivity, all triangle rows together are independent as linear forms on $K(T^\circ)$. So the rows of $K^\circ$ are independent for every shape with $\sin\theta_i\neq0$ and distinct $\kappa_i$, and hence for generic parameters. The configuration is regular by Lemma~\ref{tl:lem-flex}.

(b) We may in addition choose the phases, directions and $\vartheta$ so that $W$ does not vanish on $K(T^\circ)$. We keep them fixed and vary the shapes. Suppose that $W$ vanishes on $K^\circ$ for all admissible shapes. For a fixed shape $K^\circ$ is the preimage of $\bigoplus_CH_C$ under the surjective map
$U\mapsto(X^C(U))_C$. So there are $\gamma^C\in\RR^{E_C}$ that annihilate $H_C$, with
\[
 W\cdot U=\sum_{C}\sum_{e\in E_C}\gamma^C_e\,X^C_e(U)\qquad(U\in K(T^\circ)).
\]
Since the forms $X^C_e$ are linearly independent on $K(T^\circ)$, the vectors $\gamma^C$ are determined by $W$ and are the same for all shapes. By Lemma~\ref{tl:lem-span} they are zero. So $W$ vanishes on $K(T^\circ)$, a contradiction. Thus $W$ does not vanish on $K^\circ$ for at least one choice of parameters at which
the rows are independent. As explained after \eqref{tl:eq-normalised}, this implies the assertion.
\end{proof}

\subsection{Pairs with a corner or a packet site}

\begin{lemma}\label{tl:lem-near}
For generic parameters every pair of distinct non-adjacent vertices whose distance in $p_0$ is $0$ or $1$ is of one of the following kinds:
\begin{enumerate}
\item[(N1)] two anchors in $A^\circ$ (distance $0$);
\item[(N2)] an anchor in $A^\circ$ and a site outside the packets (distance $1$);
\item[(N3)] two sites of one path component;
\item[(N4)] two sites $t_e,t_f$ of one packet (distance $0$);
\item[(N5)] a site $t_e$ of a packet $C$ and a corner $k\in C\setminus e$ (distance $1$);
\item[(N6)] a site $t_e$ of a packet and an anchor $x\in A^\circ$, $x\neq r_e$ (distance $1$).
\end{enumerate}
\end{lemma}

\begin{proof}
We go through the pairs not listed. Two sites in different components, at least one of them outside the packets, or two sites of different packets, are placed at two unit vectors with independent phases. Their squared distance is a non-constant real-analytic function of the parameters. Two corners $i,j$ of one packet have distance $|v_i-v_j|$, which is
$0$ or $1$ only if $\theta_i-\theta_j\in\{0,\pm\pi/3\}$. A corner $i\in C$ and an anchor in $A^\circ$ have distance $|z_C+v_i|=2|\cos(\theta_i/2)|$, which is a non-constant function of $\theta_i$. A corner $i\in C$ is at a point $z_C+v_i$ that is different from the origin for generic parameters. Its distance from a site
outside the packets or from a site of another packet is the distance to a unit vector with an independent phase. As this unit vector runs through the circle, the distance is not constant, because the centre of the circle is not $z_C+v_i$. Finally let $i\in C$ and $j\in C'$ be corners of different packets. The distance of $z_C+v_i$ from
$z_{C'}+v_j$ is the distance of $z_C+v_i-z_{C'}$ from $v_j$. The first vector is non-zero for generic parameters, and $v_j$ runs through the unit circle as $\theta_j$ varies, so the distance is not constant. In each case the squared distance is real-analytic and non-constant, so it avoids $0$ and $1$ for generic parameters. The pairs consisting of a site $t_e$ and a corner of its own packet are edges or belong to (N5).
\end{proof}

\begin{lemma}\label{tl:lem-forms}
Let $C$ be a packet, $z=z_C$, and let $q$ be a flex at $p_0$ with $U=(q_a)_{a\in A^\circ}\in K^\circ$ and $X_e=z\cdot U_{r_e}$.
\begin{enumerate}
\item[(a)] For $e\neq f$ in $E_C$ the component along $z$ of $q_{t_e}-q_{t_f}$ is $X_e-X_f=z\cdot(U_{r_e}-U_{r_f})$.
\item[(b)] For $e=\{i,j\}$ and $k\in C\setminus e$,
\[
 (p_0(k)-p_0(t_e))\cdot(q_k-q_{t_e})=\sin\theta_k\,(\kappa_k-\kappa_i)\,(X_{ik}-X_{ij}).
\]
\item[(c)] For $x\in A^\circ$, $x\ne r_e$,
\[
 (p_0(t_e)-p_0(x))\cdot(q_{t_e}-q_x)=z\cdot(U_{r_e}-U_x).
\]
\end{enumerate}
For generic parameters each of these linear forms is non-zero on the space of flexes.
\end{lemma}

\begin{proof}
(a) and (c) follow from $q_{t_e}=X_ez+Y_e\J z$ and Lemma~\ref{tl:lem-flex}(ii). For (b) we use Lemma~\ref{tl:lem-flex}(iii) and \eqref{tl:eq-H}:
\begin{align*}
 v_k\cdot(q_k-q_{t_e})&=\sin\theta_k\,(\eta_k-Y_{ij}-\kappa_kX_{ij})
 =\sin\theta_k\,(\eta_k-\eta_i+\kappa_iX_{ij}-\kappa_kX_{ij})\\
 &=\sin\theta_k\,(\kappa_k-\kappa_i)(X_{ik}-X_{ij}).
\end{align*}
It remains to show that $z\cdot(U_{r_e}-U_x)$ is non-zero on $K^\circ$ for every $x\in A^\circ\setminus\{r_e\}$; for (a) and (b) take $x=r_f$ and $x=r_{ik}$. By Theorem~\ref{thm:separation}, applied to $T^\circ$, for generic phases there is $U\in K(T^\circ)$ with $U_{r_e}\neq U_x$.
Since $K(T^\circ)$ does not depend on $z$, the form $z\cdot(U_{r_e}-U_x)$ is non-zero on $K(T^\circ)$ for generic $z$. By Proposition~\ref{tl:prop-transfer}(b) it is non-zero on $K^\circ$.
\end{proof}

\subsection{The chart}

The next theorem contains everything that the later sections use. To state it uniformly, let $u_t=z_C$ if $t$ is a site of the packet $C$, and let $N^\circ_t=N_t\cap A^\circ$. So $N^\circ_t=N_t$ for $t\in T^\circ$ and $N^\circ_{t_e}=\{r_e\}$. If $G$ has no packet
with respect to $A$, then $A^\circ=A$, $T^\circ=T$, $K^\circ=K$, and $p_0$ is the collapsed configuration.

\begin{theorem}\label{thm:chart-two-level}
Let $G$ be a connected simple cubic graph of girth at least five, let $A$ be a minimum set without terminal packets, let the hexagon walks be compatible, and let $p_0$ be the two-level configuration. For generic parameters the following hold.
\begin{enumerate}
\item[(C1)] $p_0$ is a regular point with all edges of length one. The unit-length configurations near $p_0$ form a real-analytic manifold of dimension $2|V|-|E|$ whose tangent space at $p_0$ is the space of flexes. Every $U\in K^\circ$, together with an arbitrary value $Y_s$ for one site $s$ of each component of $G-A$ outside the packets, extends to a flex.
\item[(C2)] For any two distinct anchors $x,y\in A^\circ$ there is $U\in K^\circ$ with $U_x\ne U_y$.
\item[(C3)] Let $P$ be a path component with the terminal rows $\rho_0,\rho_m$. Let $W\in(\RR^2)^{A^\circ}$ be a load that depends analytically on the phase of $P$ and possibly on further parameters in a connected real-analytic manifold, among which the directions $z_C$ are allowed, and that does not depend on the other phases and on the shapes. If $W\notin\operatorname{span}(\rho_0,\rho_m)$ for
at least one value of the parameters, then $W$ does not vanish on $K^\circ$. If $W\in\operatorname{span}(\rho_0,\rho_m)$, then $W$ vanishes on $K^\circ$.
\item[(C4)] If $t\in T$, $a\in N^\circ_t$ and $x\in A^\circ\setminus N^\circ_t$, then $u_t\cdot(U_a-U_x)$ is non-zero on $K^\circ$.
\item[(C5)] If $U\in K^\circ$, $x\in A^\circ$, and $\xi\in\RR^2$ satisfies $u_t\cdot\xi=0$ for all $t\in T$ adjacent to $x$, then $U+\xi[x]\in K^\circ$.
\item[(C6)] Every non-adjacent pair at distance $0$ or $1$ in $p_0$ is of one of the kinds \textup{(N1)--(N6)}. For every pair of kind \textup{(N4)} some flex $q$ has $q_{t_e}\neq q_{t_f}$, and for every pair $\{x,y\}$ of kind \textup{(N5)} or \textup{(N6)} some flex $q$ has $(p_0(x)-p_0(y))\cdot(q_x-q_y)\ne0$.
\end{enumerate}
In \textup{(C3)} the exceptional parameters depend on $W$. Fix finitely many of the nonvanishing conclusions of \textup{(C2)--(C4)} and \textup{(C6)}. Outside a proper real-analytic subset of the parameter space, every flex outside a finite union of proper subspaces satisfies these conclusions simultaneously. If there are no packets, \textup{(C1)--(C5)} are the statements of Theorem~\ref{thm:chart} for $T'=T$.
\end{theorem}

\begin{proof}
(C1) is Proposition~\ref{tl:prop-transfer}(a) and Lemma~\ref{tl:lem-flex}. For the other statements about $K^\circ$ we use that $T^\circ$ is closed under mates and contains no packet, so that Theorem~\ref{thm:chart} applies to $K(T^\circ)$.

(C2) If $U_x-U_y$ vanished on $K^\circ$ for generic parameters, so would the loads $n[x]-n[y]$ for all $n\in\RR^2$. For some fixed $n$ in the standard basis of $\RR^2$ the load $n[x]-n[y]$ does not vanish on $K(T^\circ)$ for generic phases, by (C2) of Theorem~\ref{thm:chart}. Proposition~\ref{tl:prop-transfer}(b) gives the assertion.

(C3) All path components have their terminals in $T^\circ$. By Theorem~\ref{thm:locality}(a), $W$ does not vanish on $K(T^\circ)$ for generic parameters, and Proposition~\ref{tl:prop-transfer}(b) applies. The last sentence of (C3) is clear, since $\rho_0,\rho_m$ vanish on $K^\circ$.

(C4) For $t\in T^\circ$ the form is non-zero on $K(T^\circ)$ for generic phases by Theorem~\ref{thm:outsider}(b), and Proposition~\ref{tl:prop-transfer}(b) applies. For a site of a packet the assertion was proved in Lemma~\ref{tl:lem-forms}.

(C5) The rows belonging to $T^\circ$ contain $U_x$ only in the form $u_t\cdot U_x$ with $t$ adjacent to $x$. The triangle rows contain it only in the form $z_C\cdot U_x$, and only if $x=r_e$ for some $e\in E_C$.

(C6) is Lemmas~\ref{tl:lem-near} and~\ref{tl:lem-forms}. The statement on simultaneous choices follows as in Theorem~\ref{thm:chart}.
\end{proof}

In (C2) and (C4)--(C6) and for the regularity of $p_0$ the compatibility of the walks is not needed; condition \eqref{eq:nonparallel} suffices.

The pairs that remain for the later sections are those of kinds (N1)--(N3). For (N1) use (C2). For a site $s$ outside the packets and an anchor $x\in A^\circ$ not adjacent to $s$ the first-order form is $u_s\cdot(U_a-U_x)$, where $a$ is an anchor adjacent to $s$; for terminals and isolates it is non-zero by (C4), and for inner sites it is subject to (C3). The pairs of kind (N3) involve only
the path component and are subject to (C3). Their second-order forms are computed in Section~\ref{sec:dense-general} from the edges at the path component alone.

\section{Path components: the dense walk}\label{sec:dense-general}

In this section and the next one $G$, $A$, the compatible hexagon walks and the
two-level configuration $p_0$ are as in Theorem~\ref{thm:chart-two-level}, and the
parameters are generic. We fix a path component $P=s_0s_1\cdots s_m$ of $G-A$
with $m\ge1$; the vectors $u_0,\dots,u_m$ are the positions of its sites in $p_0$.
We write $\sigma_l=\pm1$ for the sign of the step from
$s_l$ to $s_{l+1}$, so that $u_{l+1}=\Rot{\sigma_l60^\circ}u_l$ for $0\le l<m$.
Each path carries the following walk or its reflection. For the path under
consideration we orient the plane so that the signs are as in the definition.

\begin{definition}\label{def:dense-walk}
The \emph{dense walk} is the hexagon walk with $\sigma_0=\dots=\sigma_{m-1}=1$ if
$3\nmid m$, and with $\sigma_0=1$, $\sigma_1=\dots=\sigma_{m-1}=-1$ if $3\mid m$.
\end{definition}

The total rotation from $u_0$ to $u_m$ is $m\cdot60^\circ$ in the first case and
$(2-m)\cdot60^\circ$ in the second. In neither case is it a multiple of
$180^\circ$, so
\begin{equation}\label{eq:terminals-nonparallel}
 u_0\ \text{and}\ u_m\ \text{are linearly independent.}
\end{equation}
If $3\mid m$ the walk has exactly one turn, at the site $s_1$. All the
arguments below are unchanged when the plane is reflected, that is, when all
signs $\sigma_l$ are reversed; we use this to normalise signs.

\subsection{Loads and terminal rows}

No corner of a packet is adjacent to a site of $P$, so all anchors adjacent to
sites of $P$ belong to $A^\circ$ and lie at the origin in $p_0$. In this section and the next one
\emph{anchor} means an element of $A^\circ$, we write $K$ for the space $K^\circ$ and
$M$ for $M_G$, and $u_t=z_C$ for a site $t$ of a packet $C$. The equations
\eqref{eq:flex-spoke} and \eqref{eq:flex-path} hold along $P$ by
Lemma~\ref{tl:lem-flex}. If $G$ has no packet, then $K$ is the space \eqref{eq:K} and $p_0$ is
the collapsed configuration.

As in Section~\ref{sec:anchors}, a load is an element $W=(W_x)$, now of $(\RR^2)^{A^\circ}$; it acts on anchor
velocities by $W\cdot U=\sum_xW_x\cdot U_x$, and $w[x]$ is the load whose component at the anchor $x$ is
$w\in\RR^2$ and whose other components are zero. The terminal row of a terminal $t$ with anchors $x,x'$ is the load
$u_t[x]-u_t[x']$. Let $\{a,a'\}$ and $\{b,b'\}$ be the anchor pairs of $s_0$ and
$s_m$, let $A_P=\{a,a',b,b'\}$, and let
\[
 \rho_0=u_0[a]-u_0[a'],\qquad \rho_m=u_m[b]-u_m[b']
\]
be the terminal rows of $P$. The two pairs share at most one anchor,
since two common anchors would give a $4$-cycle if $m\ge2$; for $m=1$ even one common
anchor is excluded, because it gives a triangle. For $0<l<m$ let $a_l$ be the anchor adjacent
to $s_l$, and put $a_0=a$, $a_m=b$. We say that the position $l$ is
\emph{occupied} by the anchor $x$ if $s_lx\in E(G)$. If $l<l'$ are occupied by the same
anchor then $G$ contains a cycle of length $l'-l+2$, and therefore
\begin{equation}\label{eq:gap-three}
 l'-l\ge3 .
\end{equation}
An anchor is \emph{free} if none of its neighbours belongs to $T$, that is, if
none of them is a terminal or an isolate. An anchor occupying
three positions of $P$, none of them $0$ or $m$, is free.

We use Theorem~\ref{thm:chart-two-level} in the following form. By (C1) $p_0$ is
a regular point, and every $U\in K$ extends to a flex in which the number $Y_s$ at one
site of $P$ is arbitrary. By (C3), if $W$ is a load of the form
$W_x=\Rot{\varphi}w_x$, where $\varphi$ is the phase of $P$ and the vectors $w_x$
do not depend on the parameters, and if $W\notin\operatorname{span}(\rho_0,\rho_m)$,
then $W$ does not vanish on $K$. Here the condition
$W\in\operatorname{span}(\rho_0,\rho_m)$ does not depend on $\varphi$, because
$\rho_0$ and $\rho_m$ rotate with $\varphi$ as $W$ does. By (C5), if $x$ is an anchor and
$v\in\RR^2$ satisfies $u_t\cdot v=0$ for every $t\in T$ adjacent to $x$, then
$v[x]\in K$; in particular the velocity of a free anchor is arbitrary. The properties hold for all parameters
outside a proper real-analytic subset of the torus of parameters, which depends
on the finitely many loads considered.

\begin{lemma}\label{lem:span-criterion}
Let $W$ be a load. If the pairs $\{a,a'\}$ and $\{b,b'\}$ are disjoint, then
$W\in\operatorname{span}(\rho_0,\rho_m)$ if and only if
\[
 W_x=0\ (x\notin A_P),\quad W_{a}+W_{a'}=0,\quad W_b+W_{b'}=0,\quad
 W_a\in\RR u_0,\quad W_b\in\RR u_m .
\]
If $a'=b'$, then $W\in\operatorname{span}(\rho_0,\rho_m)$ if and only if
\[
 W_x=0\ (x\notin A_P),\quad W_a+W_b+W_{a'}=0,\quad W_a\in\RR u_0,\quad
 W_b\in\RR u_m .
\]
Moreover, if $t\in\{s_0,s_m\}$, $y$ is an anchor adjacent to $t$ and $x$ is an
anchor not adjacent to $t$, then
$u_t[y]-u_t[x]\notin\operatorname{span}(\rho_0,\rho_m)$.
\end{lemma}

\begin{proof}
A combination $\alpha\rho_0+\beta\rho_m$ has the components $\alpha u_0$ at $a$
and $\beta u_m$ at $b$. In the disjoint case its components at $a'$ and $b'$ are
$-\alpha u_0$ and $-\beta u_m$; in the overlapping case its component at $a'=b'$ is
$-\alpha u_0-\beta u_m$. This gives both equivalences.

For the last sentence let $t=s_0$; the case $t=s_m$ is symmetric. Suppose that
$u_0[a]-u_0[x]=\alpha\rho_0+\beta\rho_m$ with $x\notin\{a,a'\}$. The component of
the left-hand side at $a'$ is zero. If the pairs are disjoint, then
$\alpha=0$, and the component at $a$ of the right-hand side vanishes, which is
false for the left-hand side. If they have an anchor $c$ in common,
the row of $s_0$ allows us to replace $y=a$ by the other anchor of $s_0$, and we
may name the anchors so that $c=a'=b'$. The component at
$c$ gives $\alpha u_0+\beta u_m=0$, hence $\alpha=\beta=0$ by
\eqref{eq:terminals-nonparallel}, which is again impossible. So the load
$u_0[a]-u_0[x]$ is outside $\operatorname{span}(\rho_0,\rho_m)$.
\end{proof}

\subsection{Pairs of positions at distance zero or one}

For $0\le i<j\le m$ with $j-i\geq 2$ the sites $s_i,s_j$ are non-adjacent. We are concerned with
the pairs for which $u_i=u_j$ (\emph{coincident pairs}) or $|u_i-u_j|=1$
(\emph{unit pairs}); for the latter let $\tau\in\{1,-1\}$ be defined by
$u_j=\Rot{\tau60^\circ}u_i$. For a coincident pair we put $\tau=1$. The
\emph{weights} of the pair are
\begin{equation}\label{eq:weights}
\begin{aligned}
 c_i&=\tfrac12(1-\tau\sigma_i),\quad c_j=\tfrac12(1-\tau\sigma_{j-1})
     &&\text{for a unit pair},\\
 c_i&=-\tfrac12\sigma_i,\quad\ \ \ c_j=-\tfrac12\sigma_{j-1}
     &&\text{for a coincident pair},\\
 c_l&=-\tfrac{\tau}2(\sigma_{l-1}+\sigma_l)\quad(i<l<j)&&\text{in both cases},
\end{aligned}
\end{equation}
and the \emph{load} of the pair is
\begin{equation}\label{eq:pair-load}
 W=\sum_{l=i}^jc_l\,u_l[a_l],\qquad\text{that is,}\qquad
 W_x=\sum_{i\le l\le j,\;a_l=x}c_lu_l\quad(x\in A^\circ).
\end{equation}
A position $l\in[i,j]$ with $c_l\ne0$ is said to \emph{participate}. For a site
$s_l$ write $q_{s_l}=X_lu_l+Y_l\J u_l$.

\begin{lemma}\label{lem:first-order-forms}
Let $q$ be an infinitesimal flex at $p_0$ with anchor velocities $U$. For a unit
pair,
\[
 (u_i-u_j)\cdot(q_{s_i}-q_{s_j})=\sum_{l=i}^jc_lX_l=W\cdot U .
\]
For a coincident pair, $q_{s_i}-q_{s_j}=(X_i-X_j)u_i+(Y_i-Y_j)\J u_i$ with
\[
 X_i-X_j=(u_i[a_i]-u_i[a_j])\cdot U,\qquad
 -\tfrac{\sqrt3}2(Y_i-Y_j)=\sum_{l=i}^jc_lX_l=W\cdot U .
\]
\end{lemma}

\begin{proof}
For every vector $q$ and $0\le l<m$ the relation $u_{l+1}=\Rot{\sigma_l60^\circ}u_l$ gives
\begin{equation}\label{eq:edge-form}
 E_l:=(u_l-u_{l+1})\cdot(q_{s_l}-q_{s_{l+1}})
 =\tfrac12(X_l+X_{l+1})-\tfrac{\sqrt3}2\sigma_l(Y_l-Y_{l+1}).
\end{equation}
Likewise, for a unit pair,
$(u_i-u_j)\cdot(q_{s_i}-q_{s_j})=\frac12(X_i+X_j)-\frac{\sqrt3}2\tau(Y_i-Y_j)$.
Summing \eqref{eq:edge-form} multiplied by $\sigma_l$ over $i\le l<j$ we obtain
\begin{equation}\label{eq:Y-difference}
 \tfrac{\sqrt3}2(Y_i-Y_j)=\tfrac12\sum_{l=i}^{j-1}\sigma_l(X_l+X_{l+1})
 -\sum_{l=i}^{j-1}\sigma_lE_l .
\end{equation}
By the definition \eqref{eq:weights} this yields, for arbitrary $q$,
\begin{equation}\label{eq:pair-identity}
 \tau\sum_{l=i}^{j-1}\sigma_lE_l+\sum_{l=i}^jc_lX_l=
 \begin{cases}
 (u_i-u_j)\cdot(q_{s_i}-q_{s_j})&\text{for a unit pair},\\
 -\frac{\sqrt3}2(Y_i-Y_j)&\text{for a coincident pair}.
 \end{cases}
\end{equation}
For a flex all $E_l$ vanish and $X_l=u_l\cdot U_{a_l}$.
\end{proof}

We now list the pairs. A pair $i<j$ is \emph{uniform} if
$\sigma_i=\dots=\sigma_{j-1}$, and we then write $\sigma$ for the common sign and
$d=j-i$. In the walk with a turn a pair that is not uniform has $i=0$ and
$j\ge2$, and we call it a pair \emph{across the turn}; for such a pair we put
$\sigma=-1$.

\begin{lemma}\label{lem:pair-list}
The coincident and unit pairs $i<j$, $j-i\ge2$, of the dense walk and their
weights are exactly the following, congruences being modulo $6$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}
\hline
type & condition & kind & weights\\
\hline
\textup{(U0)} & uniform, $d\equiv0$ & coincident &
 $c_i=c_j=-\frac\sigma2$,\ \ $c_l=-\sigma$ for $i<l<j$\\
\textup{(U1)} & uniform, $d\equiv1$, $d\ge7$ & unit, $\tau=\sigma$ &
 $c_i=c_j=0$,\ \ $c_l=-1$ for $i<l<j$\\
\textup{(U5)} & uniform, $d\equiv5$ & unit, $\tau=-\sigma$ &
 $c_l=1$ for $i\le l\le j$\\
\textup{(T1)} & turn, $j\equiv1$, $j\ge7$ & unit, $\tau=1$ &
 $c_0=c_1=0$,\ \ $c_l=1$ for $2\le l\le j$\\
\textup{(T2)} & turn, $j\equiv2$ & coincident &
 $c_0=-\frac12$, $c_1=0$, $c_l=1$ for $2\le l<j$, $c_j=\frac12$\\
\textup{(T3)} & turn, $j\equiv3$ & unit, $\tau=-1$ &
 $c_0=1$, $c_1=0$, $c_l=-1$ for $2\le l<j$, $c_j=0$\\
\hline
\end{tabular}
\end{center}
All other pairs of sites of $P$ at positions $i<j$, $j-i\geq 2$, have distance
$\sqrt3$ or $2$ in $p_0$. In every type, a participating position $l\neq 0$ has
$c_l=-\tau\sigma$, except for the ends of a coincident pair, where
$c_l=-\frac12\tau\sigma$.
\end{lemma}

\begin{proof}
For a uniform pair $u_j=\Rot{\sigma d60^\circ}u_i$, and for a pair across the
turn $u_j=\Rot{(2-j)60^\circ}u_0$. The rotation angle is $0$ or $\pm60^\circ$
modulo $360^\circ$ exactly in the listed cases, with the listed $\tau$; for
$d\equiv5$ or $j\equiv3$ the angle is $-\sigma60^\circ$ and $-60^\circ$
respectively. The weights follow by inserting the signs into \eqref{eq:weights}.
\end{proof}

\begin{definition}\label{def:degenerate}
A unit pair is \emph{degenerate} if its load $W$ lies in
$\operatorname{span}(\rho_0,\rho_m)$. A coincident pair is \emph{degenerate} if
$W$ and $u_i[a_i]-u_i[a_j]$ both lie in $\operatorname{span}(\rho_0,\rho_m)$.
\end{definition}

The loads in this definition have the form required in (C3). Hence
the first-order form of a unit pair vanishes on
all flexes if and only if the pair is degenerate, and $q_{s_i}=q_{s_j}$
for all flexes if and only if the coincident pair is degenerate. The
condition for degeneracy is made explicit by Lemma~\ref{lem:span-criterion}: the
vector $W_x$ in \eqref{eq:pair-load} has to vanish for every anchor $x\notin A_P$, and
the vectors belonging to $A_P$ satisfy the two or three relations stated there.

If $x\notin A_P$ occupies at least one participating position and all such positions occupied by $x$ have the same
weight, then $W_x=0$ says that the unit vectors at these positions have sum
zero. There are at most three of them. We say that $x$ forms an
\emph{antipodal pair} if there are two, with $u_{l'}=-u_l$, and a \emph{triple}
if there are three, $l_1<l_2<l_3$, with
\[
 u_{l_2}=\Rot{\varepsilon120^\circ}u_{l_1},\qquad
 u_{l_3}=\Rot{\varepsilon120^\circ}u_{l_2},\qquad\varepsilon=\pm1 .
\]
Three unit vectors with sum zero differ by rotations through $\pm 120^\circ$, so no other case
occurs. A triple is \emph{forward} if $\varepsilon=\sigma$ and \emph{reverse} if
$\varepsilon=-\sigma$. When all steps between $l_1$ and $l_3$ have sign $\sigma$,
the difference of two consecutive positions of a forward triple is $\equiv2$
modulo $6$ and by \eqref{eq:gap-three} it is at least $8$; for a reverse triple
it is $\equiv4$ modulo $6$.

\subsection{The second-order form}

We need Lemma~\ref{lem:second-order} for linear functionals as well.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:second-order-functional}
Let $p_0$ be a regular point with all edges of length $1$, and let $\ell$ be a linear functional on $(\RR^2)^V$ with
\[
 \ell(q)=\sum_{vw\in E}\lambda_{vw}\,(p_0(v)-p_0(w))\cdot(q_v-q_w)\qquad\text{for all }q .
\]
If $\gamma$ is a $C^2$ curve in $M$ with $\gamma(0)=p_0$ and $\gamma'(0)=q$, then
$(\ell\circ\gamma)''(0)=-\sum_{vw}\lambda_{vw}|q_v-q_w|^2$.
\end{lemma}

\begin{proof}
Differentiating $|\gamma_v-\gamma_w|^2=1$ twice at $0$ gives
$(p_0(v)-p_0(w))\cdot(\gamma_v''(0)-\gamma_w''(0))=-|q_v-q_w|^2$. Insert $\gamma''(0)$ into the
formula for $\ell$.
\end{proof}

For a flex $q$ with anchor velocities $U$ put $T_l=\J u_l\cdot U_{a_l}$ for
$0\le l\le m$, and
\[
 T_0'=\J u_0\cdot U_{a'},\qquad T_m'=\J u_m\cdot U_{b'} .
\]

\begin{proposition}\label{prop:second-order-form}
Let $i<j$ be a degenerate pair with load $W=\alpha\rho_0+\beta\rho_m$. Put
$\kappa=1$ if it is a unit pair and $\kappa=0$ if it is coincident. For a flex
$q$ define
\begin{equation}\label{eq:Phi}
\begin{aligned}
 \Phi_{ij}(q)={}&\sum_{l=i}^jc_l\Bigl(\tfrac13X_l^2+2Y_lT_l-T_l^2\Bigr)
 +\tfrac83\Bigl(\tau\sum_{l=i}^{j-1}\sigma_lX_lX_{l+1}-\kappa X_iX_j\Bigr)\\
 &+\alpha(T_0-T_0')(T_0+T_0'-2Y_0)+\beta(T_m-T_m')(T_m+T_m'-2Y_m).
\end{aligned}
\end{equation}
Let $\gamma$ be a $C^2$ curve in $M$ with $\gamma(0)=p_0$, $\gamma'(0)=q$.
\begin{itemize}
\item[\textup{(i)}] If $i<j$ is a unit pair, then
$\frac{d^2}{dt^2}\big|_{0}|\gamma_{s_i}-\gamma_{s_j}|^2=2\Phi_{ij}(q)$.
\item[\textup{(ii)}] If $i<j$ is a coincident pair, then
$\frac{d^2}{dt^2}\big|_{0}\,\J u_i\cdot(\gamma_{s_i}-\gamma_{s_j})
 =-\frac2{\sqrt3}\Phi_{ij}(q)$.
\end{itemize}
Consequently, if $\Phi_{ij}$ is not identically zero on the space of flexes, then
in every chart at $p_0$ the set of points at which $s_i$ and $s_j$
have distance $1$ \textup{(}case \textup{(i))} or coincide \textup{(}case
\textup{(ii))} is a proper real-analytic subset, and it has empty interior.
\end{proposition}

\begin{proof}
For an anchor $x$ adjacent to $s_l$ put $S_{l,x}=u_l\cdot(q_{s_l}-U_x)$; this is
the form belonging to the edge $s_lx$, as $p_0(x)=0$. For every vector
$q$ we have $X_l=S_{l,a_l}+u_l\cdot U_{a_l}$, and
$\rho_0\cdot U=S_{0,a'}-S_{0,a}$, $\rho_m\cdot U=S_{m,b'}-S_{m,b}$. By
\eqref{eq:pair-identity} the linear form on its right-hand side equals
\begin{equation}\label{eq:pair-multipliers}
 \tau\sum_{l=i}^{j-1}\sigma_lE_l+\sum_{l=i}^jc_lS_{l,a_l}
 +\alpha(S_{0,a'}-S_{0,a})+\beta(S_{m,b'}-S_{m,b}).
\end{equation}
This displays the multipliers: $\lambda=\tau\sigma_l$ on the edge
$s_ls_{l+1}$ for $i\le l<j$, $\lambda=c_l$ on the edge $s_la_l$ for
$i\le l\le j$, the additional contributions $-\alpha,\alpha,-\beta,\beta$ on
$s_0a,s_0a',s_mb,s_mb'$, and $\lambda=0$ on all other edges. By Lemma~\ref{lem:second-order} in case
(i), and by Lemma~\ref{lem:second-order-functional} applied to
$-\frac{\sqrt3}2(Y_i-Y_j)$ in case (ii), it remains to prove that
\begin{equation}\label{eq:Phi-claim}
 \kappa\,|q_{s_i}-q_{s_j}|^2-\sum_e\lambda_e|q_v-q_w|^2=\Phi_{ij}(q)
\end{equation}
for every flex $q$, where $e=vw$ runs over the edges.

For a flex, $u_l\cdot(q_{s_l}-U_x)=0$ for $x$ adjacent to $s_l$, hence
$|q_{s_l}-U_x|^2=(Y_l-\J u_l\cdot U_x)^2$. For a path edge the vector
$q_{s_l}-q_{s_{l+1}}$ is orthogonal to $u_{l+1}-u_l$, so it is a multiple of
the unit vector $n=\Rot{\sigma_l30^\circ}u_l=\Rot{-\sigma_l30^\circ}u_{l+1}$, and
\[
 n\cdot(q_{s_l}-q_{s_{l+1}})=\tfrac{\sqrt3}2(X_l-X_{l+1})+\tfrac{\sigma_l}2(Y_l+Y_{l+1}).
\]
We square this, and use $Y_l-Y_{l+1}=\sigma_l(X_l+X_{l+1})/\sqrt3$ in the
two identities
\begin{align*}
 \tfrac14(Y_l+Y_{l+1})^2&=\tfrac12(Y_l^2+Y_{l+1}^2)-\tfrac14(Y_l-Y_{l+1})^2,\\
 \tfrac12(Y_l+Y_{l+1})(X_l-X_{l+1})&=X_lY_l-X_{l+1}Y_{l+1}
 -\tfrac12(X_l+X_{l+1})(Y_l-Y_{l+1}).
\end{align*}
The result is
\begin{equation}\label{eq:edge-square}
\begin{aligned}
 |q_{s_l}-q_{s_{l+1}}|^2={}&\tfrac12(Y_l^2+Y_{l+1}^2)+\tfrac16(X_l^2+X_{l+1}^2)
 -\tfrac83X_lX_{l+1}\\&+\sqrt3\,\sigma_l(X_lY_l-X_{l+1}Y_{l+1}),
\end{aligned}
\end{equation}
because $\frac34(X_l-X_{l+1})^2-\frac1{12}(X_l+X_{l+1})^2-\frac12(X_l+X_{l+1})^2
=\frac16(X_l^2+X_{l+1}^2)-\frac83X_lX_{l+1}$. The derivation used only that
$u_{l+1}=\Rot{\sigma_l60^\circ}u_l$ and that $q_{s_l}-q_{s_{l+1}}$ is orthogonal to
$u_l-u_{l+1}$. For a degenerate unit pair the corresponding statements hold for
$s_i,s_j$ with $\tau$ in place of $\sigma_l$, and thus
\begin{equation}\label{eq:chord-square}
 |q_{s_i}-q_{s_j}|^2=\tfrac12(Y_i^2+Y_j^2)+\tfrac16(X_i^2+X_j^2)-\tfrac83X_iX_j
 +\sqrt3\,\tau(X_iY_i-X_jY_j).
\end{equation}
Multiply \eqref{eq:edge-square} by $\tau\sigma_l$ and sum over $i\le l<j$.
Since $\sigma_l^2=1$, the last terms telescope, whatever the signs are. By
\eqref{eq:weights} the coefficient of $Y_l^2+\frac13X_l^2$ in the sum is
$-c_l$ for $i<l<j$, and it is $\frac12\tau\sigma_i=\frac\kappa2-c_i$ for $l=i$ and
$\frac12\tau\sigma_{j-1}=\frac\kappa2-c_j$ for $l=j$. Hence
\begin{align*}
 \tau\sum_{l=i}^{j-1}\sigma_l|q_{s_l}-q_{s_{l+1}}|^2={}&
 -\sum_{l=i}^jc_l\bigl(Y_l^2+\tfrac13X_l^2\bigr)
 +\tfrac\kappa2\bigl(Y_i^2+Y_j^2+\tfrac13X_i^2+\tfrac13X_j^2\bigr)\\
 &-\tfrac83\tau\sum_{l=i}^{j-1}\sigma_lX_lX_{l+1}+\sqrt3\,\tau(X_iY_i-X_jY_j).
\end{align*}
In the coincident case the last term is zero, because $X_i=X_j$ and
$Y_i=Y_j$ for every flex. Subtracting this from $\kappa$ times
\eqref{eq:chord-square} leaves
\[
 \sum_{l=i}^jc_l\bigl(Y_l^2+\tfrac13X_l^2\bigr)
 +\tfrac83\Bigl(\tau\sum_{l=i}^{j-1}\sigma_lX_lX_{l+1}-\kappa X_iX_j\Bigr).
\]
The edges to the anchors contribute $-\sum_lc_l(Y_l-T_l)^2$ and
$\alpha\bigl((Y_0-T_0)^2-(Y_0-T_0')^2\bigr)
+\beta\bigl((Y_m-T_m)^2-(Y_m-T_m')^2\bigr)$. Adding everything we obtain
\eqref{eq:Phi}.

Fix a chart $B$ at $p_0$. If $\Phi_{ij}(q)\ne0$ for some flex $q$, take a real-analytic
curve $\gamma$ in $B$ with $\gamma(0)=p_0$ and $\gamma'(0)=q$ by Lemma~\ref{lem:manifold}.
By (i) or (ii) the analytic function $g_{s_i s_j}-1$ or, respectively,
$\J u_i\cdot(p(s_i)-p(s_j))$ does not vanish identically on $B$.
Its zero set has empty interior since $B$ is connected. In (ii) the coincidence
locus is the analytic set $g_{s_i s_j}=0$, contained in this zero set.
\end{proof}

\subsection{Moving one anchor}

Let $x\notin A_P$ be an anchor and let $V_x\subseteq\RR^2$ be the set of vectors $v$
with $u_t\cdot v=0$ for every $t\in T$ adjacent to $x$. If
$v\in V_x$, then the anchor velocities $U_x=v$ and $U_y=0$ for $y\ne x$ belong to $K$
by (C5), so they extend to a flex of $G$. We call every such flex a
\emph{motion of $x$ with velocity $v$}. Its restriction to $P$ is determined by $v$
up to an additive constant in $Y_0,\dots,Y_m$. The other free parameters in
Lemma~\ref{tl:lem-flex} do not enter $\Phi_{ij}$. For a motion of $x$ the terms with $\alpha$ and
$\beta$ in \eqref{eq:Phi} vanish, because $x\notin A_P$.

\begin{lemma}\label{lem:one-anchor}
Let $i<j$ be a degenerate pair of the dense walk and let $x\notin A_P$ be an anchor that
occupies at least one participating position. If the pair is coincident, suppose that $x$ occupies
neither $i$ nor $j$. Let $c=-\tau\sigma$ be the common weight of the
participating positions occupied by $x$. Then these positions form an antipodal pair or a
triple, and for every motion $q$ of $x$ with velocity $v$ the following holds.
\begin{itemize}
\item[\textup{(i)}] If they form an antipodal pair and $l$ is one of the two positions, then
\[
 \Phi_{ij}(q)=\tfrac23c\,\bigl((u_l\cdot v)^2-3(\J u_l\cdot v)^2\bigr).
\]
\item[\textup{(ii)}] If they form a reverse triple, then $\Phi_{ij}(q)=-2c|v|^2$.
\item[\textup{(iii)}] If they form a forward triple, then $\Phi_{ij}(q)=0$.
\end{itemize}
In particular, for generic parameters $\Phi_{ij}$ is not identically zero if $x$ forms
an antipodal pair or a reverse triple.
\end{lemma}

This statement allows $x$ to occupy a further, non-participating position in the
antipodal case. That position may lie outside $[i,j]$, at an
end of a pair of type (U1), at $j$ in type (T3), or at the turn $s_1$. It also allows
participating positions at the ends $i,j$ of a unit pair.

\begin{proof}
Let $O$ be the set of participating positions occupied by $x$. As $x\notin
A_P$, it occupies neither $0$ nor $m$. So by Lemma~\ref{lem:pair-list} all weights
on $O$ are equal to $c=-\tau\sigma$ and all steps between two elements of $O$
have sign $\sigma$. Degeneracy gives $W_x=0$, so the vectors $u_l$, $l\in O$, have sum
zero, and $O$ is an antipodal pair or a triple.

We evaluate \eqref{eq:Phi}. We have $X_l=T_l=0$ unless $l$ is occupied by $x$.
By \eqref{eq:gap-three} no two consecutive positions are occupied by $x$, so
$X_lX_{l+1}=0$ for all $l$. Moreover $X_iX_j=0$ for a unit pair. Indeed, suppose
that $x$ occupied both $i$ and $j$. Then the pair would be uniform. For type
(U1) at most one position would be left for $O$, contradicting $|O|\ge2$. For type
(U5) both $i$ and $j$ would belong to $O$, while no two of the vectors $u_l$,
$l\in O$, form an angle of $60^\circ$. Consequently
\begin{equation}\label{eq:Phi-one}
 \Phi_{ij}(q)=c\sum_{l\in O}\bigl(\tfrac13X_l^2+2Y_lT_l-T_l^2\bigr).
\end{equation}
Let $l<l'$ be elements of $O$. By Lemma~\ref{lem:pair-list} every position
strictly between them participates, so the positions between them occupied by
$x$ belong to $O$. From $Y_k-Y_{k+1}=\sigma(X_k+X_{k+1})/\sqrt3$ for
$l\le k<l'$ we get
\begin{equation}\label{eq:Y-in-O}
 Y_l=\eta-\frac\sigma{\sqrt3}\Bigl(X_l+2\sum_{k\in O,\,k<l}X_k\Bigr)\qquad(l\in O)
\end{equation}
with a constant $\eta$. The value of $\eta$ is irrelevant in \eqref{eq:Phi-one}, since
$\sum_{l\in O}T_l=\sum_{l\in O}\J u_l\cdot v=0$.

In case (i) let $O=\{l,l'\}$ with $l<l'$ and $X=u_l\cdot v$, $T=\J u_l\cdot v$. Then
$(X_l,T_l)=(X,T)$, $(X_{l'},T_{l'})=(-X,-T)$, and \eqref{eq:Y-in-O} gives
$Y_l=Y_{l'}$. Hence $\sum_{l\in O}Y_lT_l=0$ and
$\Phi_{ij}(q)=c(\frac23X^2-2T^2)$. This expression does not change when $l$ is replaced by $l'$.

For a triple identify $\RR^2$ with the complex plane and put
$\omega=e^{\varepsilon2\pi\mathrm i/3}$, $O=\{l_1<l_2<l_3\}$ and
$\zeta_k=\overline{u_{l_k}}\,v$, so that $X_{l_k}+\mathrm iT_{l_k}=\zeta_k$ and
$\zeta_k=\omega^{-(k-1)}\zeta_1$. The numbers $\zeta_1,\zeta_2,\zeta_3$ are the
roots of $z^3=\zeta_1^3$; hence
$\sum_k\zeta_k=\sum_k\zeta_k^2=\sum_{h<k}\zeta_h\zeta_k=0$. It follows that
$\sum_kX_{l_k}^2=\sum_kT_{l_k}^2=\frac32|v|^2$ and $\sum_kX_{l_k}T_{l_k}=0$, and
\[
 \sum_{h<k}X_{l_h}T_{l_k}=\tfrac12\operatorname{Im}\sum_{h<k}
 (\zeta_h\zeta_k+\overline{\zeta_h}\zeta_k)
 =\tfrac12|v|^2\operatorname{Im}(2\omega^{-1}+\omega^{-2})
 =-\tfrac{\sqrt3}4\varepsilon|v|^2 .
\]
By \eqref{eq:Y-in-O}, $\sum_{l\in O}Y_lT_l=-\frac{2\sigma}{\sqrt3}
\sum_{h<k}X_{l_h}T_{l_k}=\frac12\sigma\varepsilon|v|^2$. Thus
$\Phi_{ij}(q)=c\bigl(\frac12+\sigma\varepsilon-\frac32\bigr)|v|^2
=c(\sigma\varepsilon-1)|v|^2$, which proves (ii) and (iii).

For the last sentence: in case (ii) $x$ is free, and any $v\neq 0$ will do. In
case (i) $x$ has one further neighbour $t$. If $t\notin T$, then $V_x=\RR^2$ and we may take $v=\J u_l$, which gives
$\Phi_{ij}(q)=-2c$. Otherwise $t$ is not a terminal of $P$, because $x\notin A_P$. We take $v=\J u_t\in V_x$. Then $\Phi_{ij}(q)=0$
only if $(u_l\cdot v)^2=3(\J u_l\cdot v)^2$, that is, if the angle between the lines
$\RR v$ and $\RR u_l$ is $30^\circ$. The vector $u_t$ is given by the phase of the component of $t$, or by the direction of the
packet of $t$. This parameter is independent of the phase of $P$, so
finitely many values of the angle between $u_t$ and $u_0$ are excluded.
\end{proof}

\begin{lemma}\label{lem:same-anchor-coincident}
Let $i<j$ be a uniform coincident pair with $a_i=a_j=x\notin A_P$. If the load of the pair satisfies
$W_x\neq 0$, then some flex has $q_{s_i}\ne q_{s_j}$. If $W_x=0$, then $x$ occupies a third position $l$ with $i<l<j$ and
$u_l=-u_i$, the anchor $x$ is free, and if the pair is degenerate then
\[
 \Phi_{ij}(q)=-\tfrac23\sigma\bigl((u_i\cdot v)^2-3(\J u_i\cdot v)^2\bigr)
\]
for every motion $q$ of $x$ with velocity $v\in\RR^2$. In particular $\Phi_{ij}$
is not identically zero.
\end{lemma}

\begin{proof}
If $W_x\ne0$, then $W$ is outside $\operatorname{span}(\rho_0,\rho_m)$, and
(C3) and Lemma~\ref{lem:first-order-forms} apply.
By type (U0) the contribution of $i$ and $j$ to $W_x$ is $-\sigma u_i$. If $W_x=0$,
the third neighbour of $x$ is thus a site $s_l$ with $i<l<j$, with weight $-\sigma$ and
$u_l=-u_i$. Hence $x$ is free. Put $X=u_i\cdot v$ and $T=\J u_i\cdot v$. The
values of $(X,T)$ at $i,l,j$ are $(X,T),(-X,-T),(X,T)$. As in
\eqref{eq:Y-in-O}, $Y_i=Y_l=Y_j$. The products of consecutive $X$'s
vanish, and $\kappa=0$. Since $\sum c_kT_k=0$ over the three positions,
\eqref{eq:Phi} gives $\Phi_{ij}(q)=-\sigma(\frac12+1+\frac12)(\frac13X^2-T^2)$.
\end{proof}

\subsection{Moving two anchors}

By Lemma~\ref{lem:one-anchor}(iii) a single forward triple gives no
information. Two of them do, unless they are separated from each other.
Let $O=\{l_1<l_2<l_3\}$ and $O'$ be disjoint sets of three integers. We say that they
\emph{interleave} if $O'$ is contained in none of the three sets of integers
$\{k:k<l_1\text{ or }k>l_3\}$, $\{k:l_1<k<l_2\}$ and $\{k:l_2<k<l_3\}$. They are
\emph{adjacent} if some element of $O$ and some element of $O'$ differ by $1$.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:two-anchors}
Let $i<j$ be a degenerate pair of the dense walk, and let $x,x'\notin
A_P$ be different anchors whose participating positions form forward triples
$O$ and $O'$. If the pair is coincident, suppose that $i,j\notin O\cup O'$; if it
is a unit pair, suppose that $O\cup O'$ does not contain both $i$ and $j$. If $O$
and $O'$ interleave or are adjacent, then $\Phi_{ij}$ is not identically zero.
If they neither interleave nor are adjacent, then $\Phi_{ij}(q)=0$ for every flex
$q$ with $U_y=0$ for all $y\neq x,x'$.
\end{lemma}

\begin{proof}
Both anchors are free, so $U_x=v$, $U_{x'}=v'$ and $U_y=0$ for all other $y$ extends to a flex
$q$ for arbitrary $v,v'\in\RR^2$. By reflection we may assume $\sigma=1$. Then, as in the proof of
Lemma~\ref{lem:one-anchor}, $c=-\tau$ is the common weight on
$O\cup O'$, all steps between elements of $O\cup O'$ are positive, $X_l=T_l=0$ for all other positions
$l$, and $X_iX_j=0$ for a unit pair by assumption. So
\eqref{eq:Phi} becomes
\[
 \Phi_{ij}(q)=c\Bigl(\sum_{l\in O\cup O'}\bigl(\tfrac13X_l^2+2Y_lT_l-T_l^2\bigr)
 -\tfrac83\sum_{l,\,l+1\in O\cup O'}X_lX_{l+1}\Bigr),
\]
and \eqref{eq:Y-in-O} holds with $O\cup O'$ in place of $O$. This is a
quadratic form in $(v,v')$ whose restrictions to $v'=0$ and to $v=0$ vanish by
Lemma~\ref{lem:one-anchor}(iii). So $\Phi_{ij}(q)$ equals its mixed part. By
\eqref{eq:Y-in-O} and \eqref{eq:gap-three} it is
\[
 \Phi_{ij}(q)=c\Bigl(-\tfrac4{\sqrt3}\,Q-\tfrac83N'\Bigr),
\]
where $Q$ is the sum of $X_hT_k$ over all $h<k$ with one of $h,k$ in $O$ and the
other in $O'$, and $N'$ is the sum of $X_rX_s$ over the pairs $r\in O$, $s\in
O'$ with $|r-s|=1$. Use complex notation and put
$\zeta_r=\overline{u_r}v$ for $r\in O$ and $\zeta_s=\overline{u_s}v'$ for $s\in O'$. As
$\sum_{r\in O}T_r=0$ and $\sum_{s\in O'}X_s=0$, the sum of $X_sT_r$ over all
$r\in O$, $s\in O'$ is zero, and therefore
\[
 Q=\sum_{r<s}(X_rT_s-X_sT_r)=\sum_{r<s}\operatorname{Im}(\overline{\zeta_r}\zeta_s)
 =\operatorname{Im}(\overline vv'\,\mathcal K),\qquad
 \mathcal K=\sum_{r\in O,\,s\in O',\,r<s}u_r\overline{u_s}.
\]
With
\[
 \mathcal L=\sum_{r\in O,\,s\in O',\,|r-s|=1}u_r\overline{u_s},\qquad
 \mathcal N=\sum_{r\in O,\,s\in O',\,|r-s|=1}\overline{u_r}\,\overline{u_s}
\]
we have $N'=\frac12\operatorname{Re}(\overline vv'\mathcal L+vv'\mathcal N)$,
because $X_rX_s=\frac12\operatorname{Re}(\overline{\zeta_r}\zeta_s+\zeta_r\zeta_s)$.
Since $\operatorname{Im}z=-\operatorname{Re}(\mathrm iz)$, we arrive at
\begin{equation}\label{eq:mixed}
 \Phi_{ij}(q)=-\tfrac43c\,\operatorname{Re}\bigl(\overline vv'(\mathcal
 L-\mathrm i\sqrt3\,\mathcal K)+vv'\mathcal N\bigr).
\end{equation}
Suppose that \eqref{eq:mixed} vanishes for all $v,v'$. Replacing $v'$ by $\mathrm iv'$ we
see that $\overline v(\mathcal L-\mathrm i\sqrt3\mathcal K)+v\mathcal N=0$ for all $v$,
and $v=1$, $v=\mathrm i$ give $\mathcal N=0$ and
\begin{equation}\label{eq:L-K}
 \mathcal L=\mathrm i\sqrt3\,\mathcal K .
\end{equation}
Conversely, if $O$ and $O'$ are not adjacent, then $\mathcal L=\mathcal N=0$, and
\eqref{eq:mixed} vanishes identically if and only if $\mathcal K=0$.

\emph{The value of $\mathcal K$.} Let $\omega=e^{2\pi\mathrm i/3}$,
$O=\{r_0<r_1<r_2\}$, $O'=\{s_0<s_1<s_2\}$. Both triples are forward, so
$u_{r_h}=\omega^hu_{r_0}$ and $u_{s_h}=\omega^hu_{s_0}$. Let $k_h$ be the number
of elements of $O$ smaller than $s_h$; then $k_0\le k_1\le k_2$ and
\[
 \mathcal K=u_{r_0}\overline{u_{s_0}}\sum_{h=0}^2\omega^{-h}\pi(k_h),\qquad
 \pi(0)=\pi(3)=0,\quad\pi(1)=1,\quad\pi(2)=1+\omega=-\omega^2 .
\]
Let $I=\{h:k_h=1\}$, $I'=\{h:k_h=2\}$, and let $e(I)=\sum_{h\in
I}\omega^{-h}$, so that $\mathcal K$ is a unit complex number times
$e(I)-\omega^2e(I')$. For a set $I\subseteq\{0,1,2\}$, $e(I)=0$ if and only if
$|I|\in\{0,3\}$. We claim that $\mathcal K=0$ if and only if one of $I,I'$ is
$\{0,1,2\}$ or both are empty, that is, if and only if $O$ and $O'$ do not
interleave. This is clear if $I$ or $I'$ is empty. If both are non-empty and
$I\cup I'=\{0,1,2\}$, then $e(I')=-e(I)\ne0$ and
$e(I)-\omega^2e(I')=(1+\omega^2)e(I)\ne0$. In the remaining case $I=\{h\}$ and
$I'=\{h'\}$ with $h<h'$ by monotonicity, and $e(I)=\omega^2e(I')$ would mean
$\omega^{h'-h}=\omega^2$, so $h=0$, $h'=2$. But then $1=k_0\le k_1\le k_2=2$
puts the index $1$ into $I\cup I'$, a contradiction.

Hence \eqref{eq:L-K} fails if $O$ and $O'$ interleave and are not adjacent, and
$\Phi_{ij}$ vanishes on the flexes considered if they neither interleave nor are adjacent.

\emph{Adjacent triples.} Let $n\ge1$ be the number of pairs $(r,s)\in O\times O'$ with
$|r-s|=1$. By \eqref{eq:gap-three} no element of $O'$ is adjacent to two elements of $O$ and
conversely, so these pairs are disjoint and $n\le3$. If $s=r+1$ then
$u_r\overline{u_s}=e^{-\mathrm i\pi/3}$, and if $r=s+1$ then
$u_r\overline{u_s}=e^{\mathrm i\pi/3}$. So $\operatorname{Re}\mathcal L=\frac n2$. If
\eqref{eq:L-K} held, we would get $\operatorname{Im}\mathcal
K=-\frac{n}{2\sqrt3}$. But $\mathcal K$ is a sum of sixth roots of unity, whose imaginary parts
are integral multiples of $\frac{\sqrt3}2$; hence $3\mid n$ and $n=3$. Then
the pairs are $(r_h,s_h)$, $h=0,1,2$, and $u_{r_h}\overline{u_{s_h}}$ does not
depend on $h$, so either $s_h=r_h+1$ for all $h$ or $r_h=s_h+1$ for all $h$. In both cases
$\mathcal L=3e^{\mp\mathrm i\pi/3}$ is not real. In the first case
$(k_0,k_1,k_2)=(1,2,3)$ and $u_{r_0}\overline{u_{s_0}}=e^{-\mathrm
i\pi/3}=-\omega$, so
$\mathcal K=-\omega(1-\omega)=\omega^2-\omega=-\mathrm i\sqrt3$. In the second
case $(k_0,k_1,k_2)=(0,1,2)$ and $u_{r_0}\overline{u_{s_0}}=-\omega^2$, so
$\mathcal K=-\omega^2(\omega^2-1)=\omega^2-\omega=-\mathrm i\sqrt3$. In both
cases $\mathrm i\sqrt3\,\mathcal K=3$ is real, and \eqref{eq:L-K} fails.
\end{proof}

\section{Path components: all pairs}\label{sec:dense-self}

We keep the setting and the notation of Section~\ref{sec:dense-general}: $P=s_0\cdots s_m$ is a
path component carrying the dense walk of Definition~\ref{def:dense-walk} or its reflection,
$\{a,a'\}$ and $\{b,b'\}$ are the anchor pairs of $s_0$ and $s_m$, and
$A_P=\{a,a',b,b'\}$. The result of this section is the following.

\begin{theorem}\label{ds:main}
Let $G$, $A$ and the two-level configuration $p_0$ be as in Theorem~\ref{thm:chart-two-level}, with compatible
walks, and let $P=s_0\cdots s_m$, $m\ge1$, be a path component that carries the dense walk or its reflection.
For generic parameters every non-adjacent pair that consists of two sites of $P$, or of a site of $P$ and an
anchor in $A^\circ$, is separated at $p_0$.
\end{theorem}

No lower bound on $m$ is needed. The proof uses Theorem~\ref{thm:chart-two-level} in the form stated in
Section~\ref{sec:dense-general}.

Here is the plan. If a degenerate pair has a participating position whose anchor is outside
$A_P$, a counting argument shows that the motions of one or two anchors outside $A_P$ suffice
(Proposition~\ref{ds:foreign}). If all participating positions belong to
anchors in $A_P$, there are so few of them that the pair is essentially a
hexagon, and we move the anchors in $A_P$ themselves (Lemma~\ref{ds:six} and
Proposition~\ref{ds:own}). A site and an anchor are compared by means of
the two intersection points of two unit circles (Section~\ref{ds:sec-anchors}).

\subsection{Preliminaries}

We call a position $l$ \emph{own} if $a_l\in A_P$. Thus $0$ and $m$ are own. Each anchor in
$A_P$ has at most two neighbours besides its terminal. If the pairs $\{a,a'\}$
and $\{b,b'\}$ are disjoint, at most eight inner positions are therefore own, at most four for each
pair. If the pairs have a common anchor, we call it $c$ and name the anchors so
that $a'=b'=c$; then $c$ occupies at most one inner position and at most five inner positions are own.
An anchor in $A_P$ is \emph{saturated} if all its neighbours are in $P$. By
\eqref{eq:gap-three}, applied to the positions $0$ and $m$ as well,
\begin{equation}\label{ds:near}
 a_1,a_2\notin\{a,a'\},\qquad a_{m-1},a_{m-2}\notin\{b,b'\}
\end{equation}
whenever these positions are inner. Two positions with the same anchor differ by at least $3$.

\begin{lemma}\label{ds:radial}
Let $0\le l\le m$ and let $x\ne y$ be anchors. If $u_l[x]-u_l[y]\in\operatorname{span}(\rho_0,\rho_m)$, then
$\{x,y\}$ is the anchor pair of a terminal $t\in\{s_0,s_m\}$, and $u_l=\pm u_t$.
\end{lemma}

\begin{proof}
Let $u_l[x]-u_l[y]=\alpha\rho_0+\beta\rho_m$. If $\alpha$ and $\beta$ were both different from
zero, then by \eqref{eq:terminals-nonparallel} the right-hand side would have
non-zero components at all elements of $A_P$, of which there are at least three. So one
of the coefficients is zero, and the claim follows by comparing components.
\end{proof}

\subsection{Participating anchors outside $A_P$}

We need one more functional, which serves for the comparison of sites and
anchors. Let $s_l$ be an inner site and let $t\in\{s_0,s_m\}$ be a terminal
with anchors $x,x'$ such that $u_l=-u_t$. Let $i<j$ be the positions of
$s_l$ and $t$ in increasing order, that is, $(i,j)=(0,l)$ or $(l,m)$. We call $i<j$ an
\emph{opposite pair} and consider
\begin{equation}\label{ds:ell}
 \ell(q)=-\tfrac{\sqrt3}2\,\J u_i\cdot\bigl(q_{s_i}+q_{s_j}-q_x-q_{x'}\bigr).
\end{equation}
Define weights $c_i,\dots,c_j$ by the formula \eqref{eq:weights} for coincident pairs, with
$\tau=1$. The opposite pairs are the uniform ones with $j-i\equiv3$
modulo $6$, with $c_k=-\sigma$ for $i<k<j$, and the pairs $(0,j)$ across the turn
with $j\equiv5$ modulo $6$, with $c_1=0$ and $c_k=-\sigma=1$ for $1<k<j$. For
an opposite pair, a position $k$ is said to participate if $i<k<j$ and
$c_k\ne0$. Since
$q_{s_i}+q_{s_j}=(X_i-X_j)u_i+(Y_i-Y_j)\J u_i$, the identity \eqref{eq:pair-identity} for $\tau=1$ gives, for all $q$,
\begin{equation}\label{ds:ell-identity}
 \ell(q)=\sum_{k=i}^{j-1}\sigma_kE_k+\sum_{k=i}^jc_kX_k
 +\tfrac{\sqrt3}2\,\J u_i\cdot(q_x+q_{x'}),
\end{equation}
so on flexes $\ell$ is given by the load
\begin{equation}\label{ds:Z}
 Z=\sum_{k=i}^jc_k\,u_k[a_k]+\tfrac{\sqrt3}2\bigl(\J u_i[x]+\J u_i[x']\bigr).
\end{equation}
The opposite pair is \emph{degenerate} if $s_l$ is adjacent to $x$ or $x'$ and
$Z\in\operatorname{span}(\rho_0,\rho_m)$. In that case $i$ and $j$ are both own.

\Needspace{4\baselineskip}
\begin{lemma}\label{ds:opposite-form}
Let $i<j$ be a degenerate opposite pair, and let $\gamma$ be a $C^2$ curve in $M$ with
$\gamma(0)=p_0$, $\gamma'(0)=q$, where $U_y=0$ for all $y\in A_P$. Then
\[
 (\ell\circ\gamma)''(0)=\Phi_{ij}(q):=\sum_{k=i}^jc_k\Bigl(\tfrac13X_k^2+2Y_kT_k-T_k^2\Bigr)
 +\tfrac83\sum_{k=i}^{j-1}\sigma_kX_kX_{k+1}.
\]
The conclusions of Lemma~\ref{lem:one-anchor} and Lemma~\ref{lem:two-anchors} hold for $i<j$ and
this $\Phi_{ij}$.
\end{lemma}

\begin{proof}
Let $Z=\alpha\rho_0+\beta\rho_m$. As in the proof of
Proposition~\ref{prop:second-order-form}, \eqref{ds:ell-identity} exhibits $\ell$ as
a combination of the forms of the edges, with the multipliers $\sigma_k$ on
$s_ks_{k+1}$ and $c_k$ on $s_ka_k$ for the edges of $P$ and the edges to
anchors with positions in $[i,j]$, and additional multipliers $\mp\alpha$,
$\mp\beta$ on the edges at the two terminals. The latter contribute zero to
$-\sum_e\lambda_e|q_v-q_w|^2$, because $U_a=U_{a'}$ and $U_b=U_{b'}$. By
Lemma~\ref{lem:second-order-functional} and \eqref{eq:edge-square} the computation following
\eqref{eq:chord-square} applies with $\kappa=0$, $\tau=1$. Its last
term $\sqrt3(X_iY_i-X_jY_j)$ vanishes, since $X_i=X_j=0$. This proves the formula.

It is formula \eqref{eq:Phi} for a coincident pair and motions leaving $A_P$ at rest. The proofs of
the two lemmas use the following facts, all of which are true here. The
moving anchors occupy neither $i$ nor $j$; every participating position has the weight $-\sigma$; all steps between
participating positions have sign $\sigma$, and all positions between two
participating positions participate; and the vectors $u_k$ at the participating positions of a moving
anchor have sum zero, because the component of $Z$ at an anchor outside $A_P$ is
zero.
\end{proof}

From now on ``degenerate pair'' includes the degenerate opposite pairs. For a
pair of positions $i<j$ let $I$ be the following interval of integers:
\begin{equation}\label{ds:I}
\begin{array}{l@{\ \ }l@{\quad}l@{\ \ }l}
 \text{(U0), (U5)}: & I=[i,j], & \text{(U1), opposite uniform}: & I=[i+1,j-1],\\
 \text{(T1), (T2)}: & I=[2,j], & \text{(T3), opposite across the turn}: & I=[2,j-1].
\end{array}
\end{equation}
By Lemma~\ref{lem:pair-list} all elements of $I$ participate, all steps between elements
of $I$ have sign $\sigma$, and the only possible participating position outside
$I$ is $0$.

\begin{proposition}\label{ds:foreign}
Let $i<j$ be a degenerate pair. If it is coincident, suppose that $i$ and $j$ are own.
If some participating position is not own, then for generic parameters there is a flex $q$ with
$\Phi_{ij}(q)\ne0$ and with $U_y=0$ for all $y\in A_P$.
\end{proposition}

\begin{proof}
Let $N$ be the set of participating positions that are not own; then $\emptyset\ne N\subseteq I$. By
Lemma~\ref{lem:one-anchor} (or Lemma~\ref{ds:opposite-form}) $N$ is partitioned into antipodal pairs and triples, each
belonging to one anchor, and the claim holds if there is an antipodal pair or a reverse
triple. Suppose that $N$ consists of $n\ge1$ forward triples. Let $L=|I|$. Two
consecutive elements of a forward triple differ by at least $8$, so
each triple has span at least $16$.

\emph{A counting argument.} Let $N'\subseteq N$ be the union of $n'\ge1$ of the triples, let
$r=|I\setminus N'|$, and suppose that $N'$ contains no two consecutive integers. The first
elements of the $n'$ triples are pairwise non-consecutive and lie among the first $L-16$ elements
of $I$. Hence $L-16\ge2n'-1$. Together with $L=3n'+r$ this gives
$n'\ge15-r$. On the other hand, between two successive elements of $N'$ there is an element of
$I\setminus N'$, so $r\ge3n'-1$. Therefore
\begin{equation}\label{ds:count}
 15-r\le n'\le\tfrac13(r+1),\qquad\text{which implies } r\ge11 .
\end{equation}

There are at most eight own inner positions and two terminals. With $N'=N$ we
have $r\le10$, so by \eqref{ds:count} $N$ contains two consecutive integers. They belong to
different triples $O,O'$, which are adjacent. If the pair is not of type (U5), then
$O\cup O'$ does not contain both $i$ and $j$: these positions are own if the pair is
coincident or opposite, and $i$ does not participate for (U1), while $i=0$ is own for (T1) and (T3). So
Lemma~\ref{lem:two-anchors} proves the claim.

Let the pair be of type (U5). The same argument works unless $i,j\in N$ and every two
consecutive elements of $N$ belong to the two triples $O_i\ni i$ and $O_j\ni j$. These
triples are different, because $u_i$ and $u_j$ form an angle of $60^\circ$. In this case
neither $0$ nor $m$ is in $I$, and $N'=N\setminus O_i$ contains no two consecutive
integers. It consists of $n'=n-1\ge1$ triples, and $r\le8+3=11$. By \eqref{ds:count},
$r=11$, $n'=4$ and $L=23$. But $L=j-i+1\equiv0$ modulo $6$ for type (U5), a contradiction.
\end{proof}

\subsection{Pairs all of whose participating positions are own}

For a unit or coincident pair we now determine the remaining possibilities. For six consecutive
integers $\Omega=\{p,\dots,p+5\}$ we call $k$ the \emph{offset} of the position
$p+k$. If all steps between elements of $\Omega$ have the same sign, the vectors
$u_p,\dots,u_{p+5}$ are the six directions of a regular hexagon in cyclic order. The
non-empty proper subsets of $\{0,\dots,5\}$ for which the corresponding vectors have sum zero are
\begin{equation}\label{ds:zero-sets}
 \{h,h+3\}\ (h=0,1,2),\quad \{0,2,4\},\ \{1,3,5\},\quad
 \{0,1,3,4\},\ \{1,2,4,5\},\ \{0,2,3,5\}.
\end{equation}
Indeed, two unit vectors with sum zero are opposite, three differ by rotations through
$\pm120^\circ$, one or five are impossible, and the complement of a set with
sum zero has sum zero.

\begin{lemma}\label{ds:six}
Let $i<j$ be a degenerate unit or coincident pair such that all participating positions
are own. If it is coincident, suppose that $i,j$ are own. Then
$\{a,a'\}\cap\{b,b'\}=\emptyset$, and the pair is one of those in the following table.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{llll}
\hline
type & $j-i$ & $\Omega$ & participating positions outside $\Omega$\\
\hline
\textup{(U0)} & $6$ & $[i,j-1]$ & $j$\\
\textup{(U1)} & $7$ & $[i+1,j-1]$ & none\\
\textup{(U5)} & $5$ & $[i,j]$ & none\\
\textup{(T1)} & $7$ & $[2,7]$ & none\\
\textup{(T2)} & $8$ & $[2,7]$ & $0$, $8$\\
\textup{(T3)} & $9$ & $[2,7]$ & $0$, $8$\\
\hline
\end{tabular}
\end{center}
For $C\in\{\{a,a'\},\{b,b'\}\}$ let $\Omega_C$ be the set of offsets of the positions in
$\Omega$ occupied by the anchors in $C$. Then $\{\Omega_{\{a,a'\}},\Omega_{\{b,b'\}}\}$ is a
partition of $\{0,\dots,5\}$ into two sets from \eqref{ds:zero-sets}, and one of the
following holds.
\begin{itemize}
\item[\textup{(I)}] $|\Omega_C|=4$ for one of the pairs $C$. Both anchors in $C$ are saturated, and each of them occupies two
positions in $\Omega$. The terminal $t$ of $P$ adjacent to $C$ is not in $\Omega$ and does not
participate, and in the types \textup{(T2)}, \textup{(T3)} we have $C=\{b,b'\}$. For type \textup{(U0)}
$\Omega_C=\{1,2,4,5\}$.
\item[\textup{(II)}] The type is \textup{(U1)} or \textup{(U5)}, and $\Omega$ contains no
terminal. One anchor $y$ occupies the offsets $0$ and $4$, an anchor $z$ belonging to the other
pair occupies the offsets $1$ and $5$, and the offsets $2$ and $3$ are occupied by the
other anchors $y'$, $z'$ of the pairs of $y$ and $z$. If $t_y,t_z$ are the terminals of $P$ adjacent to $y$
and $z$, then $u_{t_y}=\pm u_{p+2}$ and $u_{t_z}=\pm u_{p+3}$.
\end{itemize}
\end{lemma}

\begin{proof}
\emph{The lengths.} The interval $I$ consists of own positions. We have $|I|\equiv0$
modulo $6$ for the types (U1), (U5), (T1) and $|I|\equiv1$ for (U0), (T2),
(T3). In the walk with a turn $3\mid m$, so $j<m$ for the types (T1), (T2), and
$I$ contains no terminal for the types (U1), (T1), (T2), (T3).

First we exclude (T2) with $j=2$ and (T3) with $j=3$, where $I=\{2\}$ and
$u_2=u_0$. By \eqref{ds:near} $a_2\notin\{a,a'\}$. For $j=2$ the load $u_0[a]-u_0[a_2]$ is in
$\operatorname{span}(\rho_0,\rho_m)$ by degeneracy, which contradicts Lemma~\ref{ds:radial}: the
anchor $a$ belongs to the pair of $s_0$ and $a_2$ does not, so $\{a,a_2\}$ would have to be the pair of
$s_m$ and $u_0=\pm u_m$. For $j=3$ the load of the pair is $W=u_0[a]-u_2[a_2]$, the same load, and the same
contradiction arises.

Suppose that the two anchor pairs have the common anchor $c=a'=b'$. At most
five inner positions are own. This excludes (U1) and (T1), where $I$ has at least six
elements, all inner, and (T2), (T3), where it now has at least seven. For
(U0), $|I|\ge7$ and $I$ contains at most one terminal, because $u_i=u_j$ and
$u_0\ne u_m$. For (U5), $|I|\ge6$, so $I$ contains a terminal. If $0\in I$, then the positions $1,2\in I$ are inner
and by \eqref{ds:near} both are occupied by $b$, contradicting \eqref{eq:gap-three}. If $m\in I$, the
positions $m-1,m-2$ are both occupied by $a$, again a contradiction.

So the pairs are disjoint and at most eight inner positions are own. This gives $|I|=6$ for
(U1), (U5), (T1) and $|I|=7$ for (U0), (T2), (T3): the next possible values
$12$ and $13$ exceed $8+2$. This proves the table. Let
$\Omega$ be as listed there and write $c=-\tau\sigma$ for the common weight. In the turning walk, $j\geq 8$ for (T2) and (T3), and thus
$m\ge9$, and $\Omega\cup\{8\}$ consists of inner positions.

\emph{The sums.} By Lemma~\ref{lem:span-criterion} $W_a+W_{a'}=0$ and
$W_b+W_{b'}=0$. For the types (U1), (U5), (T1) this says that the vectors $u_l$ belonging to each of
$\Omega_{\{a,a'\}}$, $\Omega_{\{b,b'\}}$ have sum zero. For (U0) we have $u_i=u_j$, $c_i=c_j=\frac c2$, and by
Lemma~\ref{ds:radial} the anchors $a_i$, $a_j$ belong to the same pair, which we call $C_1$. So the same conclusion holds. For
(T2), $a_8\in\{a,a'\}$ by Lemma~\ref{ds:radial}, and the contributions $c_0u_0$ and $c_8u_8$ to
$W_a+W_{a'}$ cancel. For (T3), $c_0=1$, $c_l=-1$ for $2\le l\le8$ and $u_2=u_8=u_0$. Suppose that $a_8\in\{b,b'\}$. By \eqref{ds:near} $a_2\in\{b,b'\}$
as well, and as at most four inner positions belong to $b,b'$, the sum of at most two of the vectors
$u_3,\dots,u_7$ equals $-2u_0$. This is impossible, since only $u_5$ is
equal to $-u_0$. So $a_8\in\{a,a'\}$, the contributions of $0$ and $8$ to
$W_a+W_{a'}$ cancel, and the sums over $\Omega_{\{a,a'\}}$ and $\Omega_{\{b,b'\}}$
vanish. In the types (T2), (T3) the position $8$ is occupied by $a$ or $a'$, so $|\Omega_{\{a,a'\}}|\le3$.

A set $\Omega_C$ with six elements would comprise at least five inner positions, which is too many. So
both sets are non-empty, and they belong to \eqref{ds:zero-sets}.

\emph{Type \textup{(U0)}.} The offset $0$ is in $\Omega_{C_1}$, and $j=p+6$ also belongs to
$C_1$. Let $|\Omega_{C_1}|=4$. Then five positions in $I$ belong to $C_1$, so $C_1$ contains the
anchors of a terminal $s_i$ or $s_j$. By \eqref{ds:near} the offsets $1,2$ (if
$i=0$) or $4,5$ (if $j=m$) are not in $\Omega_{C_1}$. But by
\eqref{ds:zero-sets} a zero-sum set with four elements misses only two opposite offsets, a contradiction. Let
$|\Omega_{C_1}|=3$, so $\Omega_{C_1}=\{0,2,4\}$. By \eqref{ds:near} neither $s_i$ nor
$s_j$ is a terminal. The offsets $0,2,4,6$ are distributed to the two anchors in $C_1$, two to each,
with differences at least three. The only possibility is $\{0,4\},\{2,6\}$. Hence $a_i\ne a_j$, and
$u_i=\pm u_t$ for the terminal $t$ of $C_1$ by Lemma~\ref{ds:radial}. But
$W_{a_i}=c(\frac12u_p+u_{p+4})$ is not a multiple of $u_p=u_i$, contradicting
Lemma~\ref{lem:span-criterion}. So $\Omega_{C_1}=\{0,3\}$, and the other pair $C$ has
$\Omega_C=\{1,2,4,5\}$.

\emph{Case \textup{(I)}.} Let $|\Omega_C|=4$ and let $t$ be the terminal adjacent to $C$. Suppose that $t$ is one of
the positions in $\Omega$. For the types (U1), (T1), (T2), (T3) $\Omega$ consists of inner positions,
so the type is (U5), or (U0) with $t=s_i$. The latter is excluded, since $a_i\in C_1\ne C$. For (U5) the offset of $t$ is $0$
or $5$ and by \eqref{ds:near} the offsets $1,2$ or $3,4$, respectively, are not in $\Omega_C$; this is
impossible as before. Hence the four positions are inner, the two anchors in $C$ occupy two each and
are saturated. In the types (T2), (T3) $C=\{b,b'\}$ because
$|\Omega_{\{a,a'\}}|\le3$. In these types $s_m$ does not participate, as $c_9=0$ for (T3). For
type (U0) $t$ is not at $j$, since $a_j\in C_1$. For (U1) and (T1) the terminals do not
participate, and for (U5) all participating positions are in $\Omega$.

\emph{Case \textup{(II)}.} Otherwise both sets have three elements, one being
$\{0,2,4\}$ and the other $\{1,3,5\}$, and the type is not (U0). If $\Omega$ contained a terminal,
the type would be (U5), and the offset $0$ would be $s_0$ with $2\in\Omega_{\{a,a'\}}$, or the offset
$5$ would be $s_m$ with $3\in\Omega_{\{b,b'\}}$, against \eqref{ds:near}. So all six positions are inner. Two of
the three offsets $0,2,4$ belong to the same anchor $y$, and as their difference is at least three they are $0$ and
$4$. The same argument gives $z$.

We exclude the types (T1), (T2), (T3). There the position $2$ has offset $0$ and does not belong to
$\{a,a'\}$ by \eqref{ds:near}, so $y\in\{b,b'\}$. The participating positions of $y$ are those in
$\Omega$, and $W_y=c(u_p+u_{p+4})=-cu_{p+2}$. By Lemma~\ref{lem:span-criterion}
$u_m=\pm u_{p+2}=\pm u_4$. But $u_4=\Rot{-120^\circ}u_0$ and $u_m=\Rot{(2-m)60^\circ}u_0$ with
$3\mid m$, so $u_m=\pm\Rot{120^\circ}u_0$, a contradiction.

For the types (U1) and (U5) all participating positions are in $\Omega$. So $W_y=-cu_{p+2}$ and
$W_z=c(u_{p+1}+u_{p+5})=-cu_{p+3}$, and Lemma~\ref{lem:span-criterion} gives
$u_{t_y}=\pm u_{p+2}$ and $u_{t_z}=\pm u_{p+3}$.
\end{proof}

\begin{proposition}\label{ds:own}
In the situation of Lemma~\ref{ds:six} the form $\Phi_{ij}$ is not identically zero on the space of flexes, for
all parameters for which $p_0$ is regular.
\end{proposition}

\begin{proof}
By reflection we may assume that all steps between elements of $\Omega$ are positive, $\sigma=1$. In
the turning walk the first step is then negative. All weights at positions in $\Omega$ are equal to
$c=-\tau$, except the weight $\frac c2$ of $i$ in type (U0). We
use the flexes with prescribed velocities of the saturated anchors in
Lemma~\ref{ds:six}, all other anchors being at rest. Such a velocity vector belongs to $K$ if and only if the
rows $\rho_0$ and $\rho_m$ vanish on it: all neighbours of a saturated anchor are in $P$, so its
velocity occurs in no other row belonging to $T^\circ$ and in no triangle row. Let $D$ be the set of positions in $\Omega$ occupied by moving
anchors. We have $X_l=T_l=0$ for all positions $l\notin D$ that are not terminals, since the moving anchors are saturated. Since
all steps in $\Omega$ are positive,
\begin{equation}\label{ds:Y}
 Y_l=\eta-\tfrac1{\sqrt3}\Bigl(X_l+2\sum_{k\in D,\,k<l}X_k\Bigr)\qquad(l\in D)
\end{equation}
with a constant $\eta$, which we may choose freely. In case (I) and in case (II) all $l\in D$ have weight $c$, and
the terminals adjacent to moving anchors are not in $\Omega$ and have weight zero. By
\eqref{eq:gap-three} the positions next to such a terminal are not occupied by its anchors, and in case (II) the
velocities will be chosen so that $X_l=0$ at the terminals $t_y$ and $t_z$. Hence
\eqref{eq:Phi} becomes, with the term $\Gamma=\alpha(T_0-T_0')(T_0+T_0'-2Y_0)+\beta(T_m-T_m')(T_m+T_m'-2Y_m)$,
\begin{equation}\label{ds:Phi}
 \Phi_{ij}(q)=c\Bigl(\sum_{l\in D}\bigl(\tfrac13X_l^2+2Y_lT_l-T_l^2\bigr)
 -\tfrac83\sum_{l,l+1\in D}X_lX_{l+1}\Bigr)-\tfrac83\kappa X_iX_j+\Gamma .
\end{equation}
In the table $t$ is the terminal adjacent to $C$. In case (I) use the first
applicable row. In particular, rows two and three exclude (U5).
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{lll}
\hline
case & motion & value\\
\hline
(I), $\Omega_C\ne\{0,2,3,5\}$ or (U5) & $U_x=v$ for $x\in C$ & trace $-\frac43c$ or $-\frac83$\\
(I), $\Omega_C=\{0,2,3,5\}$, $u_t\ne\pm u_{p+1}$ & $\J u_t$ for one $x\in C$ & $-2c$\\
(I), $\Omega_C=\{0,2,3,5\}$, $u_t=\pm u_{p+1}$ & $ge+h\J e$, $ge+h'\J e$, $e=u_{p+1}$ &
 $-\frac8{\sqrt3}c\,g(h-h')$\\
(II) & $s\J u_{p+2}$, $s'\J u_{p+3}$ for $y,z$ & $ss'$-term $-6c$ or $-4c$\\
\hline
\end{tabular}
\end{center}

\emph{Case \textup{(I)}, equal velocities.} Let $C$ be the pair with $|\Omega_C|=4$ and let both its anchors have
velocity $v$. Then $\rho_0$ and $\rho_m$ vanish, and $\Gamma=0$. We compute the trace of the
quadratic form $v\mapsto\Phi_{ij}$, that is, the sum of its values at two orthonormal
vectors. The trace of $(w\cdot v)(w'\cdot v)$ is $w\cdot w'$. Therefore
$\sum_{l\in D}X_l^2$ and $\sum_{l\in D}T_l^2$ have trace $4$, and $X_lX_{l+1}$ has trace $\frac12$. As
$\sum_{l\in D}u_l=0$, we have $\sum_{l\in D}T_l=0$. The trace of $X_lT_l$ is zero, and for
$k<l$ the trace of $X_kT_l$ is $u_k\cdot\J u_l=-\sin\bigl((l-k)60^\circ\bigr)$. By
\eqref{ds:Y} the trace of $\sum_{l\in D}Y_lT_l$ is
$\frac2{\sqrt3}\sum_{k<l}\sin\bigl((l-k)60^\circ\bigr)$, the sum being over pairs in $D$. The four vectors
in their order are $w,w',-w,-w'$, where the angle from $w$ to $w'$ is $\varphi\in\{60^\circ,120^\circ\}$; the six sines
are $\sin\varphi,0,-\sin\varphi,\sin\varphi,0,\sin\varphi$, with sum $2\sin\varphi=\sqrt3$. So
$\sum Y_lT_l$ has trace $2$. If $D$ contains $\nu$ pairs of consecutive positions, the trace of
$\Phi_{ij}$ is
\begin{equation}\label{ds:trace}
 c\bigl(\tfrac43+4-4-\tfrac43\nu\bigr)-\tfrac43\kappa\epsilon=\tfrac43c(1-\nu)-\tfrac43\kappa\epsilon,
\end{equation}
where $\epsilon=1$ if the anchors in $C$ occupy both $i$ and $j$, and $\epsilon=0$
otherwise. Here $\nu=2$ for $\Omega_C=\{0,1,3,4\}$ and $\{1,2,4,5\}$, and $\nu=1$ for $\{0,2,3,5\}$.

We determine when $\kappa\epsilon=1$. For (U1) and (T3), $i$ and $j$ are outside $\Omega$, so the anchors in $C$ could occupy them
only as terminals, and at most one of the two is the terminal $t$. For (U5), $\kappa\epsilon=1$ if and only if $\{0,5\}\subset\Omega_C$, that is,
$\Omega_C=\{0,2,3,5\}$. For (T1), $i=0$ and $j=7$ has offset $5$, so $\kappa\epsilon=1$ if and only
if $C=\{a,a'\}$ and $5\in\Omega_C$; then $\Omega_C=\{1,2,4,5\}$, since $0\notin\Omega_C$ by \eqref{ds:near}.
For the types (U5) and (T1) we have $c=1$. So \eqref{ds:trace} equals $-\frac43c$ or
$-\frac83$ if $\Omega_C\ne\{0,2,3,5\}$, and it equals $-\frac43$ for (U5) with
$\Omega_C=\{0,2,3,5\}$. In all these cases $\Phi_{ij}$ is not identically zero.

\emph{Case \textup{(I)}, $\Omega_C=\{0,2,3,5\}$, type different from \textup{(U5)}.} By Lemma~\ref{ds:six} the type is not (U0). As
we have seen, $X_iX_j=0$ or $\kappa=0$. The two anchors in $C$ occupy two offsets each, with differences at least
three, so one of them, $y$, occupies $0$ and $3$, and the other, $y'$, occupies $2$ and $5$. So the load
$W$ has the components $W_y=W_{y'}=0$, the coefficient of the row of $t$ in
$W=\alpha\rho_0+\beta\rho_m$ is zero, and $\Gamma=0$ for all motions of $y$ and $y'$. The vector $u_t$ is one of the six
directions $\pm u_p,\pm u_{p+1},\pm u_{p+2}$. If $u_t=\pm u_p$, let $U_y=\J u_t$ and $U_{y'}=0$. If
$u_t=\pm u_{p+2}$, let $U_{y'}=\J u_t$ and $U_y=0$. The rows are satisfied. All
$X_l$ are zero, so $Y_l=\eta$ for $l\in D$, the numbers $T_l$ at the two moving positions are $1$ and $-1$, and
\eqref{ds:Phi} gives $\Phi_{ij}(q)=-2c$.

Let $u_t=\pm e$, $e=u_{p+1}$. We take $U_y=ge+h\J e$ and $U_{y'}=ge+h'\J e$ with arbitrary real
$g,h,h'$; the row of $t$ vanishes. Denote by $(X,T)$ the values of $(X_l,T_l)$ at offset $0$ and by
$(X',T')$ those at offset $2$. At the offsets $3$ and $5$ they are $(-X,-T)$ and $(-X',-T')$. Since
$u_p=\Rot{-60^\circ}e$ and $u_{p+2}=\Rot{60^\circ}e$,
\begin{align*}
 X&=\tfrac12g-\tfrac{\sqrt3}2h, & T&=\tfrac{\sqrt3}2g+\tfrac12h, &
 X'&=\tfrac12g+\tfrac{\sqrt3}2h', & T'&=-\tfrac{\sqrt3}2g+\tfrac12h'.
\end{align*}
By \eqref{ds:Y} the values of $Y_l-\eta$ at the offsets $0,2,3,5$ are $-\frac1{\sqrt3}$ times
$X$, $2X+X'$, $X+2X'$, $X'$. Hence $\sum_{l\in D}Y_lT_l=-\frac1{\sqrt3}\bigl(2XT'-2X'T\bigr)$, and the only consecutive
positions in $D$ have offsets $2,3$ and contribute $X_lX_{l+1}=-XX'$. So
\[
 \Phi_{ij}(q)=c\Bigl(\tfrac23(X^2+X'^2)-2(T^2+T'^2)-\tfrac4{\sqrt3}(XT'-X'T)+\tfrac83XX'\Bigr).
\]
Here
\begin{align*}
 \tfrac23(X^2+X'^2)-2(T^2+T'^2)&=-\tfrac83g^2-\tfrac4{\sqrt3}g(h-h'),\\
 -\tfrac4{\sqrt3}(XT'-X'T)&=2g^2-\tfrac2{\sqrt3}g(h-h')+2hh',\\
 \tfrac83XX'&=\tfrac23g^2-\tfrac2{\sqrt3}g(h-h')-2hh',
\end{align*}
and the sum is $\Phi_{ij}(q)=-\frac8{\sqrt3}c\,g(h-h')$, which is not identically zero.

\emph{Case \textup{(II)}.} Let $U_y=s\J u_{p+2}$, $U_z=s'\J u_{p+3}$, and let $y'$, $z'$ be at
rest. The rows vanish because $u_{t_y}=\pm u_{p+2}$ and
$u_{t_z}=\pm u_{p+3}$. The values at the offsets $0,4$ of $y$ are
$X=-\frac{\sqrt3}2s,\ \frac{\sqrt3}2s$ and $T=-\frac12s,-\frac12s$; those at the offsets $1,5$ of
$z$ are obtained by replacing $s$ by $s'$. Also $X_l=0$ if $s_l$ is $t_y$ or $t_z$. With \eqref{ds:Y} and
$\eta=0$ the values of $Y_l$ at the offsets $0,1,4,5$ are
\[
 \tfrac12s,\qquad \tfrac12s'+s,\qquad \tfrac12s+s',\qquad \tfrac12s'.
\]
We determine the coefficient of $ss'$ in \eqref{ds:Phi}. The terms $X_l^2$ and $T_l^2$ do not contribute. The sum
$2\sum Y_lT_l$ contributes $-2$. The consecutive pairs of offsets $(0,1)$ and $(4,5)$ give
$X_lX_{l+1}=\frac34ss'$ each, so they contribute $-\frac83\cdot\frac32=-4$. For type
(U1) the ends $i,j$ are outside $\Omega$ and $X_i=X_j=0$. For type (U5) they have the offsets $0$ and
$5$, $X_iX_j=-\frac34ss'$, $\kappa=1$ and $c=1$, and the contribution is
$-\frac83X_iX_j=2c\,ss'$.

Finally we show that $\Gamma$ has no term $ss'$. The part of $\Gamma$ belonging to $t_y$ is a multiple of
$(T-T')(\cdots)$, where only $y$ moves among the two anchors of $t_y$; so it is a multiple of
$s(\pm s-2Y_{t_y})$, and the part belonging to $t_z$ is a multiple of $s'(\pm s'-2Y_{t_z})$. It suffices to prove that
$Y_0=Y_m=0$. The sums of the $X_l$ over the positions of $y$ and over those of $z$ are zero. The step following the last
position of $\Omega$ is positive, so $Y_{p+6}=Y_{p+5}-\frac1{\sqrt3}X_{p+5}=0$, and
all later $X_l$ vanish; hence $Y_m=0$. If the step from $p-1$ to $p$ is positive, then
$Y_{p-1}=Y_p+\frac1{\sqrt3}X_p=0$, and hence $Y_0=0$. That step is negative only if $p=1$ and the walk has a turn. In this case
$a_1=y\in\{b,b'\}$ by \eqref{ds:near}, so $z\in\{a,a'\}$ and
$u_0=\pm u_{p+3}=\mp u_1$, which is false. So this case does not occur.

The coefficient of $ss'$ is therefore $-6c$ for type (U1) and $-4c$ for type (U5), and
$\Phi_{ij}$ is not identically zero.
\end{proof}

\subsection{Opposite pairs, and sites against anchors}\label{ds:sec-anchors}

\begin{lemma}\label{ds:opposite}
Let $s_l$ be an inner site of $P$ and $t\in\{s_0,s_m\}$ a terminal with anchors $x,x'$, such that $u_l=-u_t$ and
$s_l$ is adjacent to $x$ or $x'$. For generic parameters the function
$\J u_t\cdot\bigl(p(s_l)+p(t)-p(x)-p(x')\bigr)$ is not constant on any neighbourhood of
$p_0$ in $M$.
\end{lemma}

\begin{proof}
Up to a constant factor this function is the functional $\ell$ in \eqref{ds:ell}. If its load $Z$ is
outside $\operatorname{span}(\rho_0,\rho_m)$, then by (C3) the derivative of the function at $p_0$ is
not zero. Suppose that the opposite pair $i<j$ is degenerate. If some
participating position is not own, Proposition~\ref{ds:foreign} and
Lemma~\ref{ds:opposite-form} show that $(\ell\circ\gamma)''(0)\neq0$ for some curve $\gamma$.
We show that otherwise $Z$ is outside $\operatorname{span}(\rho_0,\rho_m)$, a contradiction.

Suppose that all participating positions are own and $Z\in\operatorname{span}(\rho_0,\rho_m)$. Let $w$ be an anchor of
$t$ that is not adjacent to the other terminal of $P$. Then $Z_w\in\RR u_t$. In \eqref{ds:Z} the
contributions of the positions $i$ and $j$ to $Z_w$ are multiples of $u_t$, and the
contribution of the last term is $\pm\frac{\sqrt3}2\J u_t$. Therefore
\begin{equation}\label{ds:needs}
 w\ \text{occupies a participating position }k,\ i<k<j .
\end{equation}

Let first $j-i=3$, or $i=0$, $j=5$ across the turn. In the first case both positions strictly between $i$ and
$j$ are at distance at most two from $t$, and \eqref{ds:needs} contradicts \eqref{eq:gap-three}. In the
second case $t=s_0$, the participating positions are $2,3,4$, and by \eqref{ds:near} $a_2\notin\{x,x'\}$. If $w$ is
adjacent to $s_5$, then $k\ge3$ and $k\le2$ by \eqref{eq:gap-three}, a contradiction. So the other anchor
$w'$ of $s_0$ is adjacent to $s_5$, and $w'$ occupies none of the positions $3,4$. If the two anchor pairs of $P$
are disjoint, then $w'$ is not adjacent to $s_m$ either, and \eqref{ds:needs} for $w'$ is a contradiction. If
they are not disjoint, $w'=c$ is the common anchor, and $a_2$ is the anchor $b$ of $s_m$ different
from $c$. By \eqref{eq:gap-three} $b$ occupies neither $3$ nor $4$. So both positions are
occupied by $w$, contradicting \eqref{eq:gap-three}.

In all other cases $j-i\ge9$ for a uniform pair, and $j\ge11$ for a pair across the turn. There are at
least eight participating positions, all of them inner, own and different from $l$. As $l$ is also own and
inner, there are at least nine own inner positions. This is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ds:main}]
We take parameters for which $p_0$ is regular and for which the finitely many
conditions occurring below hold, and we fix a chart $B$ at $p_0$. A pair of sites whose distance in $p_0$ is neither $0$ nor
$1$ is separated at $p_0$. The distance of a site and an anchor is $1$ in $p_0$. We go through the remaining pairs.

\emph{Coincident pairs.} Let $u_i=u_j$ with $i<j$. If one of the loads $W$ and $u_i[a_i]-u_i[a_j]$ is outside
$\operatorname{span}(\rho_0,\rho_m)$, then by (C3) and Lemma~\ref{lem:first-order-forms} some flex has
$q_{s_i}\ne q_{s_j}$, and Lemma~\ref{lem:first-order}(b) applies. Otherwise the pair is degenerate. If
$a_i\ne a_j$, then $\{a_i,a_j\}$ is the pair of $s_0$ or $s_m$ by
Lemma~\ref{ds:radial}, and $i$, $j$ are own. If $a_i=a_j\notin A_P$, then $i\ge1$, the pair is uniform, and
$\Phi_{ij}$ is not identically zero by Lemma~\ref{lem:same-anchor-coincident}. In
the remaining case $i$ and $j$ are own. Then $\Phi_{ij}$ is not identically zero by
Proposition~\ref{ds:foreign} if some participating position is not own, and by
Proposition~\ref{ds:own} if all are own. The claim follows from
Proposition~\ref{prop:second-order-form}(ii).

\emph{Unit pairs.} Let $|u_i-u_j|=1$ and $j-i\ge2$. If the load of the pair is outside
$\operatorname{span}(\rho_0,\rho_m)$, its first-order form does not vanish on the flexes, by (C3), and Lemma~\ref{lem:first-order}(a) applies. Otherwise
Proposition~\ref{ds:foreign} or Proposition~\ref{ds:own} shows that $\Phi_{ij}$ is
not identically zero, and Proposition~\ref{prop:second-order-form}(i) applies.

\emph{Sites and anchors.} Let $x$ be an anchor not adjacent to $s_l$. By \eqref{eq:flex-spoke} the first-order form of the pair is $u_l\cdot(q_{s_l}-U_x)=u_l\cdot(U_{a_l}-U_x)$, which is
given by the load $u_l[a_l]-u_l[x]$. If $s_l$ is a terminal, this form
is not zero on $K$ by (C4). Let $0<l<m$. If the load is outside $\operatorname{span}(\rho_0,\rho_m)$, we use
(C3). In both cases Lemma~\ref{lem:first-order}(a) applies. Otherwise, by Lemma~\ref{ds:radial}, $a_l$ and $x$ are the two anchors of a terminal
$t\in\{s_0,s_m\}$, and $u_l=\pm u_t$. By (C2) and Lemma~\ref{lem:first-order}(b) the function $g_{a_lx}$ does not vanish identically on $B$.
Let $p\in B$ be a point with $p(a_l)\ne p(x)$ and $|p(s_l)-p(x)|=1$. Then
$p(s_l)$ and $p(t)$ lie on the two different unit circles with centres $p(a_l)$ and $p(x)$. These circles meet
in at most two points, and they are interchanged by the point reflection in the midpoint of the centres. Hence
\[
 p(s_l)=p(t)\qquad\text{or}\qquad p(s_l)+p(t)=p(a_l)+p(x).
\]
If $u_l=u_t$, the second equation fails near $p_0$, where the left-hand side is close to $2u_t$ and the
right-hand side to $0$; and $g_{s_lt}$ does not vanish identically on $B$, because the coincident pair
$\{s_l,t\}$ is separated at $p_0$. If $u_l=-u_t$, the first equation fails near $p_0$, and by
Lemma~\ref{ds:opposite} one coordinate of $p(s_l)+p(t)-p(a_l)-p(x)$ does not vanish identically on $B$.
In both cases $g_{s_lx}-1$ vanishes, on a neighbourhood of $p_0$ in $B$, only on the union of the zero sets of two analytic functions that
are not identically zero. So it does not vanish identically, and the pair is separated at $p_0$.
\end{proof}

\section{The general case}\label{sec:proof}

\begin{theorem}\label{thm:cubic}
Let $G$ be a connected cubic graph of girth at least five that is neither the Petersen graph nor the
Heawood graph. Then $G$ has a minimum set $A$ without terminal packets, and the path components of
$G-A$ can be given the dense walk or its reflection in such a way that the walks are compatible. For
every such choice and for generic parameters the two-level configuration $p_0$ is a regular point of
$M_G$, and every pair of non-adjacent vertices is separated at $p_0$. Consequently the faithful
unit-distance drawings of $G$ are dense in every chart at $p_0$, and every point of each such chart is regular.
\end{theorem}

\begin{proof}
The set $A$ exists by Theorem~\ref{pk:thm-exchange}. The dense walk and its reflection satisfy
\eqref{eq:nonparallel}, by \eqref{eq:terminals-nonparallel}. By Lemma~\ref{lem:reflect} some of the
walks can be reflected so that the choice is compatible.

We impose (C1), (C2) and (C4)--(C6) of Theorem~\ref{thm:chart-two-level}, and the conclusion of
Theorem~\ref{ds:main} for each path component. These are finitely many generic conditions, each of which
excludes a proper real-analytic subset of the torus of parameters. By (C1) $p_0$ is a regular point.
Let $x,y$ be non-adjacent vertices. If their distance in $p_0$ is different from $0$ and from $1$, the
pair is separated at $p_0$. Otherwise, by (C6), it is of one of the kinds (N1)--(N6).

\emph{Kind \textup{(N1)}.} By (C2) and (C1) some flex $q$ has $q_x\ne q_y$, and
Lemma~\ref{lem:first-order}(b) applies.

\emph{Kind \textup{(N2)}.} Let $x\in A^\circ$, and let $y=s$ be a site outside the packets. If $s$
belongs to a path component, the pair is separated by Theorem~\ref{ds:main}. Let $s$ be an isolate and
let $a$ be an anchor adjacent to $s$. Then $p_0(s)-p_0(x)=u_s$, and
$u_s\cdot(q_s-q_x)=u_s\cdot(U_a-U_x)$ for every flex $q$, by \eqref{eq:flex-spoke}. By (C4) this form is
not zero on the space of flexes, and Lemma~\ref{lem:first-order}(a) applies.

\emph{Kind \textup{(N3)}.} This is Theorem~\ref{ds:main}.

\emph{Kinds \textup{(N4)--(N6)}.} By (C6) some flex $q$ has $q_x\ne q_y$ for a pair of kind (N4), and
$(p_0(x)-p_0(y))\cdot(q_x-q_y)\ne0$ for a pair of kind (N5) or (N6). Lemma~\ref{lem:first-order}
applies.

So every pair of non-adjacent vertices is separated at $p_0$, and the last assertion is
Lemma~\ref{lem:principle}.
\end{proof}

\section{The Petersen graph and the Heawood graph}\label{sec:exceptional}

For the two graphs excluded in Theorem~\ref{thm:cubic} we give explicit drawings, shown in
Figure~\hyperlink{gp:fig:exceptional}{3}. Unit-distance drawings of the Petersen graph go back to
Erd\H{o}s, Harary and Tutte~\citep{EHT65}. For the Heawood graph, unit-distance drawings were found by
Gerbracht~\citep{Ger09}, and faithful ones by Hong and Ismailescu~\citep{HI14} and by
Firsching~\citep{Fir16}. For \cref{thm:regular-drawing} we need drawings that are faithful and regular, and
we verify both properties.

A \emph{self-stress} of a placement $p$ of a graph is a vector $(\omega_e)_{e\in E}$ of real numbers
such that
\begin{equation}\label{exc:stress}
 \sum_{w}\omega_{vw}\,(p_v-p_w)=0\qquad\text{for every vertex }v ,
\end{equation}
where $w$ runs through the neighbours of $v$. Since
$\sum_{uv\in E}\omega_{uv}(p_u-p_v)\cdot(q_u-q_v)=\sum_vq_v\cdot\sum_w\omega_{vw}(p_v-p_w)$ for every
$q$, a placement is regular if and only if its only self-stress is zero.

Write $e(\theta)=(\cos\theta,\sin\theta)$.

\begin{proposition}\label{exc:petersen}
Let $R=(2\sin36^\circ)^{-1}$ and $r=(2\sin72^\circ)^{-1}$, and for $j\in\mathbb Z/5$ put
\[
 a_j=R\,e(72^\circ j+90^\circ),\qquad b_j=r\,e(72^\circ j+180^\circ).
\]
With the edges $a_ja_{j+1}$, $b_jb_{j+2}$ and $a_jb_j$ these ten points form a faithful unit-distance
drawing of the Petersen graph, and this drawing is a regular placement.
\end{proposition}

\begin{proof}
We have $|a_j-a_k|=2R\,|\sin(36^\circ(k-j))|$ and $|b_j-b_k|=2r\,|\sin(36^\circ(k-j))|$. For
$k-j=\pm1$ these numbers are $1$ and $(2\cos36^\circ)^{-1}<1$, and for $k-j=\pm2$ they are
$2\cos36^\circ>1$ and $1$. Next,
\[
 |a_j-b_k|^2=R^2+r^2+2Rr\sin\bigl(72^\circ(k-j)\bigr),\qquad
 R^2+r^2=\frac{4\cos^236^\circ+1}{16\sin^236^\circ\cos^236^\circ}=1 ,
\]
because $\cos^236^\circ=\frac18(3+\sqrt5)$. So $|a_j-b_k|=1$ if and only if $k=j$. The ten points are
distinct, since $R\ne r$. Hence the drawing is faithful.

Let $\omega$ be a self-stress, and put $x_j=\omega_{a_ja_{j+1}}$ and $y_j=\omega_{a_jb_j}$. Rotated by
$-72^\circ j-90^\circ$, the three vectors of \eqref{exc:stress} at $a_j$ are
$a_j-a_{j+1}=e(-54^\circ)$, $a_j-a_{j-1}=e(54^\circ)$ and $a_j-b_j=(R,-r)$, and \eqref{exc:stress} at $a_j$ becomes
\[
 (x_j+x_{j-1})\cos54^\circ+Ry_j=0,\qquad (x_{j-1}-x_j)\sin54^\circ-ry_j=0 .
\]
Eliminating $y_j$ we get, with $\rho=r/R=(2\cos36^\circ)^{-1}$,
\[
 x_j\,(\sin54^\circ-\rho\cos54^\circ)=x_{j-1}\,(\sin54^\circ+\rho\cos54^\circ).
\]
Both brackets are positive, because $\rho<1<\tan54^\circ$, and the second is larger. So
$|x_j|>|x_{j-1}|$ unless $x_{j-1}=0$. Going once around the pentagon we obtain $x_j=0$ for all $j$,
and then $y_j=0$. At $b_j$ the two remaining vectors $b_j-b_{j+2}$ and $b_j-b_{j-2}$ are linearly
independent, so $\omega$ vanishes on the edges $b_jb_{j+2}$ as well.
\end{proof}

The \emph{Heawood graph} has the vertex set $\mathbb Z/14$; the vertex $i$ is adjacent to $i+1$, and
to $i+5$ if $i$ is even. The map $i\mapsto13-i$ is an automorphism. We name the vertices
\[
 (\ell,m,r,s,p,u,v)=(0,7,2,9,1,10,5),\qquad w^-=13-w ,
\]
so that the $21$ edges are the following pairs and their images under $w\mapsto w^-$:
\begin{equation}\label{exc:edges}
 \ell\ell^-,\ mm^-,\ ss^-,\qquad \ell p,\ \ell v,\ mr,\ rp,\ su,\ pu,\qquad mv^-,\ ru^-,\ sv^- .
\end{equation}
Let $a$ be the root of $2a^3+3a-1$ between $\frac5{16}$ and $\frac13$, and put
\[
 h=a^2+\tfrac12a,\qquad B=\tfrac12+h,\qquad A=\tfrac12-h,\qquad X=\tfrac12(1+a),\qquad D=\tfrac12(1+3a).
\]
Then $0<h<\frac5{18}$, so $0<A<B$, and
\begin{equation}\label{exc:identities}
 1-X<X<D<1,\qquad X^2+B^2=1,\qquad D^2+A^2=1 .
\end{equation}
Indeed $X^2+B^2-1=\frac12(a+1)(2a^3+3a-1)$, and
$D^2+A^2-X^2-B^2=(D-X)(D+X)-(B-A)(B+A)=a(1+2a)-2h=0$.
The numbering of the vertices and the initial placement in the proof below are those of the
formalisation by Tan~\citep{Tan25}, where $c=-a$. It was found independently by Tan and by
Firsching~\citep{Fir16}, who observed that it is not faithful.

\begin{proposition}\label{exc:heawood}
The Heawood graph has a faithful unit-distance drawing that is a regular placement.
\end{proposition}

\begin{proof}
\emph{The initial placement.} Let $w^-$ be the mirror image of $w$ in the horizontal axis, and let
\begin{align*}
 \ell&=(-a,\tfrac12), & m&=(0,\tfrac12), & r&=(1,\tfrac12), & s&=(1+a,\tfrac12),\\
 p&=(1-X,1+h), & u&=(1-X,h), & v&=(X,h).
\end{align*}
The three edges $ww^-$ in \eqref{exc:edges} are vertical of length one. The differences along the other
nine edges are
\begin{align*}
 p-\ell&=(X,B), & v-\ell&=(D,-A), & r-m&=(1,0),\\
 p-r&=(-X,B), & u-s&=(-D,-A), & p-u&=(0,1),\\
 v^--m&=(X,-B), & u^--r&=(-X,-B), & v^--s&=(-X,-B),
\end{align*}
so by \eqref{exc:identities} all edges have length one.

\emph{Pairs at distance one.} The $14$ points lie in six columns with the abscissae
$-a<0<1-X<X<1<1+a$, and the heights in each column are distinct. So the points are distinct. We call
$\ell^\pm,m^\pm,r^\pm,s^\pm$, at the heights $\pm\frac12$, the outer points, and the other six the inner
points.

Two outer points at the same height have a distance $a$, $1$, $1+a$ or $1+2a$, and the distance is $1$
only for $m,r$ and for $m^-,r^-$. Two outer points at opposite heights have distance one only if they
are in the same column; these are the pairs $\ell\ell^-$, $mm^-$, $ss^-$ and $rr^-$.

The inner points in the column $1-X$ have the heights $\pm h$ and $\pm(1+h)$. Their differences are
$1$, for the pairs $pu$ and $p^-u^-$, and $2h$, $1+2h$, $2+2h$, where $2h<1$. The two inner points in the
column $X$ have distance $2h$. Two inner points in different columns have the horizontal distance
$2X-1=a$ and a vertical distance $0$, $2h$, $1$ or $1+2h$; since $a^2+4h^2<1$, their distance is not
one.

Finally let one point be inner and the other outer. The horizontal distances from the column $1-X$ to the
columns of $\ell,m,r,s$ are $X$, $1-X$, $X$, $D$, and those from the column $X$ are $D$, $X$, $1-X$,
$X$. The vertical distance from $p$ to an outer point is $B$ or $1+B$, and that from $u$ or $v$ is $A$
for an outer point of positive height and $B$ for one of negative height. By \eqref{exc:identities} the
distance is one exactly if the horizontal and vertical distances are $X$ and $B$, or $D$ and $A$. For
$p$ this gives $\ell$ and $r$; for $u$ it gives $s$, $r^-$ and $\ell^-$; for $v$ it gives $\ell$, $m^-$
and $s^-$.

Comparing with \eqref{exc:edges} we see that adjacent vertices are at distance one, and that exactly
three pairs of non-adjacent vertices are at distance one:
\begin{equation}\label{exc:bad}
 \{r,r^-\},\qquad\{\ell^-,u\},\qquad\{\ell,u^-\}.
\end{equation}

\emph{Regularity.} Let $\omega$ be a self-stress of this placement. The reflection maps self-stresses to
self-stresses, so we may assume that $\omega_{e^-}=\epsilon\,\omega_e$ for all edges $e$, with a fixed
sign $\epsilon=\pm1$. Equation \eqref{exc:stress} at $p$ reads
$\omega_{p\ell}(X,B)+\omega_{pr}(-X,B)+\omega_{pu}(0,1)=0$, so
\[
 \omega_{p\ell}=\omega_{pr}=c,\qquad \omega_{pu}=-2Bc
\]
for some real $c$. At $r$ it reads $\omega_{rm}(1,0)+c\,(X,-B)+\omega_{ru^-}(X,B)=0$, which gives
$\omega_{ru^-}=c$ and $\omega_{rm}=-2Xc$. At $u$ the three vectors are $u-s=(-D,-A)$, $u-p=(0,-1)$ and
$u-r^-=(-X,B)$, and $\omega_{ur^-}=\epsilon c$. The first coordinate gives
$\omega_{us}=-\epsilon cX/D$, and the second one
\[
 c\,\bigl(\epsilon(AX/D+B)+2B\bigr)=0 .
\]
As $0<AX/D<B$, the bracket is positive for both signs, so $c=0$. Thus $\omega$ vanishes on $p\ell$,
$pr$, $pu$, $ru^-$, $rm$ and $us$. At $m$ the vectors $m-m^-=(0,1)$ and $m-v^-=(-X,B)$ are independent,
so $\omega_{mm^-}=\omega_{mv^-}=0$. In the same way the vectors $(0,1)$ and $\ell-v=(-D,A)$ at $\ell$,
and $(0,1)$ and $s-v^-=(X,B)$ at $s$, give
$\omega_{\ell\ell^-}=\omega_{\ell v}=\omega_{ss^-}=\omega_{sv^-}=0$. By the symmetry $\omega=0$. So the
placement is regular.

\emph{A motion.} We now move the points, keeping the symmetry in the horizontal axis. Let $x$ be near
$X$ and $t$ near $0$, and put
\begin{align*}
 m&=(0,\tfrac12), & r&=\bigl(\sqrt{1-t^2},\tfrac12+t\bigr),\\
 s&=(2x,\tfrac12), & v&=\bigl(x,\sqrt{1-x^2}-\tfrac12\bigr),
\end{align*}
and $\ell=(L,\frac12)$ with $L=x-\sqrt{1-(v_2-\frac12)^2}$, where $v_2$ is the second coordinate of $v$.
For $(x,t)=(X,0)$ these are the points above. The edges $mr$, $mv^-$, $sv^-$, $\ell v$, their mirror
images and the three vertical edges have length one. Let $p$ be the common point of the unit circles
about $\ell$ and $r$ that is close to the initial position of $p$, and let $u$ be the common point of the
unit circles about $r^-$ and $s$ that is close to the initial position of $u$. The centres have the
distances $1+a$ and $\sqrt{1+a^2}$ in the initial placement, which lie strictly between $0$ and $2$, so
$p$ and $u$ are analytic functions of $(x,t)$. Now all edges have length one except $pu$ and $p^-u^-$.
Let
\[
 F(x,t)=|p-u|^2-1 .
\]
We compute $\partial F/\partial x$ at $(X,0)$; primes denote derivatives with respect to $x$. Put
$z=AX/(DB)$, so $0<z<1$. We have $v'=(1,-X/B)$, $s'=(2,0)$, $r'=0$ and $\ell'=(1+z,0)$. Differentiating
$|p-\ell|^2=|p-r|^2=1$, where $p-\ell=(X,B)$ and $p-r=(-X,B)$, and adding, we get $2Bp_2'=X(1+z)$.
Differentiating $|u-r^-|^2=|u-s|^2=1$, where $u-r^-=(-X,B)$ and $u-s=(-D,-A)$, we get
$-Xu_1'+Bu_2'=0$ and $Du_1'+Au_2'=2D$, hence $u_2'=2X/(B(1+z))$. As $p-u=(0,1)$,
\[
 \frac{\partial F}{\partial x}=2(p_2'-u_2')=\frac{X}{B(1+z)}\bigl((1+z)^2-4\bigr)<0 .
\]
By the implicit function theorem there is an analytic function $x(t)$ with $x(0)=X$ and
$F(x(t),t)=0$. For small $|t|$ the points $\ell,\dots,v$ and their mirror images, taken at $(x(t),t)$,
form a placement $P_t$ of the Heawood graph in which all edges have length one.

\emph{The three pairs.} In $P_t$ we have $|r-r^-|=1+2t$. Dots denote derivatives with respect to $t$ at
$t=0$ along $P_t$; thus $\dot r=(0,1)$, $\dot r^-=(0,-1)$ and $\dot\ell=\dot\ell^-=(\dot L,0)$. The
edges $\ell p$ and $rp$ give $X(\dot p_1-\dot L)+B\dot p_2=0$ and $-X\dot p_1+B(\dot p_2-1)=0$, hence
$2B\dot p_2=X\dot L+B$. The edge $pu$ gives $\dot p_2=\dot u_2$, and the edge $r^-u$ gives
$X\dot u_1=B(\dot u_2+1)$. Since $u-\ell^-=(X,B)$,
\[
 \frac{d}{dt}\Big|_{t=0}|u-\ell^-|^2=2\bigl(X(\dot u_1-\dot L)+B\dot u_2\bigr)
 =2\bigl(2B\dot u_2+B-X\dot L\bigr)=4B>0 ,
\]
and by the symmetry the same holds for $|u^--\ell|^2$.

The placement $P_0$ is injective, hence so is $P_t$ for small $t$. All pairs of non-adjacent vertices
other than the three pairs \eqref{exc:bad} have a distance different from $1$ in $P_0$, hence in $P_t$
for small $t$, and the three pairs \eqref{exc:bad} are not at distance one in $P_t$ for small $t>0$.
Regular placements form an open set. Hence
$P_t$ is a regular faithful unit-distance drawing for all sufficiently small $t>0$.
\end{proof}

\begin{figure}[htbp]
\hypertarget{gp:fig:exceptional}{}%
\centering
\begin{tikzpicture}[x=25mm,y=25mm,line cap=round,line join=round,
  gpsite/.style={circle,fill=black,inner sep=1.3pt},
  gpanchor/.style={circle,draw=black,fill=white,inner sep=1.5pt,line width=.6pt},
  thin edge/.style={draw=black!55,line width=.45pt},
  path edge/.style={draw=black,line width=1.2pt},
  ghost/.style={draw=black!45,line width=.4pt,dash pattern=on 2pt off 1.6pt},
  lab/.style={font=\footnotesize,inner sep=1.5pt}]
\begin{scope}
\draw[path edge,line width=.8pt] (0.0000,0.8507)--(-0.8090,0.2629);
\draw[path edge,line width=.8pt] (-0.5257,0.0000)--(0.4253,-0.3090);
\draw[path edge,line width=.8pt] (0.0000,0.8507)--(-0.5257,0.0000);
\draw[path edge,line width=.8pt] (-0.8090,0.2629)--(-0.5000,-0.6882);
\draw[path edge,line width=.8pt] (-0.1625,-0.5000)--(0.4253,0.3090);
\draw[path edge,line width=.8pt] (-0.8090,0.2629)--(-0.1625,-0.5000);
\draw[path edge,line width=.8pt] (-0.5000,-0.6882)--(0.5000,-0.6882);
\draw[path edge,line width=.8pt] (0.4253,-0.3090)--(-0.1625,0.5000);
\draw[path edge,line width=.8pt] (-0.5000,-0.6882)--(0.4253,-0.3090);
\draw[path edge,line width=.8pt] (0.5000,-0.6882)--(0.8090,0.2629);
\draw[path edge,line width=.8pt] (0.4253,0.3090)--(-0.5257,0.0000);
\draw[path edge,line width=.8pt] (0.5000,-0.6882)--(0.4253,0.3090);
\draw[path edge,line width=.8pt] (0.8090,0.2629)--(0.0000,0.8507);
\draw[path edge,line width=.8pt] (-0.1625,0.5000)--(-0.1625,-0.5000);
\draw[path edge,line width=.8pt] (0.8090,0.2629)--(-0.1625,0.5000);
\node[gpsite] at (0.0000,0.8507) {};
\node[gpsite] at (-0.5257,0.0000) {};
\node[lab] at (0.0000,0.9807) {$a_0$};
\node[lab] at (-0.5749,0.1835) {$b_0$};
\node[gpsite] at (-0.8090,0.2629) {};
\node[gpsite] at (-0.1625,-0.5000) {};
\node[lab] at (-0.9327,0.3030) {$a_1$};
\node[lab] at (-0.3517,-0.4834) {$b_1$};
\node[gpsite] at (-0.5000,-0.6882) {};
\node[gpsite] at (0.4253,-0.3090) {};
\node[lab] at (-0.5764,-0.7934) {$a_2$};
\node[lab] at (0.3450,-0.4812) {$b_2$};
\node[gpsite] at (0.5000,-0.6882) {};
\node[gpsite] at (0.4253,0.3090) {};
\node[lab] at (0.5764,-0.7934) {$a_3$};
\node[lab] at (0.5709,0.1869) {$b_3$};
\node[gpsite] at (0.8090,0.2629) {};
\node[gpsite] at (-0.1625,0.5000) {};
\node[lab] at (0.9327,0.3030) {$a_4$};
\node[lab] at (0.0021,0.5950) {$b_4$};
\end{scope}
\begin{scope}[xshift=52mm,x=29mm,y=29mm]
\draw[draw=black!60,line width=.7pt,dash pattern=on 2.4pt off 1.8pt] (1.0000,0.5000)--(1.0000,-0.5000);
\draw[draw=black!60,line width=.7pt,dash pattern=on 2.4pt off 1.8pt] (-0.3129,0.5000)--(0.3435,-0.2544);
\draw[draw=black!60,line width=.7pt,dash pattern=on 2.4pt off 1.8pt] (-0.3129,-0.5000)--(0.3435,0.2544);
\draw[path edge,line width=.8pt] (-0.3129,0.5000)--(-0.3129,-0.5000);
\draw[path edge,line width=.8pt] (0.0000,0.5000)--(0.0000,-0.5000);
\draw[path edge,line width=.8pt] (1.3129,0.5000)--(1.3129,-0.5000);
\draw[path edge,line width=.8pt] (-0.3129,0.5000)--(0.3435,1.2544);
\draw[path edge,line width=.8pt] (-0.3129,-0.5000)--(0.3435,-1.2544);
\draw[path edge,line width=.8pt] (-0.3129,0.5000)--(0.6565,0.2544);
\draw[path edge,line width=.8pt] (-0.3129,-0.5000)--(0.6565,-0.2544);
\draw[path edge,line width=.8pt] (0.0000,0.5000)--(1.0000,0.5000);
\draw[path edge,line width=.8pt] (0.0000,-0.5000)--(1.0000,-0.5000);
\draw[path edge,line width=.8pt] (1.0000,0.5000)--(0.3435,1.2544);
\draw[path edge,line width=.8pt] (1.0000,-0.5000)--(0.3435,-1.2544);
\draw[path edge,line width=.8pt] (1.3129,0.5000)--(0.3435,0.2544);
\draw[path edge,line width=.8pt] (1.3129,-0.5000)--(0.3435,-0.2544);
\draw[path edge,line width=.8pt] (0.3435,1.2544)--(0.3435,0.2544);
\draw[path edge,line width=.8pt] (0.3435,-1.2544)--(0.3435,-0.2544);
\draw[path edge,line width=.8pt] (0.0000,0.5000)--(0.6565,-0.2544);
\draw[path edge,line width=.8pt] (0.0000,-0.5000)--(0.6565,0.2544);
\draw[path edge,line width=.8pt] (1.0000,0.5000)--(0.3435,-0.2544);
\draw[path edge,line width=.8pt] (1.0000,-0.5000)--(0.3435,0.2544);
\draw[path edge,line width=.8pt] (1.3129,0.5000)--(0.6565,-0.2544);
\draw[path edge,line width=.8pt] (1.3129,-0.5000)--(0.6565,0.2544);
\node[gpsite] at (-0.3129,0.5000) {};
\node[gpsite] at (-0.3129,-0.5000) {};
\node[lab] at (-0.4915,0.5650) {$\ell$};
\node[lab] at (-0.4915,-0.5650) {$\ell^-$};
\node[gpsite] at (0.0000,0.5000) {};
\node[gpsite] at (0.0000,-0.5000) {};
\node[lab] at (0.0803,0.6722) {$m$};
\node[lab] at (0.0803,-0.6722) {$m^-$};
\node[gpsite] at (1.0000,0.5000) {};
\node[gpsite] at (1.0000,-0.5000) {};
\node[lab] at (1.1221,0.6455) {$r$};
\node[lab] at (1.1221,-0.6455) {$r^-$};
\node[gpsite] at (1.3129,0.5000) {};
\node[gpsite] at (1.3129,-0.5000) {};
\node[lab] at (1.4964,0.5492) {$s$};
\node[lab] at (1.4964,-0.5492) {$s^-$};
\node[gpsite] at (0.3435,1.2544) {};
\node[gpsite] at (0.3435,-1.2544) {};
\node[lab] at (0.3927,1.4379) {$p$};
\node[lab] at (0.3927,-1.4379) {$p^-$};
\node[gpsite] at (0.3435,0.2544) {};
\node[gpsite] at (0.3435,-0.2544) {};
\node[lab] at (0.4657,0.3999) {$u$};
\node[lab] at (0.4657,-0.3999) {$u^-$};
\node[gpsite] at (0.6565,0.2544) {};
\node[gpsite] at (0.6565,-0.2544) {};
\node[lab] at (0.6150,0.4089) {$v$};
\node[lab] at (0.6150,-0.4089) {$v^-$};
\end{scope}
\end{tikzpicture}
\caption{Left: the drawing of the Petersen graph in Proposition~\ref{exc:petersen}. Right: the initial
placement of the Heawood graph in the proof of Proposition~\ref{exc:heawood}. The three dashed segments
join the non-adjacent pairs at distance one, which the motion in the proof separates.}
\end{figure}

\begin{proof}[Proof of \cref{thm:main,thm:regular-drawing}]
By Lemma~\ref{lem:reduction} it suffices to find a regular faithful unit-distance drawing of every
connected cubic graph of girth at least five. For the Petersen graph and the Heawood graph this is done in
Propositions~\ref{exc:petersen} and~\ref{exc:heawood}, and for all other graphs in
Theorem~\ref{thm:cubic}.
\end{proof}

\section{Open problems}\label{sec:remarks}

\paragraph{Triangles.}
Let $G$ be a graph of maximum degree at most three with no cycle of length four. Its triangles are
pairwise disjoint, and in a unit-distance drawing each of them is an equilateral triangle. Counting
parameters as for \cref{thm:regular-drawing} one expects a family of drawings of dimension $2n-|E|$.
Numerical evidence supports this. We considered the graphs
obtained from $K_4$, $K_{3,3}$, the triangular prism, the cube, the M\"obius ladders with eight and ten vertices,
the Petersen graph, the Heawood graph and the dodecahedron by replacing every vertex by a triangle, and
thirty graphs obtained from random connected cubic graphs of orders $8,10,12,14,16$ by replacing some
or all vertices by triangles. For each order we used one full and five partial replacements,
retaining only graphs without $4$-cycles. For each of the $39$ graphs a least-squares iteration from
random initial placements gave a placement with maximum absolute residual below $10^{-10}$ in the
equations $|p(u)-p(v)|^2=1$, $uv\in E$. All vertex distances were at least $3\cdot10^{-3}$, and all
non-edge distances differed from one by at least $10^{-3}$. The smallest of the $|E|$ singular values
of the differential of the squared edge-length map exceeded $0.3$ in each numerical test.

\begin{conjecture}\label{conj:triangles}
Every graph of maximum degree at most three with no cycle of length four has a faithful unit-distance
drawing in the plane.
\end{conjecture}

The collapsed configuration still has unit edges for such a graph: a triangle contains exactly one
vertex of an independent set $A$ whose complement is a linear forest, and its other two vertices are
consecutive sites of a path component. The analysis of \cref{sec:dense-general,sec:dense-self} does not
cover this case, because two consecutive positions occupied by the same anchor are excluded by
\eqref{eq:gap-three}.

\paragraph{Cycles of length four.}
A cycle of length four is drawn as a rhombus, and the rhombi propagate translations through the graph.
This excludes the M\"obius ladders, and it forces an additional unit distance in the cube with one edge
removed (\cref{sec:intro}).

\begin{problem}\label{prob:four-cycles}
Describe the graphs of maximum degree at most three that have a unit-distance drawing in the plane, and
those that have a faithful one.
\end{problem}

By \cref{thm:main} every obstruction contains a triangle or a cycle of length four, and if
\cref{conj:triangles} holds, a cycle of length four.

\paragraph{Packets.}
The two-level configuration of \cref{sec:two-level} is needed only if some packet of a minimum set
consists of isolates. This does happen.

\begin{proposition}\label{prop:packet-example}
There is a connected cubic graph of girth five with $340$ vertices that has a minimum set with an
isolate packet.
\end{proposition}

\begin{proof}
Let $K$ be the cubic graph of girth five with the vertices $0,\dots,11$ and the edges
\[
\begin{gathered}
 01,\ 02,\ 03,\ 14,\ 15,\ 26,\ 27,\ 38,\ 39,\ 46,\ 48,\ 57,\ 59,\\
 \{6,10\},\ \{7,11\},\ \{8,11\},\ \{9,10\},\ \{10,11\},
\end{gathered}
\]
and let $K'$ be obtained from $K$ by subdividing the edge $01$ with a new vertex $k$. We call a set
$B$ of vertices of $K'$ \emph{admissible} if $B$ is independent and $K'-B$ is a linear forest. An
admissible set $B$ has at least four elements: if $|B|=b$, then $B$ meets at most $3b$ of the $19$
edges of $K'$, and the forest $K'-B$ has $13-b$ vertices and hence at most $12-b$ edges, so
$19-3b\le12-b$. An admissible set that contains $k$ has at least five elements. Indeed, for an
admissible set $\{k,x,y,z\}$ the graph $K'-\{k,x,y,z\}$ would have nine vertices and eight edges, so
it would be a path. But $K$ has $38$ independent sets $\{x,y,z\}\subseteq\{2,\dots,11\}$; for $32$ of
them $K'-\{k,x,y,z\}$ has a vertex of degree three, and for the other six it is disconnected. The set $B_0=\{0,4,5,10\}$ is admissible; the components of
$K'-B_0$ are the paths $(k,1)$ and $(6,2,7,11,8,3,9)$.

Subdivide every edge of $K_4$ once. Let $c_1,\dots,c_4$ be the vertices of degree three of the
resulting graph and $t_1,\dots,t_6$ its vertices of degree two. For every $i$ add a vertex $r_i$
adjacent to $t_i$ and two vertices $w_i,w_i'$ adjacent to $r_i$, and join each of $w_i$ and $w_i'$ to
the vertex $k$ of two new copies of $K'$. The graph $G$ obtained in this way is connected and cubic,
and it has $4+6+6+12+24\cdot13=340$ vertices. Each of its cycles lies in the subdivided $K_4$ or in a
copy of $K'$, so the girth is five.

Let $A$ consist of $c_1,\dots,c_4$, of $r_1,\dots,r_6$, and of the copy of $B_0$ in every copy of
$K'$. This set is independent and has $4+6+24\cdot4=106$ elements. In $G-A$ the vertices $t_i$ are
isolated. A vertex $w_i$ or $w_i'$ has two neighbours in $G-A$, the vertices $k$ of its two copies of
$K'$, and each of these has one further neighbour, the vertex $1$ of its copy. So $G-A$ is a linear
forest, and its components are the six isolates $t_i$, twelve paths with five vertices and $24$ paths
with seven vertices. Any two of $c_1,\dots,c_4$ have a common neighbour $t_i$.

It remains to show that $|A'|\ge106$ for every independent set $A'$ such that $G-A'$ is a linear
forest. The part of $A'$ in a copy of $K'$ is admissible. Let $w$ be one of the vertices
$w_i,w_i'$, and consider $w$ together with its two copies of $K'$. If $w\in A'$, these $27$ vertices
contain at least $1+4+4$ elements of $A'$. If $w\notin A'$ and one of the two neighbours $k$ of $w$
is in $A'$, they contain at least $5+4$. In the remaining case $w$ has two neighbours in $G-A'$, so
$r_i\in A'$, and the $27$ vertices contain at least eight elements of $A'$. Hence the $55$ vertices
that consist of $r_i$, $w_i$, $w_i'$ and their four copies of $K'$ contain at least $17$ elements of
$A'$, and at least $18$ if $r_i\notin A'$. Let $j$ be the number of indices $i$ with $r_i\notin A'$,
let $S$ be the set of the vertices $c_l$ outside $A'$, and let $\tau$ be the number of the vertices
$t_i$ in $A'$. If $t_i\in A'$, then $r_i\notin A'$, and the two neighbours of $t_i$ among the $c_l$
are in $S$; so $\tau\le j$. A vertex in $S$ has at most two neighbours in $G-A'$, so one of its three
neighbours $t_i$ is in $A'$; hence $|S|\le2\tau$. Altogether
\[
 |A'|\ \ge\ 6\cdot17+j+(4-|S|)+\tau\ \ge\ 106+j-\tau\ \ge\ 106 .
\]
So $A$ is a minimum set, and $c_1,\dots,c_4$ form a packet of $A$ whose six sites are isolates.
\end{proof}

In this example the third anchors $r_i$ are pendant anchors. Markers occur as well. Let $D$ be the
graph that consists of a vertex $d$, its two neighbours, and four copies of $K'$, two of them joined by
their vertices $k$ to each neighbour of $d$. In $G$, replace $w_1$, $w_1'$ and their four copies of $K'$
by a path $(w,x,y,w')$ with $w$ and $w'$ adjacent to $r_1$, and join each vertex of this path to the
vertex $d$ of a new copy of $D$. This gives a connected cubic graph of girth five with $510$ vertices.
The set that consists of $c_1,\dots,c_4$, of $r_1,\dots,r_6$, of the four new vertices $d$ and of the
copies of $B_0$ is independent, its complement is a linear forest, and it has $158$ elements. The count
in the proof above shows that it is a minimum set. Indeed, let $A'$ be an independent set whose
complement is a linear forest. A copy of $D$ contains at least $17$ elements of $A'$, and at least $18$
if $d\notin A'$. The cycle formed by $r_1$ and the path contains an element of $A'$, and for a vertex of
the path in $A'$ the adjacent vertex $d$ is outside $A'$. So $r_1$, the path and its four copies of $D$
contain at least $69$ elements of $A'$, and at least $70$ if $r_1\notin A'$, and the count ends as
before. In this minimum set $c_1,\dots,c_4$ form an isolate packet, and $r_1$ is a marker with the loop
path $(w,x,y,w')$.

Both graphs have bridges. The graph $G$ also has minimum sets without packets: if $t_1$ is the common
neighbour of $c_1$ and $c_2$, one of them is obtained from $A$ by replacing $c_1$, $c_2$ and $r_1$ with
$t_1$, $w_1$ and $w_1'$.

\begin{problem}\label{prob:packets}
Does every connected cubic graph of girth at least five, other than the Petersen graph and the Heawood
graph, have a minimum set without packets? Is there a connected bridgeless cubic graph of girth at least
five with a minimum set that has an isolate packet?
\end{problem}

A positive answer to the first question would make the two-level configuration unnecessary.

\paragraph{Larger degrees.}
For a $d$-regular graph with $n$ vertices and a placement in $\RR^k$ there are $kn$ coordinates and
$\frac12dn$ edges, and the count that gives the dimension $2n-|E|$ after \cref{thm:regular-drawing} is positive
for large $n$ only if $k>d/2$. Cycles and \cref{thm:main} show that for $d=2$ and $d=3$ the plane
suffices when short cycles are excluded.

\begin{problem}\label{prob:degree}
Does every graph of maximum degree four and girth at least five have a faithful unit-distance drawing
in $\RR^3$? More generally, for $d\ge4$, does every graph of maximum degree $d$ and girth at least five
have a faithful unit-distance drawing in $\RR^{\lfloor d/2\rfloor+1}$?
\end{problem}

For $d\ge4$ the known bounds without a condition on the girth are $\RR^{2d}$ for faithful drawings~\citep{MR90} and
$\RR^d$ for unit-distance drawings~\citep{FKS20}.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}